\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1.07in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{xcolor}
\definecolor{ink}{RGB}{22,67,87}
\usepackage[colorlinks=true,citecolor=ink,linkcolor=ink,urlcolor=ink]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{mainthm}{Theorem}
\newcommand{\Spch}{\operatorname{Spc}^{\mathrm h}}
\newcommand{\Loc}{\operatorname{Loc}}
\newcommand{\gen}[1]{\Loc^{\otimes}(#1)}
\newcommand{\bigcat}[1]{\widehat{#1}}
\newcommand{\point}[2]{\Gamma_{#1}\bigcat{#2}}
\newcommand{\stA}{\bigcat{\underline{\A}}}
\newcommand{\dbA}{\bigcat{\Db(\A)}}

\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}

\newtheoremstyle{terms}{5pt plus 1pt minus 1pt}{5pt plus 1pt minus 1pt}{\normalfont}{}{\bfseries}{.}{.5em}{}
\theoremstyle{terms}
\newtheorem{defblock}[theorem]{Definition}
\newtheorem{noteblock}[theorem]{Notation}
\newcommand{\termbookmark}[2]{%
    \ifnum\value{subsection}=0
    \addcontentsline{toc}{subsection}{#1 \thetheorem. #2}%
    \else
    \addcontentsline{toc}{subsubsection}{#1 \thetheorem. #2}%
    \fi}
\newenvironment{definition}[1][]{\begin{defblock}[#1]\termbookmark{Definition}{#1}}{\end{defblock}}
\newenvironment{notation}[1][]{\begin{noteblock}[#1]\termbookmark{Notation}{#1}}{\end{noteblock}}
\newcommand{\one}{\mathbf1}
\newcommand{\Spc}{\operatorname{Spc}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\Ext}{\operatorname{Ext}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Rep}{\operatorname{Rep}}
\newcommand{\Ver}{\operatorname{Ver}}
\newcommand{\cone}{\operatorname{cone}}
\newcommand{\thick}{\operatorname{thick}}
\newcommand{\Ann}{\operatorname{Ann}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\Dsg}{\mathrm D_{\mathrm{sg}}}
\newcommand{\dfd}{\mathrm D_{\mathrm{fd}}}
\newcommand{\PP}{\mathcal P}
\newcommand{\Db}{\mathrm D^b}
\hypersetup{bookmarksdepth=3}
\newcommand{\A}{\mathcal A}
\newcommand{\Z}{\mathcal Z(\A)}
\newcommand{\T}{\mathcal T}
\newcommand{\ev}{\mathrm{ev}}
\newcommand{\Sp}{\operatorname{Spec}^{\mathrm h}}
\newcommand{\Proj}{\operatorname{Proj}}

\usepackage{fancyhdr}
\usepackage{needspace}
\usepackage[protrusion=true,expansion=false]{microtype}
\definecolor{muted}{RGB}{70,94,104}
\hypersetup{pdftitle={On homological, cohomological, and tensor-triangular support for finite tensor categories},pdfsubject={Symmetric stratification and reduction of comparison to the braided case},bookmarksnumbered=true,linktoc=all}
\newcommand{\B}{\mathcal B}
\newcommand{\C}{\mathcal C}
\newcommand{\J}{\mathcal J}
\newcommand{\p}{\mathfrak p}
\newcommand{\m}{\mathfrak m}
\newcommand{\q}{\mathfrak q}
\newcommand{\ii}[1]{\langle #1\rangle}
\newcommand{\dshift}[1]{\langle #1\rangle}
\newcommand{\add}{\operatorname{add}}
\newcommand{\QQ}{\mathcal Q}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\K}{\mathcal K}
\newcommand{\aaa}{\mathfrak a}
\newcommand{\D}{\mathrm D}
\newcommand{\Ind}{\operatorname{Ind}}
\newcommand{\step}[1]{\par\smallskip\noindent\textbf{#1.}\enspace}
\begin{document}
    \setlength{\abovedisplayskip}{7.5pt plus 2pt minus 4pt}
    \setlength{\belowdisplayskip}{\abovedisplayskip}
    \thispagestyle{empty}
    \begin{center}
        {\LARGE\bfseries On homological, cohomological, and\\[5pt]tensor-triangular support for finite tensor categories}\\[10pt]
        {\large\itshape A proof of the Nakano--Vashaw--Yakimov conjecture\\[1pt]
            for symmetric finite tensor categories\\[1pt]
            and a reduction to braided finite tensor categories}
    \end{center}
    \begin{abstract}
        We prove the comparison conjecture of Nakano--Vashaw--Yakimov for symmetric finite tensor categories. The homological and Balmer spectra of the stable category are both homeomorphic to the projective spectrum of the cohomology ring. Balmer's Nerves of Steel conjecture holds for both the stable and the bounded derived categories. Over perfect fields, we reduce the cohomological comparison conjecture for nonsymmetric finite tensor categories to the braided case. For this reduction, we prove that all finite tensor categories satisfy a form of central generation, answering a question of Negron--Pevtsova. Finally, we show that the cohomological comparison conjecture implies the Etingof--Ostrik conjecture and gives a positive answer to the question of Bergh--Plavnik--Witherspoon on the tensor product property of cohomological support.

        The symmetric case follows from cohomological stratification in the sense of Benson--Iyengar--Krause for the big stable category and the Ind-completion of the bounded derived category. For $p > 2$, these results are conditional on a recent AI-generated preprint shared by D\'{e}coppet--Pevtsova--Sanmarco--Wan, which proves the Etingof--Ostrik conjecture for symmetric finite tensor categories over fields of odd characteristic and gives a new description of the higher Verlinde categories.
    \end{abstract}
    \begingroup\small
    \makeatletter
    \renewcommand*\l@section[2]{%
        \addvspace{.22em}\begingroup\bfseries
        \@dottedtocline{1}{0em}{1.75em}{#1}{#2}\endgroup}
    \makeatother
    \tableofcontents
    \endgroup

    \section*{Human Introduction\hfill{\normalfont\large\itshape Sam K.\ Miller}}
    \addcontentsline{toc}{section}{Human Introduction}
    \markboth{Human Introduction}{Human Introduction}
    \begingroup
    \small
    \setlength{\baselineskip}{12.6pt}
    \setlength{\parskip}{3.5pt}
    This is an AI-generated, human assisted, proof by ChatGPT 6.3 Astra of the tensor-triangular geometric case of a conjecture in noncommutative tensor-triangular geometry posed by Nakano--Vashaw--Yakimov, and \hyperref[main:braided]{a reduction theorem} for the full conjecture. Nakano--Vashaw--Yakimov have defined noncommutative tensor-triangular analogues of homological and cohomological spectra \cite{NVY24,NVY25}, and conjecture that for the stable module category of a finite tensor category, these three should coincide \cite[Conjecture~9.1]{NVY25}, where here, we take the projective cohomological spectrum. For a symmetric finite tensor category, its bounded derived category and stable category are tensor-triangulated categories, and an immediate way to prove the conjecture, by work of Barthel--Heard--Sanders--Zou \cite[Theorem~9.6]{BHSZ26}, is to prove the stronger statement of \hyperref[main]{cohomological stratification} \cite[Theorem~4.7]{BHS23a} in the sense of Benson--Iyengar--Krause \cite{BIK11a}.

    For the full noncommutative conjecture, we give a reduction to the case of braided finite tensor categories using work of Vashaw concerning the Drinfeld center of a tensor category \cite[Theorem~A]{Vas24} and by answering a question of Negron--Pevtsova \cite[Question~4.2]{NP23} regarding a form of central generation for finite tensor categories. As it turns out, the full noncommutative conjecture is intimately linked to other pertinent questions in the cohomology of tensor categories. For instance, it would imply \hyperref[cor:braided-eo]{the Etingof--Ostrik conjecture in full} \cite[Conjecture~2.18]{EO04}, and implies a positive answer to a question posed by Bergh--Plavnik--Witherspoon \cite[final question]{BPW24b} regarding \hyperref[nc:jacobson]{the tensor product property} for cohomological support. Certainly then, the full conjecture seems rather difficult; though some equivalent formulations were found in discussions with the LLM, I do not think they are worth sharing here as it is unclear whether they actually advance progress. We may continue these investigations and provide them in a separate document later if more progress is made.

    On the topic of central generation, there are various different notions proposed: Negron--Pevtsova call an object central if it lies in the image of the forgetful functor from the Drinfeld center \cite[Sections~2.1--2.2 and Definition~4.1]{NP23}, while De Deyn--Miller \cite[Definition~6.1(a)]{DDM26} and Nakano--Vashaw--Yakimov \cite[p.~3]{NVY25} call an object central if an object commutes with all other objects in a possibly nonfunctorial way. We show in Appendix~\ref{app:stablecenter} that these notions are indeed different: if the field $k$ is perfect, then all finite tensor categories satisfy central generation in the sense of Negron--Pevtsova, that is, all thick tensor ideals are generated by central objects. However, if $k$ is nonperfect, then all finite tensor categories satisfy central generation in the weaker sense, but one can construct examples of finite tensor categories not satisfying \hyperref[main:central]{strong central generation}.

    The strategy of the proof in the symmetric case is conditional on another recent AI-generated preprint posted by D\'ecoppet--Pevtsova--Sanmarco--Wan \cite[Corollary~B]{CFG26}, which proves the Etingof--Ostrik conjecture for all symmetric tensor categories over odd characteristics and proves numerous useful results about the higher Verlinde categories. In \hyperref[sectwo]{the appendix}, we prove \hyperref[thm:two-eo]{the same result} for characteristic~$2$. Using these results, we reduce the proof to the case of finite group schemes in the higher Verlinde categories \cite[Theorem~B]{CF26a}, and deduce stratification. Interestingly, the LLM initially only deduced that the cohomological comparison map is a homeomorphism, and did not consider stratification. However, while digesting the proof, it became quite apparent to me that what it was doing was proving stratification in disguise, and that an extension to the full conjecture would be quite straightforward. After I noted this, the \hyperref[main:homological]{full conjecture} in the symmetric case followed quite easily.

    I do not take any credit for this paper or its results. My main contributions were to the exposition, some inputs on mathematical connections and strategies, and most importantly, evaluating the correctness of the manuscript, to which I take full responsibility. I plan on rewriting this paper into a human-friendly form, simplifying arguments, and possibly extending the scope of the results. If you are interested in contributing and have a solid human understanding of the proof, please reach out!
    \par
    \endgroup

    \clearpage
    \section{Introduction}\label{intro}
    Let $\A$ be a finite tensor category over a field $k$ with simple unit $\one$ and $\End(\one)=k$. Write $\A_L$ for scalar extension to $L/k$ and fix an algebraic closure $\bar k$. Nakano, Vashaw and Yakimov conjectured that the Balmer spectrum of the stable category $\underline\A$ is homeomorphic to the projective spectrum of the categorical center of cohomology \cite[Conjecture~E]{NVY24}. Their full conjecture \cite[Conjecture~9.1]{NVY25} also identifies the homological spectrum.

    \begin{definition}[Cohomology and its categorical center]\label{def:center}
        In the original grading, put
        \[
        H_\A \coloneq \Ext^\bullet_\A(\one,\one), \qquad
        R_\A \coloneq \{a\in H_\A^{\rm ev}\mid a\otimes S=S\otimes a\ \text{for every simple }S\}.
        \]
        The ring $R_\A$ is the even part of the categorical center. The Etingof--Ostrik condition \textup{(EO)} requires that $H_\A$ be a finitely generated $k$-algebra and $\Ext^\bullet_\A(\one,M)$ be finite over $H_\A$ for every $M\in\A$. Over an algebraically closed field this is \cite[Conjecture~2.18]{EO04}.
    \end{definition}

    For braided $\A$ we have $R_\A=H_\A^{\rm ev}$. Taking inverse images under the inclusion of the even part induces homeomorphisms on homogeneous and projective spectra by nilpotence of odd classes if $\operatorname{char}k\ne2$ and by squaring otherwise.

    The stable comparison map always takes values in $\Sp R_\A$ by \cite[Theorem~B(a)]{NVY24} and restriction to even degrees. If $\A$ is semisimple, the stable spectrum is empty and $R_\A=k$. Theorem~\ref{main:fg} identifies exactly when its image lies in $\Proj R_\A$.

    \Needspace{4\baselineskip}
    \begin{definition}[Stable category and supports]\label{def:support}
        Write $\underline\A$ for the stable category modulo projectives and $\ii X$ for the thick two-sided tensor ideal generated by $X$. For $X\in\A$ put
        \[
        V(X)\coloneq V_+(\Ann_{R_\A}\id_X)\subseteq\Proj R_\A,\qquad
        \supp X\coloneq\{\PP\in\Spc(\underline\A)\mid X\notin\PP\}.
        \]
        Here $V(X)$ is projective cohomological support, computed using the left action on ordinary self-Ext. We write $\supp$ for prime support in any of our categories.
    \end{definition}

    Both supports depend only on the stable image of $X$.

    \noindent We write $\T$ for a big tt-category and $\K\coloneq\T^c$ for its compact objects. For a finite tensor category $\A$ put $\stA\coloneq\underline{\Ind(\A)}$, the stable category of all ind-objects. A hat over a derived or singularity category denotes the homotopy category of its stable Ind-completion. We use Benson--Iyengar--Krause support $\supp_R X=\{\p\mid\Gamma_\p X\ne0\}$ for the canonical cohomology action, as recalled in Section~\ref{local:finite}.

    \begin{mainthm}[Finite generation and stratification]\label{main}
        Let $k$ be any field and let $\A$ be a symmetric finite tensor category over $k$. Then $\A$ satisfies the Etingof--Ostrik conjecture \textup{(EO)}. Moreover, $R_\A$ stratifies both $\stA$ and $\dbA$. More precisely, support induces bijections
        \[
        \begin{aligned}
            \{\text{localizing tensor ideals of }\stA\}&\ \longleftrightarrow\ \{\text{subsets of }\Proj R_\A\},\\
            \{\text{localizing tensor ideals of }\dbA\}&\ \longleftrightarrow\ \{\text{subsets of }\Sp R_\A\}.
        \end{aligned}
        \]
        In both cases a subset $W$ corresponds to the objects $X$ with $\supp_{R_\A}X\subseteq W$.
    \end{mainthm}

    \Needspace{8\baselineskip}
    \begin{definition}[Homological comparison]\label{def:homological}
        For an essentially small rigid tt-category $\K$, let $h\colon\K\to\operatorname{mod}\text{-}\K$ be the Yoneda embedding into the finitely presented additive functors $\K^{\rm op}\to\mathrm{Ab}$ with Day convolution. Balmer's \emph{homological spectrum} $\Spch(\K)$ consists of the maximal proper Serre tensor ideals $\B$ of $\operatorname{mod}\text{-}\K$. The sets $\{\B\mid h(X)\notin\B\}$ for $X\in\K$ form a basis of closed sets. The \emph{Nerves of Steel} conjecture for $\K$ asks whether the homological comparison map
        \[
        \varphi_\K\colon\Spch(\K)\longrightarrow\Spc(\K),\qquad
        \B\longmapsto h^{-1}(\B)
        \]
        is a homeomorphism \cite[Remarks~3.4 and~5.15]{Bal20}.
    \end{definition}

    \Needspace{13\baselineskip}
    \begin{mainthm}[Nerves of Steel and the Nakano--Vashaw--Yakimov conjecture]\label{main:homological}
        Let $\A$ be a symmetric finite tensor category over any field $k$. The maps
        \[
        \begin{aligned}
            \Spch(\underline\A)&\xrightarrow{\ \varphi\ }\Spc(\underline\A)
            \xrightarrow{\ \rho\ }\Proj R_\A\simeq\Proj H_\A,\\
            \Spch(\Db(\A))&\xrightarrow{\ \varphi\ }\Spc(\Db(\A))
            \xrightarrow{\ \rho\ }\Sp R_\A\simeq\Sp H_\A
        \end{aligned}
        \]
        are homeomorphisms. In the stable category, $V$ is a support datum and the inverse of $\rho$ is
        \[
        \eta\colon\Proj R_\A\longrightarrow\Spc(\underline\A),\qquad
        \p\longmapsto\{X\in\underline\A\mid\p\notin V(X)\}.
        \]
        In particular, \cite[Conjecture~9.1]{NVY25} holds for $\A$. The assignment
        \[
        \mathcal I\longmapsto\bigcup_{X\in\mathcal I} V(X)
        \]
        identifies the thick tensor ideals of $\underline\A$ with the specialization-closed subsets of $\Proj R_\A$ and takes ideal products to intersections.
    \end{mainthm}

    \Needspace{7\baselineskip}
    \begin{mainthm}[Comparison forces finite generation]\label{main:fg}
        Let $\A$ be a finite tensor category over any field. Stable comparison takes values in $\Proj R_\A$ if and only if $R_\A$ is a finitely generated $k$-algebra and every $\Ext^\bullet_\A(Y,Z)$ is finite over it. In particular, the cohomological comparison conjecture \cite[Conjecture~E(a)]{NVY24} for $\A$ implies \textup{(EO)} for $\A$.
    \end{mainthm}

    By Corollary~\ref{nc:gt}, comparison also forces $X\otimes S\otimes Y$ to be nonprojective for some simple $S$ whenever $X,Y$ are periodic indecomposables with the same singleton support.

    \Needspace{10\baselineskip}
    \begin{definition}[Half-braidings and strong central generation]\label{def:central}
        In $\A$ or $\underline\A$, a \emph{half-braiding} on $X$ is a family of isomorphisms $c_M\colon X\otimes M\xrightarrow{\sim} M\otimes X$, natural in $M$, satisfying the following identities with associativity and unit constraints suppressed.
        \[
        c_{\one}=\id_X,\qquad
        c_{M\otimes N}=(\id_M\otimes c_N)\circ(c_M\otimes\id_N).
        \]
        A stable object is \emph{strongly central} if some representative $X$ admits a half-braiding $c$ in $\A$. Equivalently, it is represented by $F(X,c)$ for the forgetful functor $F\colon\Z\to\A$ from the Drinfeld center. An ideal generated by strongly central objects is \emph{strongly centrally generated}.
    \end{definition}

    Negron--Pevtsova \cite[Question~4.2]{NP23} ask whether every stable ideal is strongly centrally generated.

    \Needspace{14\baselineskip}
    \begin{mainthm}[Central generation and reduction to the braided case]\label{main:braided}
        \textup{(i)} Let $\A$ be a finite tensor category over a perfect field $k$. Every thick two-sided ideal of $\underline\A$ is strongly centrally generated. More precisely, if $L$ is left adjoint to $F$, then for each $X\in\A$ with right dual $X^*$,
        \[
        \ii X=\ii{FL(X\otimes X^*)}\qquad\text{in }\underline\A .
        \]

        \textup{(ii)} Let $k$ be perfect. If stable comparison is a homeomorphism for $\Z$, then it is a homeomorphism for $\A$. Consequently, the cohomological comparison conjecture holds for all finite tensor categories over $k$ if and only if it holds for all braided finite tensor categories over $k$. This equivalence holds for both stable and bounded derived categories.
    \end{mainthm}

    \Needspace{10\baselineskip}
    \begin{mainthm}[Comparison and the Jacobson property]\label{nc:jacobson}
        Let $\A$ be a braided finite tensor category over any field and assume \textup{(EO)}. Stable comparison is a homeomorphism if and only if $\A$ has the \hyperref[def:tpp]{tensor product property} and $\Spc(\underline\A)$ is \hyperref[def:jacobson]{Jacobson}. On the subspaces of closed points, comparison is a homeomorphism if and only if the tensor product property holds.

        If $k$ is perfect and \textup{(EO)} holds for every braided finite tensor category over $k$, then the cohomological comparison conjecture \cite[Conjecture~E(a)]{NVY24} holds for every finite tensor category over $k$ if and only if every braided one has the tensor product property and a Jacobson stable spectrum.
    \end{mainthm}

    \Needspace{9\baselineskip}
    \subsection*{Known cases and scope}
    Benson, Iyengar and Krause proved stable stratification for finite groups \cite[Theorem~10.3]{BIK11a}. Benson, Iyengar, Krause and Pevtsova extended it to finite group schemes \cite[Theorem~10.1]{BIKP18}. For symmetric finite tensor categories, Bergh proves \textup{(EO)} in characteristic zero \cite[Theorem~4.3]{Ber23}, and \cite[Corollary~B]{CFG26} proves it over algebraically closed fields of odd positive characteristic. Theorem~\ref{thm:two-eo} proves it in characteristic two. Theorem~\ref{thm:symmetric-eo} combines these cases over arbitrary fields.

    Over an algebraically closed field of characteristic zero the tensor product property follows from \cite[Corollary~4.10]{BPW24a}. Over an algebraically closed field of characteristic two, Aguilar, Allred, Magland and Martin prove the tensor product property and stable comparison for $\Ver_8^+$ and identify the spectrum of $\Ver_8$ via the inclusion \cite[Theorems 4.24, 5.2 and 5.3]{AAMM26}.

    In the noncommutative setting, Nakano, Vashaw and Yakimov prove stable comparison for Benson--Witherspoon Hopf algebras and for $\operatorname{Coh}(G)$ with convolution, where $G$ is a finite group scheme over an algebraically closed field. Both cases follow from their theorem on Plavnik--Witherspoon co-smash products \cite[Theorem~9.1.1 and Propositions~9.2.1 and~9.3.1]{NVY24}. For $\operatorname{Coh}(G)$, Negron and Pevtsova compute the stable spectrum over perfect fields \cite[Theorem~10.3]{NP23}. Over $\mathbb C$, Negron and Pevtsova use cohomological support to compute the stable spectra of standard bosonized quantum complete intersections and small quantum Borels of type~$A$ at roots of unity of odd order \cite[Theorems~8.2 and~8.5]{NP23}. Over $\overline{\mathbb F}_p$ they also treat the Drinfeld double of the first Frobenius kernel of a Borel subgroup of an almost simple algebraic group \cite[Section~3.4 (F3) and Theorem~8.9]{NP23}.

    \subsection*{Outline of paper}
    Section~\ref{nc:supports} relates stable and derived comparison by the Buchweitz equivalence and describes comparison fibres by localization. Section~\ref{nc:cuts} deduces finite generation from avoidance of the origin (Theorem~\ref{main:fg}), gives a generation criterion for comparison (Theorem~\ref{nc:main}) and characterizes the generalized tensor product property. Section~\ref{sec:central} proves Theorem~\ref{main:braided} by constructing strongly central generators and using them to distinguish primes. Section~\ref{nc:products} proves Theorem~\ref{nc:jacobson}, which relates comparison in the braided case to the tensor product and Jacobson properties.

    Section~\ref{local} proves the finite generation assertion of Theorem~\ref{main}, using Appendix~\ref{sectwo} in characteristic two. We then prove indecomposability of point categories by completion, transfer minimality along tt-functors and descend it to both factors of a Deligne product. Section~\ref{sec:relative} uses polynomial internal cohomology to prove a relative generation theorem. Its application to exterior algebras gives Theorem~\ref{comp:zero} in characteristic zero.

    In positive characteristic, Section~\ref{enlarge} treats a dg enlargement and Section~\ref{sec:wreath} treats permutation actions by diagonal restriction. In Section~\ref{groups}, Balmer's detection theorem for elementary abelian subgroups reduces minimality over the origin to a calculation with Bocksteins (Lemma~\ref{components}). Reconstruction and descent give stable stratification for categories with a fibre functor to a higher Verlinde category (Theorem~\ref{comp:internal}). The fibre functor theorem \cite[Theorem~B]{CF26a} then gives Corollary~\ref{comp:positive}. Section~\ref{sec:finish} treats arbitrary fields and the derived origin, completing the proof of Theorem~\ref{main}. Section~\ref{sec:homological} deduces cohomological comparison and Nerves of Steel, proving Theorem~\ref{main:homological}.

    Appendix~\ref{app:stablecenter} treats central generation over arbitrary fields (Theorem~\ref{main:central}). We give a counterexample to strong central generation over each imperfect field and construct generators with stable half-braidings using an idea from proxy smallness of the diagonal \cite{BILP22}.

    \Needspace{8\baselineskip}
    \section{Two-sided ideals and comparison fibres}\label{nc:supports}

    We work over an arbitrary field in this section and the next. We first relate derived and stable comparison, then describe the comparison fibres under a finiteness hypothesis.

    \Needspace{4\baselineskip}
    \begin{definition}[Monoidal triangulated categories, ideals and primes]\label{def:mt}
        An \emph{mt-category} is a monoidal triangulated category, i.e., a triangulated category with a biexact monoidal structure. An \emph{mt-functor} is an exact strong monoidal functor. In the symmetric case we use \emph{tt-category} and require \emph{tt-functors} to preserve the symmetry.

        An \emph{ideal} is a thick two-sided tensor ideal unless otherwise specified. It is \emph{minimal} if it is nonzero and contains no smaller nonzero ideal. A proper ideal $\PP$ is \emph{prime} if $Y\otimes W\otimes Z\in\PP$ for every $W$ implies $Y\in\PP$ or $Z\in\PP$.
    \end{definition}

    Unless designated big, tt-categories are essentially small and rigid. Big mt- and tt-categories are rigidly-compactly generated. Their tensor products preserve coproducts in each variable, the unit is compact, and the compact objects generate and coincide with the rigid objects. In a big category $\T$ the following rigidity arguments apply to its compact part $\K=\T^c$.

    \Needspace{4\baselineskip}
    \begin{notation}[Duals, graded maps and simple objects]\label{def:dual}
        Write $X^*$ for the right dual, with evaluation $\ev_X\colon X\otimes X^*\to\one$ and coevaluation $\one\to X^*\otimes X$. We use $\Hom^d(X,Y)\coloneq\Hom(X,\Sigma^dY)$ and $\Hom^\bullet(X,Y)\coloneq\bigoplus_{d\in\mathbb Z}\Hom^d(X,Y)$.

        Let $S_i$ run through representatives of the simple objects of $\A$. Write $D\coloneq\bigoplus_i S_i$ and use the same symbols for their stable images.
    \end{notation}

    In a rigid mt-category the triangle identities exhibit $X$ as a retract of $X\otimes X^*\otimes X$ and $X^*$ as a retract of $X^*\otimes X\otimes X^*$. Thus ideals are closed under right duals and
    \[
    \mathcal I\cap\mathcal J
    =\thick\{X\otimes Y\mid X\in\mathcal I,\ Y\in\mathcal J\}.
    \]
    Disjoint ideals therefore annihilate one another and are orthogonal in all degrees by adjunction. In a tt-category symmetry gives $\ii X\cap\ii Y=\ii{X\otimes Y}$ \cite[Propositions~4.4 and~4.9]{Bal05}.

    In the stable category it suffices to test primality with $W=D$ since the $S_i$ thickly generate.

    \subsection{The ring of scalars}\label{nc:scalars}
    \begin{definition}[Finiteness over the categorical center]\label{def:fg}
        We say that $\A$ satisfies the \emph{finiteness hypothesis} if $R_\A$ is a finitely generated $k$-algebra and $\Ext^\bullet_\A(X,Y)$ is finite over $R_\A$ via the left action for all $X,Y\in\A$.
    \end{definition}

    This implies \textup{(EO)} since $H_\A$ is then finite over $R_\A$. For braided $\A$ the converse follows by rigidity and $R_\A=H_\A^{\rm ev}$.

    Scalar extension preserves finite tensor categories over any field $k$. For finite extensions, factor through the maximal separable subextension and use \cite[Example~5.1.3(1)]{CEOP23} for the separable step and \cite[Proposition~4.4(3)]{CS26} for the purely inseparable step. Thus $\A$ is absolute by \cite[Proposition~5.2.3]{CEOP23}.

    For any finite tensor category, \textup{(EO)} descends from $\bar k$ to $k$. Indeed, a resolution of $\one$ by finite projectives gives
    \[
    \bar k\otimes_k\Ext^\bullet_\A(\one,M)\simeq
    \Ext^\bullet_{\A_{\bar k}}(\one,M_{\bar k})
    \]
    compatibly with products and the cohomology action. Choose finitely many elements of $H_\A$ whose scalar extensions span a set of algebra generators of $H_{\A_{\bar k}}$. They generate $H_\A$ by faithful flatness. The same argument applies to module generators for each $M$.

    By absoluteness $\A\boxtimes\A^{\rm rev}$ is rigid by \cite[Theorem~6.2.1]{CEOP23}. Hence $\Z$ is a finite tensor category and the forgetful functor $F\colon\Z\to\A$ has exact left and right adjoints \cite[Theorem~3.8, Section~4.1 and Corollary~4.9]{Shi17}.

    The functor $F$ induces $u\colon R_{\Z}\to R_\A$ since the half-braidings identify the two actions of each extension term by term, as in \cite[Lemma~3.4.1]{NVY24}. If $\Z$ satisfies \textup{(EO)}, the adjunction argument of \cite[Proposition~3.3(i) and proof of Corollary~4.2]{NP22} gives the finiteness hypothesis for $\A$. Indeed, for the exact right adjoint $U$ of $F$ we have
    \[
    \Ext^\bullet_\A(\one,M)\simeq\Ext^\bullet_{\Z}(\one,UM)
    \]
    as $R_{\Z}$-modules via $u$. Thus $H_\A$ and its $R_{\Z}$-submodule $R_\A$ are finite over the noetherian ring $R_{\Z}$. Rigidity gives the assertion for all Ext groups.

    For homogeneous $h\in R_\A$ the difference of its left and right actions vanishes on simples and is uniformly nilpotent on objects of $\A$. Indeed, choose a finite-dimensional algebra $\Lambda$ presenting $\A$ and filter each object by radical powers. The difference vanishes on each layer and exponents add across short exact sequences by naturality and the long exact sequence of Ext. Thus the Loewy length of $\Lambda$ suffices. In particular the two actions give the same support.

    \Needspace{12\baselineskip}
    \subsection{The Buchweitz equivalence and comparison}\label{derived}
    \begin{definition}[Perfect complexes, cones and comparison]\label{def:comparison}
        Write $\operatorname{Perf}(\A)\coloneq\mathrm K^b(\operatorname{proj}\A)$ for the ideal of perfect complexes in $\Db(\A)$ and $\m_\A\coloneq R_\A^{>0}$ for the origin. For $c\in R_\A$ homogeneous of degree $e$, let $\cone(c)$ be the cone of $\Sigma^{-e}\one\xrightarrow{c}\one$. For an ideal $\mathfrak a$ with ordered homogeneous generators $c_1,\ldots,c_n$, put
        \[
        \cone(\mathfrak a)\coloneq\cone(c_1,\ldots,c_n)
        \coloneq\cone(c_1)\otimes\cdots\otimes\cone(c_n).
        \]

        Balmer first defined the graded comparison map for tt-categories \cite[Definition~5.1]{Bal10}. For $\K=\Db(\A)$ or $\underline\A$, the comparison map $\rho\colon\Spc(\K)\to\Sp R_\A$ is characterized by the following equivalence \cite[Theorem~B(a)]{NVY24}
        \[
        c\in\rho(\PP)\quad\Longleftrightarrow\quad\cone(c)\notin\PP .
        \]
    \end{definition}

    Each $\cone(c)$ commutes up to isomorphism with every simple by the defining equalizer for $R_\A$. Thus membership of $\cone(c)\otimes Y$ in a prime permits insertion of any simple between the factors, hence any object. In particular
    \[
    \cone(c)\otimes Y\notin\PP
    \quad\Longleftrightarrow\quad c\in\rho(\PP)\ \text{and}\ Y\notin\PP ,
    \]
    and likewise on the right.

    \Needspace{11\baselineskip}
    \begin{proposition}[Buchweitz equivalence and the origin]\label{nc:origin}
        For any finite tensor category $\A$, the stalk functor induces an equivalence of mt-categories
        \[
        \underline\A\xrightarrow{\ \sim\ }\Db(\A)/\operatorname{Perf}(\A).
        \]
        Inverse image along the quotient identifies the ideals of $\underline\A$ with the nonzero ideals of $\Db(\A)$, sending zero to $\operatorname{Perf}(\A)$.

        Derived comparison extends stable comparison by sending the zero ideal to $\m_\A$. It is a homeomorphism if and only if stable comparison induces a homeomorphism onto $\Proj R_\A$.
    \end{proposition}
    \begin{proof}
        Since $\A$ is Frobenius, Buchweitz's theorem gives the equivalence \cite[Proposition~2.2]{BIKP21a}. It is monoidal by construction and takes stable representatives of Yoneda classes to their images in the quotient.

        Let $P$ be a projective generator of $\A$. For $0\ne Y\in\A$, the object $Y\otimes P$ is again a projective generator since $\Hom_\A(Y\otimes P,-)\simeq\Hom_\A(P,Y^*\otimes-)$ is exact and faithful. Thus for $0\ne X\in\Db(\A)$, K\"unneth and projectivity of the cohomology objects give
        \[
        X\otimes P\simeq\bigoplus_i\Sigma^{-i}\bigl(H^i(X)\otimes P\bigr).
        \]
        Choosing $i$ with $H^i(X)\ne0$ shows that $\ii X$ contains $\operatorname{Perf}(\A)$. The Verdier correspondence now identifies stable ideals with all nonzero derived ideals.

        By rigidity all ideals are semiprime \cite[Proposition~4.1.1]{NVY22}, so primes are precisely the meet-prime elements of the ideal lattice \cite[Proposition~4.7]{DDM26}. Adjoining zero below $\operatorname{Perf}(\A)$ therefore adds exactly one prime, namely zero. Since supports restrict to the supports of the quotient objects, we obtain a homeomorphism
        \[
        \Spc(\underline\A)\simeq\Spc(\Db(\A))\setminus\{0\}.
        \]
        The cone criterion identifies the restriction of derived comparison with stable comparison and gives $\rho(0)=\m_\A$. On each side every nonempty closed subset contains the added point. Thus a homeomorphism restricts to one on the complements, and a homeomorphism on the complements extends uniquely across the added points.
    \end{proof}

    \subsection{Stable support and localization}\label{nc:quotient}
    Throughout this subsection assume the finiteness hypothesis of Definition~\ref{def:fg}. For nonsemisimple $\A$, passage to nonnegative stable Ext only takes a quotient in degree zero. This gives weak finite generation over the full categorical center, itself finite over $R_\A$ as a submodule of $H_\A$. Thus stable comparison misses the irrelevant ideal \cite[Theorem~B(c)]{NVY24}. This persists on passing to the even part since the square of a homogeneous element outside a prime remains outside it. The semisimple case is vacuous.

    To see the field independence directly, first observe that support detects projectivity. If $V(M)=\varnothing$, a power of $\m_\A$ kills $\id_M$. Thus $\Ext^\bullet_\A(D,M)$ is finite-dimensional by the finiteness hypothesis. A minimal injective resolution terminates since $D$ contains every simple, so $M$ is projective by the Frobenius property. Now take a product of cones on homogeneous generators of $\m_\A$. Each generator acts with square zero on its own cone by the cone triangle. Since the other factors lie in $\thick(\one)$, the product belongs to the thick subcategory generated by that cone. Hence the generator acts nilpotently on the product. The product therefore vanishes stably. A prime over $\m_\A$ would avoid it by Definition~\ref{def:comparison} and the formula following it.

    \begin{definition}[Stable localization and \texorpdfstring{$\p$}{p}-torsion objects]\label{def:torsion}
        For $\p\in\Proj R_\A$, write $(-)_{(\p)}$ for homogeneous localization at $\p$. Let $\underline\A_\p$ be the idempotent completion of the localization of $\underline\A$ at homogeneous elements outside $\p$, using the left action.

        An object $M\in\underline\A_\p$ is \emph{$\p$-torsion} if there exists $a\ge1$ such that $r\otimes\id_M=0$ for every homogeneous $r\in\p^a$. We write
        \[
        \J_\p\coloneq\{M\in\underline\A_\p\mid \p^a\id_M=0\text{ for some }a\ge1\}
        \]
        for the ideal of all such objects.
    \end{definition}

    For $X,Y\in\A$ we have
    \begin{equation*}
        \Ext^\bullet_\A(X,Y)_{(\p)}
        \xrightarrow{\ \sim\ }
        \Hom^\bullet_{\underline\A}(X,Y)_{(\p)}
        =\Hom^\bullet_{\underline\A_\p}(X,Y).
    \end{equation*}
    Indeed the map is an isomorphism in positive degrees before localization. Multiplication by powers of a positive denominator moves any degree into that range. Hence the localized Hom groups are finite over $(R_\A)_{(\p)}$, even for summands. Thus $X$ survives at $\p$ exactly when $\p\in V(X)$.

    The kernel of localization is the two-sided ideal generated by the cones of denominators. Indeed each killed object splits off the cone of a denominator acting on it. Conversely, denominator cones commute with simples, so the thick right ideal they generate is two-sided. Thus the localization is monoidal. The cone triangles show that the Verdier quotient inverts the denominators, so it has the same universal property before idempotent completion.

    \Needspace{11\baselineskip}
    \begin{lemma}[Stable support]\label{nc:support}
        The comparison $\rho\colon\Spc(\underline\A)\to\Proj R_\A$ is surjective and is a homeomorphism if injective. For $Y,Z\in\underline\A$,
        \begin{align}
            \rho(\supp Y)&=V(Y),\label{nc:image}\\
            \supp(\cone(c)\otimes Y)&=\rho^{-1}V_+(c)\cap\supp Y,\label{nc:cones}\\
            \supp(Y\otimes D\otimes Z)&=\supp Y\cap\supp Z.\label{nc:middle}
        \end{align}
        Formula \eqref{nc:cones} also holds on the right.
    \end{lemma}
    \begin{proof}
        Definition~\ref{def:comparison} gives \eqref{nc:cones} on either side. Since $D$ thickly generates and every ideal is semiprime, De Deyn--Miller \cite[Example~5.8(c)]{DDM26} give
        \[
        \ii Y\cap\ii Z=\ii{Y\otimes D\otimes Z}.
        \]
        Taking prime supports gives \eqref{nc:middle}, as in \cite[proof of Lemma~A.3.1]{NVY23}.

        Cai--Vashaw prove \eqref{nc:image} over algebraically closed fields \cite[Proposition~8.5]{CV26}. Their proof extends to our setting since the projectivity test above applies and the closed-point step in \cite[Proposition~8.3]{CV26} only requires that $\Proj R_\A$ be Jacobson. We give a direct proof adapting \cite[Proposition~2.7]{Lau23}. If $Y\notin\PP$, no scalar outside $\rho(\PP)$ kills $\id_Y$, by the cone triangle. Conversely let $\p\in V(Y)$ and work in $\underline\A_\p$.
        The image of $Y$ is nonzero and cutting by generators of $\p$ preserves nonvanishing. At each step, for the current nonzero object $W$ and generator $c$, the cokernel of multiplication by $c$ on the localized $\End^\bullet(W)$ is nonzero by graded Nakayama and embeds up to shift into $\Hom^\bullet(W,\cone(c)\otimes W)$. Thus $\cone(\p)\otimes Y$ lies outside the kernel. By semiprimeness there is a prime in the original category containing the kernel and avoiding $\cone(\p)\otimes Y$. It avoids $Y$ and every factor of $\cone(\p)$ but contains all denominator cones, so it maps to $\p$.

        Taking $Y=\one$ in \eqref{nc:image} gives surjectivity. A bijective comparison is closed by the same formula, since closed subsets are intersections of object supports.
    \end{proof}

    For $0\ne X\in\Db(\A)$ we likewise have $\rho(\supp X)=V(\Ann_{R_\A}\id_X)$. Both sets contain $\m_\A$. Away from it, inverting a positive denominator kills perfect complexes, so Proposition~\ref{nc:origin} identifies the localized graded maps with the corresponding stable maps and \eqref{nc:image} applies.

    For principal ideals \cite[Theorem~4.11]{DDM26} gives
    \begin{equation}\label{nc:sep}
        Y\in\ii X\quad\Longleftrightarrow\quad \ii Y\subseteq\ii X
        \quad\Longleftrightarrow\quad \supp Y\subseteq\supp X .
    \end{equation}

    \step{Local torsion}
    By Section~\ref{nc:scalars}, either action gives the same ideal $\J_\p$ in Definition~\ref{def:torsion}. Every ideal of $\J_\p$ is also an ideal of $\underline\A_\p$. Indeed, for $M$ in it and arbitrary $A$, the object $A\otimes M$ is a retract of $(A\otimes M\otimes M^*)\otimes M$, and similarly on the right.

    Locally $\J_\p=\ii{\cone(\p)}$. Each generator squared kills its cone, and the product is built from each factor. Conversely, if $r_1,\ldots,r_c$ generate $\p$ and $\p^a$ acts by zero on $M$, successive splittings exhibit $M$ as a summand of $\cone(r_1^a,\ldots,r_c^a)\otimes M$. The octahedral axiom reduces the powers to the original generators.

    \Needspace{13\baselineskip}
    \begin{definition}[Periodicity]\label{def:periodic}
        A nonzero object $X\in\underline\A$ is \emph{periodic} if $\Sigma^d X\simeq X$ for some $d>0$.
    \end{definition}

    \begin{lemma}[Comparison fibres]\label{nc:point}
        For $\p\in\Proj R_\A$ the fibre of stable comparison over $\p$ is a singleton if and only if $\J_\p$ is minimal.

        If $\p$ is closed, localization induces an equivalence
        \[
        \{Y\in\underline\A\mid V(Y)\subseteq\{\p\}\}
        =\ii{\cone(\p)}\ \xrightarrow{\ \sim\ }\ \J_\p .
        \]
        Every nonzero object of $\J_\p$ is periodic.
    \end{lemma}
    \begin{proof}
        By \eqref{nc:image}--\eqref{nc:cones}, $\cone(\p)$ survives localization at $\p$.

        For $0\ne M\in\J_\p$, lift $M\oplus\Sigma M$ to a global $Y$ by taking the cone of the complementary projector on a localized object and clearing a homogeneous denominator. If $M$ does not generate $\cone(\p)$, the inverse image of $\ii M$ contains $Y$ and every denominator cone but avoids $\cone(\p)$. By prime separation some prime over $\p$ contains $Y$. Another avoids $Y$ by \eqref{nc:image} since $Y$ survives locally.

        Conversely, two distinct primes over $\p$ differ on some $X$ and hence on $\cone(\p)\otimes X$. This object survives localization by \eqref{nc:image}. The quotient by the prime containing it, followed by idempotent completion, factors through the localization and still detects $\cone(\p)$. Thus $\J_\p$ is not minimal.

        Now suppose $\p$ is closed. By \eqref{nc:image}--\eqref{nc:cones},
        $\supp\cone(\p)=\rho^{-1}(\overline{\{\p\}})=\rho^{-1}(\{\p\})$.
        The displayed equality follows from \eqref{nc:sep}.

        Every denominator acts invertibly up to shift on objects supported at $\p$ by \eqref{nc:cones}, so localization preserves graded maps into them. By full faithfulness and idempotent completeness the image is closed under summands. Since every local object is a summand of a localized object, the image is a two-sided ideal, hence precisely the local ideal generated by $\cone(\p)$.

        A homogeneous element of positive degree outside $\p$ therefore gives a period for each nonzero object of $\J_\p$, cf.\ \cite[Corollary~3.2]{BPW24a}.
    \end{proof}

    \Needspace{15\baselineskip}
    \section{Finite generation and comparison}\label{nc:cuts}
    \subsection{Finite generation and the origin}\label{nc:finite}
    \begin{theorem}[A criterion for finite generation]\label{thm:cones-fg}
        Let $\A$ be a finite tensor category over any field. The following are equivalent.
        \begin{enumerate}\setlength{\itemsep}{1pt}\setlength{\parsep}{0pt}\setlength{\topsep}{3pt}
            \item[\textup{(i)}] Stable comparison misses $\m_\A$.
            \item[\textup{(ii)}] Some finite tensor product of cones of homogeneous elements of $R_\A$ of positive degree vanishes in $\underline\A$.
            \item[\textup{(iii)}] The finiteness hypothesis of Definition~\ref{def:fg} holds.
        \end{enumerate}
    \end{theorem}
    \begin{proof}
        Suppose \textup{(i)} holds. Consider all ordered products in \textup{(ii)}, including the empty product $\one$. If none vanished, they would form a multiplicative set. By Zorn's lemma there would be an ideal $\PP$ maximal among those disjoint from this set. It would be prime by \cite[Theorem~2.1.1]{NVY24} and would avoid each individual cone. The cone criterion would give $\rho(\PP)=\m_\A$, a contradiction.

        Assume \textup{(ii)} and write the vanishing product as $\cone(r_n)\otimes\cdots\otimes\cone(r_1)$. Put $S\coloneq k[r_1,\ldots,r_n]\subseteq R_\A$. For $Y,Z\in\A$ work in $\Db(\A)$ and set
        \[
        X_0\coloneq Z,\qquad X_i\coloneq\cone(r_i)\otimes X_{i-1},\qquad
        E_i\coloneq\Hom^\bullet_{\Db(\A)}(Y,X_i).
        \]
        By Proposition~\ref{nc:origin}, $X_n$ is perfect. Since projectives are injective, $E_n$ is finite-dimensional over $k$. Applying $\Hom^\bullet(Y,-)$ to the cone triangles gives a graded $S$-linear sequence exact in each degree
        \[
        E_{i-1}^{j-\deg r_i}\xrightarrow{\ r_i\ }E_{i-1}^j\longrightarrow E_i^j\qquad(j\in\mathbb Z),
        \]
        where the first map is the left action on the target. If $E_i$ is finite over $S$, so is its submodule $E_{i-1}/r_iE_{i-1}$ since $S$ is noetherian. Homogeneous lifts of its generators generate $E_{i-1}$ by induction on degree, as $E_{i-1}$ is bounded below and $\deg r_i>0$. Descending induction now gives finiteness of $E_0=\Ext^\bullet_\A(Y,Z)$ over $S$. Taking $Y=Z=\one$ shows that $H_\A$ is finite over $S$, hence so is its $S$-submodule $R_\A$. This proves \textup{(iii)}.

        The implication \textup{(iii)}$\Rightarrow$\textup{(i)} is \cite[Theorem~B(c)]{NVY24}, as in Section~\ref{nc:quotient}.
    \end{proof}

    \begin{proof}[Proof of Theorem~\ref{main:fg}]
        The first assertion follows from Theorem~\ref{thm:cones-fg}. Under \cite[Conjecture~E(a)]{NVY24}, $\rho$ misses $\m_\A$, so finiteness over $R_\A$ gives \textup{(EO)} by Section~\ref{nc:scalars}.
    \end{proof}

    \Needspace{14\baselineskip}
    \subsection{Detecting injectivity}\label{nc:tests}
    \begin{theorem}[A generation criterion]\label{nc:main}
        Let $\A$ be a finite tensor category over any field $k$. The following are equivalent.
        \begin{enumerate}\setlength{\itemsep}{1pt}\setlength{\parsep}{0pt}\setlength{\topsep}{3pt}
            \item[\textup{(i)}] The comparison $\Spc(\Db(\A))\to\Sp R_\A$ is a homeomorphism.
            \item[\textup{(ii)}] Stable comparison induces a homeomorphism $\Spc(\underline\A)\xrightarrow{\sim}\Proj R_\A$.
            \item[\textup{(iii)}] The finiteness hypothesis of Definition~\ref{def:fg} holds and for every $\p\in\Proj R_\A$ and every indecomposable $X\in\underline\A$ with irreducible support $V(X)=V_+(\p)$ and a nonzero stable map to $\one$, one has
            \[
            \cone(\p)\in\ii X .
            \]
        \end{enumerate}
    \end{theorem}
    \begin{proof}
        Proposition~\ref{nc:origin} identifies \textup{(i)} and \textup{(ii)}. By Theorem~\ref{main:fg}, \textup{(ii)} implies the finiteness hypothesis in \textup{(iii)}. Under this hypothesis, Lemma~\ref{nc:support} reduces \textup{(ii)} to injectivity of stable comparison.

        If comparison is injective, then for $\p$ and $X$ as in \textup{(iii)}, $X$ and $\cone(\p)$ have the same prime support by \eqref{nc:image}--\eqref{nc:cones}. Hence $\cone(\p)\in\ii X$ by \eqref{nc:sep}.

        Conversely, assume \textup{(iii)}. Suppose two primes $\PP,\PP'$ over $\p$ differ on $Y\in\PP\setminus\PP'$. Put $M\coloneq\cone(\p)\otimes Y$. By \eqref{nc:cones}, $M\in\PP\setminus\PP'$. In the Verdier quotient by $\PP'$ the evaluation $M\otimes M^*\to\one$ is nonzero by the triangle identities. Choose an indecomposable summand $X$ of $M\otimes M^*$ on which it remains nonzero. Then
        \[
        X\in\PP\setminus\PP',\qquad
        \underline{\Hom}_\A(X,\one)\ne0,\qquad
        \p\in V(X)\subseteq V_+(\p).
        \]
        Thus $V(X)=V_+(\p)$ by closedness. The generation condition now gives $\cone(\p)\in\ii X\subseteq\PP$, contradicting $\rho(\PP)=\p$ by \eqref{nc:cones}.
    \end{proof}

    \Needspace{10\baselineskip}
    \subsection{The generalized tensor product property}\label{nc:general-product}
    In this subsection we assume the finiteness hypothesis of Definition~\ref{def:fg}.
    \begin{definition}[Generalized tensor product property]\label{def:gtpp}
        We say that $\A$ has the \emph{generalized tensor product property} if for all $A,B\in\A$
        \begin{equation}\label{nc:gtpp}
            V(A\otimes D\otimes B)=\bigcup_i V(A\otimes S_i\otimes B)=V(A)\cap V(B).
        \end{equation}
    \end{definition}

    If $\rho$ is injective, applying $\rho$ to \eqref{nc:middle} and using \eqref{nc:image} gives \eqref{nc:gtpp}. We can test this necessary condition at closed points.

    \Needspace{7\baselineskip}
    \begin{corollary}[The simple middle factor]\label{nc:gt}
        The generalized tensor product property holds if and only if each pair of periodic indecomposables $X,Y$ over $k$ with the same singleton support admits a simple $S_i$ with $X\otimes S_i\otimes Y$ nonprojective.
    \end{corollary}
    \begin{proof}
        Necessity and the inclusion from left to right follow from detection and \eqref{nc:image}--\eqref{nc:middle}. At a common closed point $\p$ choose nonprojective indecomposable summands of $\cone(\p)\otimes A$ and $B\otimes \cone(\p)$. By \eqref{nc:image}--\eqref{nc:cones} both have support $\{\p\}$ and hence are periodic by Lemma~\ref{nc:point}. The assumed nonvanishing yields
        \[
        \cone(\p)\otimes A\otimes S_i\otimes B\otimes \cone(\p)\ne0
        \]
        stably, so $\p\in V(A\otimes S_i\otimes B)$. Closed points suffice since the union is finite and $\Proj R_\A$ is Jacobson.
    \end{proof}

    \Needspace{10\baselineskip}

    \section{Central generation and the braided case}\label{sec:central}
    We first prove strong central generation over perfect fields. The generators come from the Drinfeld center, so membership in a stable prime can be tested there. This gives the reduction in Theorem~\ref{main:braided}.

    A half-braiding in $\A$ descends to $\underline\A$. The converse can fail even after changing the representative, as we show in Appendix~\ref{app:stablecenter}. This is why we use strongly central generators of Definition~\ref{def:central}, following \cite[Sections~2.1--2.2 and Definition~4.1]{NP23}.

    \Needspace{4\baselineskip}
    \begin{notation}[The enveloping category and its action]\label{def:action}
        The tensor reverse of $\A\boxtimes\A^{\rm rev}$ is $\mathcal E\coloneq\A^{\rm rev}\boxtimes\A$. Its right action on $\A$ is
        \[
        Y\cdot(U\boxtimes V)\coloneq U\otimes Y\otimes V.
        \]
    \end{notation}

    \Needspace{9\baselineskip}
    \begin{theorem}[Strong central generation over perfect fields]\label{thm:central}
        Let $k$ be perfect and $\A$ a finite tensor category over $k$. Every thick two-sided ideal of $\underline\A$ is strongly centrally generated. More precisely, if $L$ is left adjoint to the forgetful functor $F\colon\Z\to\A$, then for every $X\in\A$ with right dual $X^*$,
        \[
        \ii X=\ii{FL(X\otimes X^*)}\qquad\text{in }\underline\A .
        \]
    \end{theorem}
    \begin{proof}

        The category $\mathcal E$ is rigid by Section~\ref{nc:scalars}, or directly by \cite[Remark~3.9]{Shi17} over a perfect field. Writing the left action of $\A\boxtimes\A^{\rm rev}$ as the right action above and denoting right duals by $T^*$, we obtain from \cite[(4.2), (4.7), Lemma~4.4 and Section~4.4]{Shi17} the central monad $FL(Y)\simeq Y\cdot B$, where $B\coloneq\int^{T\in\A} T\boxtimes T^*\in\mathcal E$. By exactness of the right adjoints, $L$ and $F$ preserve projectives.

        For fixed $Y$, the functor $W\mapsto Y\cdot W$ is right exact by construction. For left exactness, use the right dual of $W$ in $\mathcal E$ to obtain
        \[
        \Hom_\A(V,Y\cdot W)\simeq\Hom_\A(V\cdot W^*,Y).
        \]
        A short exact sequence in $W$ gives a right exact sequence of the $V\cdot W^*$ in reverse order. Applying $\Hom_\A(-,Y)$ and varying $V$ proves left exactness.

        Every simple of $\mathcal E$ is a summand of some $S_i\boxtimes S_j$. To see this, present the two underlying abelian categories by finite-dimensional algebras. The radicals of the two algebras act trivially on a simple of their tensor product, since each generates a nilpotent ideal. Over a perfect field the semisimple quotients are separable, so their tensor product is semisimple. Its regular module is a direct sum of external products of simples, proving the claim.

        A composition series of $B$ therefore filters $FL(Y)$ by summands of $S_i\otimes Y\otimes S_j$. Each short exact sequence gives a stable triangle. Taking $Y\coloneq X\otimes X^*$ gives $FL(Y)\in\ii X$.

        For the reverse inclusion, let $\eta$ denote the adjunction unit and let $e\colon L(Y)\to\one$ be adjoint to the evaluation $\ev_X\colon X\otimes X^*\to\one$. Then $F(e)\eta_Y=\ev_X$. The composite
        \[
        X\xrightarrow{\id_X\otimes\operatorname{coev}_X} Y\otimes X
        \xrightarrow{\eta_Y\otimes\id_X} FL(Y)\otimes X
        \xrightarrow{F(e)\otimes\id_X} X
        \]
        is $\id_X$ by the triangle identity. Thus $X\in\ii{FL(Y)}$. It follows that every ideal $\mathcal I$ is generated by the strongly central objects $FL(X\otimes X^*)$ with $X\in\mathcal I$.
    \end{proof}

    \Needspace{14\baselineskip}
    \begin{theorem}[Comparison via the Drinfeld center]\label{thm:braided}
        Let $k$ be perfect. If stable comparison is a homeomorphism for $\Z$, then it is a homeomorphism for $\A$.
    \end{theorem}
    \begin{proof}
        We adapt the argument of Vashaw \cite[Proposition~2.1.3]{Vas24} to perfect fields. Since $F$ preserves projectives, it induces an exact monoidal functor on stable categories. If $F(U)\otimes F(V)\in\PP$, the half-braiding of $F(U)$ gives $F(U)\otimes M\otimes F(V)\in\PP$ for every $M$. Primality forces $F(U)\in\PP$ or $F(V)\in\PP$. Thus $F^{-1}(\PP)$ is prime, giving a map
        \[
        f\colon\Spc(\underline\A)\longrightarrow\Spc(\underline{\Z}),
        \qquad \PP\longmapsto F^{-1}(\PP).
        \]
        This map is continuous since $f^{-1}(\supp U)=\supp F(U)$. Let $L$ be left adjoint to $F$. By Theorem~\ref{thm:central}, for each $X\in\underline\A$ we have
        \[
        X\in\PP\quad\Longleftrightarrow\quad FL(X\otimes X^*)\in\PP
        \quad\Longleftrightarrow\quad L(X\otimes X^*)\in f(\PP).
        \]
        Thus $f$ is injective. This is where we use perfection of $k$, through the generation formula in Theorem~\ref{thm:central}.

        Write $u\colon R_{\Z}\to R_\A$ for the map induced by $F$ as in Section~\ref{nc:scalars}. Since $F(\cone(h))\simeq\cone(u(h))$ for each homogeneous $h\in R_{\Z}$, Definition~\ref{def:comparison} gives
        \[
        \rho_{\Z}(f(\PP))=u^{-1}\bigl(\rho_\A(\PP)\bigr).
        \]
        Since $u^{-1}(\m_\A)=\m_{\Z}$ and $\rho_{\Z}$ misses $\m_{\Z}$, the map $\rho_\A$ misses $\m_\A$. Theorem~\ref{main:fg} supplies the finiteness hypothesis for $\A$. Injectivity of $\rho_{\Z}$ and $f$ gives injectivity of $\rho_\A$, so Lemma~\ref{nc:support} finishes the proof.
    \end{proof}

    \begin{proof}[Proof of Theorem~\ref{main:braided}]
        Theorem~\ref{thm:central} proves \textup{(i)}. Under the hypotheses of \textup{(ii)}, Theorem~\ref{thm:braided} gives the implication from $\Z$ to $\A$. Since $\Z$ is braided, this proves the reduction for stable comparison. The converse is immediate. Proposition~\ref{nc:origin} gives the same equivalence for derived comparison.
    \end{proof}

    \Needspace{9\baselineskip}
    \section{The tensor product property in the braided case}\label{nc:products}

    \step{Standing assumptions}
    Through the proof of Theorem~\ref{nc:jacobson}, we assume that $\A$ is braided and satisfies \textup{(EO)}. For a fixed $\A$ the field $k$ is arbitrary.

    \Needspace{4\baselineskip}
    \begin{definition}[Tensor product property]\label{def:tpp}
        A braided finite tensor category $\A$ has the \emph{tensor product property} if
        \[
        V(X\otimes Y)=V(X)\cap V(Y)\qquad\text{for all }X,Y\in\A .
        \]
    \end{definition}

    Bergh, Plavnik and Witherspoon \cite[final question]{BPW24b} ask whether every braided finite tensor category satisfying \textup{(EO)} has this property. Their affine formulation is equivalent over any field. The supports are homogeneous cones containing the origin, and all maximal ideals together detect radical ideals in a finitely generated $k$-algebra. Since $D$ commutes with $Y$ and contains $\one$ as a summand, \eqref{nc:gtpp} reduces to this equality. For a periodic indecomposable, the affine support is irreducible of dimension one \cite[Theorem~3.1 and Proposition~3.3]{BPW24a}, so its projectivization is a single closed point. Hence Corollary~\ref{nc:gt} recovers \cite[Theorem~3.6, (1)$\Leftrightarrow$(5)]{BPW24a}. It suffices to check that $X\otimes Y$ is nonprojective for periodic indecomposables with the same singleton support.

    \Needspace{13\baselineskip}
    \begin{definition}[Jacobson spaces]\label{def:jacobson}
        A topological space is \emph{Jacobson} if every closed subset is the closure of its closed points.
    \end{definition}

    \Needspace{6\baselineskip}
    \begin{proposition}\label{nc:closed}
        For a braided $\A$, stable comparison induces a homeomorphism on closed points if and only if $\A$ satisfies the tensor product property.
    \end{proposition}
    \begin{proof}
        Assume the tensor product property. By \cite[Theorem~2.2.1, Proposition~8.1.1(b,c) and Corollary~8.1.2]{NVY24}, the map $\eta(\p)\coloneq\{Y\mid\p\notin V(Y)\}$ is a continuous section of $\rho$ with $\eta\rho(\PP)\subseteq\PP$. Thus $\eta\rho(\PP)$ is a specialization of $\PP$, so $\eta\rho$ fixes closed points. Since $\eta$ is an embedding, $\rho$ takes closed points to closed points. If $\p$ is closed, any specialization $\QQ$ of $\eta(\p)$ lies over $\p$, whence $\eta(\p)=\eta\rho(\QQ)\subseteq\QQ\subseteq\eta(\p)$. Thus $\rho$ and $\eta$ restrict to inverse homeomorphisms on closed points.

        Conversely, suppose $\rho$ is bijective on closed points. For periodic indecomposables $X,Y$ with $V(X)=V(Y)=\{\p\}$, both $\supp X$ and $\supp Y$ are nonempty closed sets by \eqref{nc:image}. Each contains a closed point since the spectrum is quasi-compact and $T_0$. Both points lie over $\p$, so they coincide. Thus $X\otimes Y$ is nonprojective by \eqref{nc:middle}, as required.
    \end{proof}

    \Needspace{6\baselineskip}
    \begin{proof}[Proof of Theorem~\ref{nc:jacobson}]
        Proposition~\ref{nc:closed} proves the assertion about closed points. If $\rho$ is a homeomorphism, it restricts to one on closed points, so $\A$ has the tensor product property. Moreover, $\Spc(\underline\A)$ is Jacobson since $\Proj R_\A$ is Jacobson.

        Conversely, assume the tensor product property and suppose $\Spc(\underline\A)$ is Jacobson. For each closed point $\PP$, the section $\eta$ in the proof of Proposition~\ref{nc:closed} satisfies $\eta\rho(\PP)=\PP$. By the definition of $\eta$, the closed sets $\supp X$ and $\rho^{-1}V(X)$ therefore agree on closed points. The Jacobson property gives $\supp X=\rho^{-1}V(X)$ for every $X$. Since prime supports distinguish points, $\rho$ is injective and hence a homeomorphism by Lemma~\ref{nc:support}.

        The assertion for all finite tensor categories now follows from Theorem~\ref{main:braided}\textup{(ii)}.
    \end{proof}

    \Needspace{9\baselineskip}
    \begin{corollary}[Finite generation via the Drinfeld center]\label{cor:braided-eo}
        Let $k$ be any field. If the cohomological comparison conjecture \cite[Conjecture~E(a)]{NVY24} holds for every braided finite tensor category over $k$, then every finite tensor category over $k$ satisfies \textup{(EO)}.
    \end{corollary}
    \begin{proof}
        Let $\A$ be a finite tensor category over $k$. Its Drinfeld center $\Z$ is a braided finite tensor category over $k$, so Theorem~\ref{main:fg} gives \textup{(EO)} for $\Z$. The adjunction in Section~\ref{nc:scalars} then gives the finiteness hypothesis of Definition~\ref{def:fg} for $\A$, hence \textup{(EO)}.
    \end{proof}

    \Needspace{15\baselineskip}
    \section{Point categories and transfer of minimality}\label{local}
    From now through Section~\ref{groups}, $\A$ is symmetric. We first prove the finite generation assertion of Theorem~\ref{main}.

    \begin{theorem}[Finite generation for symmetric tensor categories]\label{thm:symmetric-eo}
        Every symmetric finite tensor category $\A$ over any field $k$ satisfies \textup{(EO)}. In particular, $R_\A$ is a finitely generated $k$-algebra and $\Ext^\bullet_\A(X,Y)$ is finite over $R_\A$ for all $X,Y\in\A$.
    \end{theorem}
    \begin{proof}
        By Section~\ref{nc:scalars} it suffices to prove \textup{(EO)} over an algebraically closed field. In characteristic zero this is Bergh's theorem \cite[Theorem~4.3]{Ber23}, and in odd positive characteristic it is \cite[Corollary~B]{CFG26}. In characteristic two we apply Theorem~\ref{thm:two-eo} of Appendix~\ref{sectwo}. Its proof uses Lemmas~\ref{enlarge:fg} and~\ref{wreath:fg}, starting from finite generation for the higher Verlinde categories \cite[Theorem~1.4]{BE22}. The last assertion follows by rigidity and $R_\A=H_\A^{\rm ev}$, as in Section~\ref{nc:scalars}.
    \end{proof}

    We now prove stratification one prime at a time, working over an algebraically closed field until Section~\ref{sec:finish}. Completion computes the endomorphisms of the unit at each point. We return to compact objects for comparison.

    \subsection{Local cohomology and completion}\label{local:finite}
    Let $\T$ be a rigidly-compactly generated tt-category and put $\K\coloneq\T^c$. Let $R_\K$ be a finitely generated connected $k$-algebra in nonnegative even degrees acting on $\T$ via $\End^{\rm ev}_\K(\one)$.

    Write $\Loc$ for localizing closure and $\Loc^\otimes$ for localizing tensor ideal closure. For a set $E$ of compact objects,
    \[
    \gen E\cap\K=\ii E,
    \]
    by compact generation applied to the $e\otimes t$ with $e\in E$ and $t\in\K$.

    \Needspace{10\baselineskip}
    \begin{definition}[Point categories]\label{def:tttorsion}
        For $\p\in\Sp R_\K$, let $\T_\p$ be the central localization of $\T$ away from $\p$. Its compact part $\K_\p=(\T_\p)^c$ is the idempotent completion of the corresponding localization of $\K$ by \cite[Proposition~2.3]{BIK11b} and \cite[Lemma~2.3]{BIKP24}. In the notation of Benson--Iyengar--Krause, $\Gamma_\p$ first localizes at $\p$ and then takes local cohomology at $V(\p)$. The \emph{point category} $\Gamma_\p\T$ consists of the local objects whose graded maps from compacts are elementwise $\p$-power torsion. Its tensor unit is $g_\p\coloneq\Gamma_\p\one$.

        Write $\Lambda^\p\T$ for the category of $\p$-local, $\p$-complete objects. On the localized category $\Lambda^\p$ denotes completion at $\p$. We write $(-)^\wedge$ for graded $\p$-adic completion of modules over $(R_\K)_{(\p)}$.
    \end{definition}

    Inside $\T_\p$ we have
    \begin{equation}\label{eq:pointcompact}
        \Gamma_\p\T=\gen{\cone(\p)},\qquad
        (\Gamma_\p\T)^c=(\Lambda^\p\T)^c
        =\ii{\cone(\p)}\subseteq\K_\p .
    \end{equation}
    The objects $t\otimes\cone(\p)$ with $t\in\K_\p$ compactly generate the point category. Their thick closure consists of the objects of $\K_\p$ killed by a power of $\p$, as in Section~\ref{nc:quotient}. Local cohomology and completion give inverse equivalences between the two categories, with completed tensor product on the latter \cite[(2.6), Lemma~2.7 and Corollaries~3.7--3.8]{BIKP24}. Tensoring with a local object factors through localization, so the original and localized tensor actions give the same ideals.

    By \cite[(7.1) and Theorem~7.2]{BIK11b},
    \[
    \Gamma_\p X\simeq g_\p\otimes X,\qquad
    \gen X=\gen{\Gamma_\p X\mid\p\in\Sp R_\K}.
    \]
    Thus stratification amounts to minimality of each nonzero point category among localizing tensor ideals. In this case support classifies these ideals by arbitrary subsets of the nonzero points, since $\Gamma_\q\Gamma_\p=0$ for $\q\ne\p$.

    \step{Local finiteness}
    For $\p\in\Proj R_\K$ put $R\coloneq(R_\K)_{(\p)}$. We assume $R\xrightarrow{\sim}\End^{\rm ev}_{\K_\p}(\one)$ and finiteness of graded Hom in $\K_\p$ over $R$. Graded Hom localizes by \cite[Construction~3.5 and Theorem~3.6]{Bal10}, so by rigidity it suffices to check finiteness for maps from the unit to thick generators. For $\K=\underline\A$ and $R_\K=R_\A$ this follows from Theorem~\ref{thm:symmetric-eo} and Section~\ref{nc:quotient}.

    \Needspace{10\baselineskip}
    \begin{lemma}[Completion at a point]\label{indecomp}
        Under local finiteness, for $X,Y\in\K_\p$ the functor $\Gamma_\p$ induces
        \begin{equation}\label{eq:completed-hom}
            \Hom^\bullet_{\K_\p}(X,Y)^\wedge
            \xrightarrow{\ \sim\ }\Hom^\bullet(\Gamma_\p X,\Gamma_\p Y).
        \end{equation}
        In particular $\End^0(g_\p)\simeq(R^\wedge)^0$ is local. Thus $\Gamma_\p\T$ is nonzero and admits no nontrivial orthogonal decomposition into localizing tensor ideals.
    \end{lemma}
    \begin{proof}
        Work in $\T_\p$, which is noetherian over $R$ by hypothesis. With $D_\p$ denoting local Brown--Comenetz duality on objects and Matlis duality on modules, we have
        \[
        \Hom^\bullet(\Gamma_\p X,\Gamma_\p Y)
        \simeq\Hom^\bullet(X,\Lambda^\p Y)
        \simeq\Hom^\bullet(X,D_\p^2Y)
        \simeq D_\p^2\Hom^\bullet(X,Y).
        \]
        The first isomorphism is adjunction on the localized category. The other two follow from \cite[Lemmas~5.3 and~5.5]{BIKP24} and biduality of $X$. The map induced by $\Gamma_\p$ is the biduality map, hence completion by \cite[Proposition~5.1]{BIKP24}. Composition and tensor products extend by $R$-bilinearity and continuity. For $X=Y=\one$ the degree-zero ring is $\varprojlim_n(R/\p^nR)^0$, which is local. An orthogonal decomposition would split the unit, which generates the point category as a tensor ideal.
    \end{proof}

    In particular, the nonzero points of $\stA$ are precisely $\Proj R_\A$, since $\cone(\m_\A)$ has empty stable support by \eqref{nc:cones}.

    \Needspace{8\baselineskip}
    \begin{proposition}[Finite change of scalars]\label{equiv}
        Let $\varphi\colon B\to R_\K$ be a finite graded map, where $B$ is a commutative algebra in nonnegative even degrees, finitely generated over the field $B^0$. For $\p\in\Proj B$ the action through $\varphi$ gives an orthogonal decomposition
        \begin{equation}\label{field:crt}
            \Gamma^{B}_\p\T
            \simeq\bigoplus_{\varphi^{-1}(\q)=\p}\Gamma_\q\T.
        \end{equation}
    \end{proposition}
    \begin{proof}
        For $X\in\Gamma_\p^B\T$ and homogeneous $b\in B$, the action of $b$ is invertible if $b\notin\p$ and $X[1/b]=0$ otherwise. These conditions pass to $\Gamma_\q X$, forcing it to vanish unless $\varphi^{-1}(\q)=\p$. Conversely each summand on the right satisfies both conditions. The fibre is finite and discrete by finiteness of $\varphi$. The natural splitting of objects with discrete support \cite[Proposition~3.3]{BIK11b} gives \eqref{field:crt}, with orthogonality by naturality.
    \end{proof}

    \subsection{Transfer of minimality}\label{sec:transfer}
    \begin{notation}[Localization over the source]\label{def:source}
        Let $\T$ and $\T'$ be big tt-categories as in Section~\ref{local:finite}, with compact parts $\K$ and $\K'$ and scalar rings $R_\K$ and $R_{\K'}$. Fix a finite graded map $\varphi\colon R_\K\to R_{\K'}$ and $\p\in\Proj R_\K$. Write $\T'_{\varphi,\p}$ for the localization of $\T'$ obtained by inverting $\varphi(r)$ for all homogeneous $r\in R_\K\setminus\p$. Its compact part $\K'_{\varphi,\p}$ is the idempotent completion of the corresponding localization of $\K'$. A prime $\q\in\Proj R_{\K'}$ lies \emph{over} $\p$ if $\varphi^{-1}(\q)=\p$.
    \end{notation}

    With $\varphi$ fixed, let $F\colon\T_\p\to\T'_{\varphi,\p}$ be a \emph{geometric} (coproduct-preserving) tt-functor carrying homogeneous scalars $r$ to $\varphi(r)$. Brown representability gives a right adjoint $U$. Since $F$ preserves compacts by rigidity, $U$ preserves coproducts. The projection formula \cite[Corollary~2.14 and Proposition~2.15]{BDS16} gives
    \[
    U(FX\otimes Y)\simeq X\otimes UY,\qquad U(\gen{FX})\subseteq\gen X .
    \]
    The inclusion follows by applying $U$ to the generators $FX\otimes Y$. A right adjoint to $F$ on compacts, when it exists, is the restriction of $U$ \cite[Lemma~2.6(a)]{BDS16}.

    In our applications restriction induces $\varphi$ on ordinary even cohomology. The $R_\K$-linear adjunction $\Ext^\bullet(\one,Y)\simeq\Ext^\bullet(\one,UY)$ transfers finiteness to the target and gives finiteness of $\varphi$ by taking $Y=\one$. The adjunction on compacts localizes on graded Hom and extends to summands.

    Since $g_\p$ and $\cone(\p)$ generate the same localizing tensor ideal, so do their images under $F$. Hence in $\T'_{\varphi,\p}$, Proposition~\ref{equiv} gives
    \begin{equation}\label{eq:transfer-fibre}
        \gen{Fg_\p}=\bigoplus_{\varphi^{-1}(\q)=\p}\Gamma_\q\T',
        \qquad U(\gen{Fg_\p})\subseteq\Gamma_\p\T.
    \end{equation}

    \Needspace{8\baselineskip}
    \begin{theorem}[Transfer by detection]\label{transfer}
        Let $F_i\colon\T_\p\rightleftarrows(\T_i)_{\varphi_i,\p}:U_i$ be a finite family of such adjunctions. Suppose each $U_i$ preserves compacts and $g_\p\in\gen{\bigoplus_i U_i\one}$ in $\T_\p$. If $\Gamma_\q\T_i$ is minimal for every $i$ and every $\q$ over $\p$, then $\Gamma_\p\T$ is minimal.
    \end{theorem}
    \begin{proof}
        For each summand $\mathcal I$ in \eqref{eq:transfer-fibre} for $F_i$, put $\mathcal D=\gen{U_i(\mathcal I)}\subseteq\Gamma_\p\T$. By \eqref{eq:pointcompact} for the $R_\K$-action, $\mathcal I^c$ consists of compacts in the target localization. Thus $\mathcal D$ is generated by the compacts $U_iY$ for $Y\in\mathcal I^c$. It is nonzero since $U_i(Y^*\otimes Y)\ne0$ for $Y\ne0$ by adjunction.

        By rigidity the $(U_iY)^*$ generate the same ideal. Thus for $0\ne M\in\mathcal D$ some such $Y$ and some compact $t$ satisfy
        \[
        0\ne\Hom(t\otimes(U_iY)^*,M)\simeq\Hom(F_i t,F_iM\otimes Y).
        \]
        Hence $F_iM\otimes Y$ generates $\mathcal I$ by minimality. Applying $U_i$ and the projection formula gives $\mathcal D\subseteq\gen M$.

        Tensoring the detection hypothesis with $g_\p$ shows that the $U_iF_i g_\p\simeq g_\p\otimes U_i\one$ generate the point category. Thus the $\mathcal D$ generate it. Distinct minimal ideals tensor to zero, so their rigid generators are mutually orthogonal by duality. Compactness extends this orthogonality to the generated ideals. Lemma~\ref{indecomp} leaves just one.
    \end{proof}

    \begin{proposition}[Transfer along restriction]\label{filter}
        Suppose $FU(Y)\in\gen Y$ for every $Y\in\T'_{\varphi,\p}$. If $\Gamma_\p\T$ is minimal, so is $\Gamma_\q\T'$ for every $\q$ over $\p$.
    \end{proposition}
    \begin{proof}
        Take $0\ne Y\in\gen{Fg_\p}$ and choose a compact $t$ with $\Hom(t,Y)\ne0$. Then $Z=U(t^*\otimes Y)$ is nonzero by adjunction and lies in $\Gamma_\p\T$ by \eqref{eq:transfer-fibre}. Hence $g_\p\in\gen Z$. Applying $F$ gives $Fg_\p\in\gen{FZ}\subseteq\gen Y$ by hypothesis. Thus every nonzero object generates the entire left side of \eqref{eq:transfer-fibre}, proving the assertion.
    \end{proof}

    \step{Passage to the big stable category}
    For a finite tensor category $\A$, $\Ind(\A)$ is Frobenius and $\stA$ is compactly generated with $\stA^c\simeq\underline\A$ \cite[Theorem~A.0.1]{NVY24}. Since $\Ind(\A)$ is locally finite, every short exact sequence is the filtered union of the sequences induced by finite subobjects of its middle term. Thus extending exact functors by filtered colimits preserves exactness. Tensor constraints, natural transformations and adjunctions extend in the same way. Preservation of projectives passes to ind-objects since every projective is a summand of a coproduct of finite projectives. The adjunctions used below therefore descend to the big stable categories and localize by compatibility with scalars.

    \Needspace{9\baselineskip}
    \subsection{The base category and its origin}\label{base}
    Let $\C$ be a symmetric finite tensor category and let $P$ be a projective generator of $\C$.

    \Needspace{4\baselineskip}
    \begin{definition}[Inflation and the origin]\label{def:origin}
        Inflation gives objects of $\C$ the trivial action. Write $\Db(\C)\to\K$ for the resulting tt-functor, including passage to the stable or dg singularity category when appropriate. Denote the resulting map on scalars by $\iota\colon R_\C\to R_\K$ and the image of $P$ again by $P$. A prime $\p$ lies \emph{over the origin} of $\C$ if $\iota^{-1}(\p)=\m_\C\coloneq R_\C^{>0}$.
    \end{definition}

    \Needspace{7\baselineskip}
    \begin{lemma}[Inflation]\label{baseorigin}
        For $\p\in\Sp R_\K$ over the origin of $\C$ we have
        \begin{equation}\label{P}
            \gen{\Gamma_\p P}=\Gamma_\p\T.
        \end{equation}
        At all other points $\Gamma_\p P=0$.
    \end{lemma}
    \begin{proof}
        In $\Db(\C)$, $\cone(\m_\C)$ is nonzero since $\rho(0)=\m_\C$, and vanishes stably by \eqref{nc:cones}. Thus it generates $\operatorname{Perf}(\C)=\ii P$ by Proposition~\ref{nc:origin}. After inflation, $P$ and the product of cones of the images of the generators of $\m_\C$ generate the same ideal. Over the origin include these images among the generators of $\p$ and apply \eqref{eq:pointcompact}. Elsewhere one of them becomes invertible.
    \end{proof}

    \Needspace{7\baselineskip}
    \begin{proposition}[Descent from a Deligne product]\label{productdescent}
        Put $\B\coloneq\A\boxtimes\C$. If $R_\B$ stratifies $\bigcat{\underline\B}$, then the corresponding actions stratify $\stA$ and $\bigcat{\underline\C}$.

        More precisely, let $\varepsilon\colon R_\B=(H_\A\otimes_k H_\C)^{\rm ev}\to R_\A$ be augmentation in the second factor. For $\p\in\Proj R_\A$ and $\q\coloneq\varepsilon^{-1}(\p)$, minimality of $\point{\q}{\underline\B}$ implies minimality of $\point{\p}{\underline\A}$.
    \end{proposition}
    \begin{proof}
        The exact functors $F(X)=X\boxtimes P$ and $U=\id\boxtimes\Hom_\C(P,-)$ preserve projectives. Extending first to ind-objects gives an adjunction on the big stable categories. By K\"unneth \cite[proof of Lemma~5.3, (4)]{NP22}, $r\in R_\B$ acts on $FX$ by $F(\varepsilon(r)_X)$, since all terms of positive second degree kill $P$. Thus $F$ takes $\point{\p}{\underline\A}$ into $\point{\q}{\underline\B}$ by preservation of invertible actions and vanishing localization telescopes.

        For external simples $S\boxtimes T$ we have
        \[
        U(FX\otimes(S\boxtimes T))\simeq(X\otimes S)\otimes_k\Hom_\C(P,P\otimes T).
        \]
        Since these simples generate under triangles and coproducts, $U(\gen{FX})\subseteq\gen X$. Also $X$ is a summand of $UFX\simeq X\otimes_k\End_\C(P)$. For $0\ne X\in\point{\p}{\underline\A}$, minimality at $\q$ gives $FY\in\gen{FX}$ for every $Y\in\point{\p}{\underline\A}$, whence $Y\in\gen X$. Interchange the factors for $\C$.
    \end{proof}

    \Needspace{10\baselineskip}
    \step{Application in positive characteristic}
    Let $k$ have characteristic $p>0$. Given a symmetric tensor functor $\omega\colon\A\to\Ver_{p^n}$, put $\C\coloneq\Ver_{p^m}$ for $m\ge n$. The functor $X\boxtimes Y\mapsto\omega(X)\otimes Y$ has the section $Y\mapsto\one\boxtimes Y$. Proposition~\ref{prop:reconstruction} identifies this section with inflation under an equivalence
    \[
    \B=\A\boxtimes\C\simeq\Rep_\C(K_\omega)
    \]
    for a finite group scheme $K_\omega$ in $\C$. Since $\varepsilon\circ\iota$ is the augmentation of $R_\C$, each $\p\in\Proj R_\A$ gives a prime $\q=\varepsilon^{-1}(\p)$ with $\iota^{-1}(\q)=\m_\C$. Thus Proposition~\ref{productdescent} reduces stable stratification for $\A$ to minimality over the origin of $\C$. In the proof of Theorem~\ref{comp:internal} we choose $m$ large enough to apply Lemma~\ref{components} at every such $\q$.

    \Needspace{9\baselineskip}
    \section{Relative cohomology and Koszul objects}
    \label{sec:relative}

    To prove minimality over the origin of $\C$, we use finite cocommutative dg Hopf algebras $Q$ in $\C$, concentrated in nonnegative homological degrees. We compute ordinary cohomology on dg modules and study generation in their localized singularity categories.

    \Needspace{7\baselineskip}
    \begin{definition}[The dg singularity category]\label{def:dg}
        Write $\dfd(Q)$ for the category obtained by inverting quasi-isomorphisms of dg $Q$-modules in $\Ind(\C)$ with bounded, finite cohomology. For a projective generator $P$ of $\C$ put
        \[
        \operatorname{Perf}(Q)\coloneq\thick(Q\otimes P),\qquad
        \Dsg(Q)\coloneq\dfd(Q)/\operatorname{Perf}(Q),\qquad
        R_Q\coloneq\Ext_Q^{\rm ev}(\one,\one).
        \]
        We use $R_Q$ as the scalar ring on both $\dfd(Q)$ and $\Dsg(Q)$.
    \end{definition}

    The heart of finite $H_0(Q)$-modules generates by truncation. The antipode gives duals on the heart, so $\dfd(Q)$ is a tt-category. The module $Q\otimes P$ is free on $P$. Tensoring it with an object $V$ of the heart gives the free module on $P\otimes V$ by the antipode identity, so $\operatorname{Perf}(Q)$ is an ideal.

    For every $\p\in\Proj R_Q$ the quotient induces a tt-equivalence
    \begin{equation}\label{dg:loc}
        \dfd(Q)_\p\xrightarrow{\ \sim\ }\Dsg(Q)_\p .
    \end{equation}
    Indeed, $\Hom_{\dfd(Q)}(Q\otimes P,\Sigma^j(Q\otimes P))\simeq
    \Hom_\C(P,H^j(Q\otimes P))$ vanishes for $j\gg0$. A power of any positive denominator kills $Q\otimes P$, so localization already kills the kernel of the quotient. The assertion follows by the universal properties and idempotent completion.

    For $Q$ concentrated in degree zero, let $\B$ be its category of finite modules in $\C$. Resolutions by finite projectives identify $\dfd(Q)$ with $\Db(\B)$, and $Q\otimes P$ is a projective generator of $\B$. Thus Proposition~\ref{nc:origin} gives a tt-equivalence
    \[
    \Dsg(Q)\simeq\Db(\B)/\operatorname{Perf}(\B)\simeq\underline\B .
    \]
    The inclusion $\B\to\Ind(\B)$ induces a functor on singularity quotients. Via Buchweitz for the Frobenius category $\Ind(\B)$ it realizes the displayed equivalence on compacts, since $\bigcat{\underline\B}$ is compactly generated with compacts $\underline\B$ by \cite[Theorem~A.0.1]{NVY24}. Its extension by filtered colimits therefore gives $\bigcat{\Dsg(Q)}\simeq\bigcat{\underline\B}$ by \cite[Proposition~2.18]{BGT13}.

    \step{Finiteness and functors}
    To check finiteness of graded Hom over $R_Q$ it suffices by rigidity to test maps from $\one$ to thick generators. For restriction and coinduction we localize the adjunction on compacts at the source denominators. The proof of \eqref{dg:loc} applies on both sides. Restriction $F$ sends the action of each denominator $r$ to that of $\varphi(r)$. By the projection formula on compacts, $U(\varphi(r)_Y)$ identifies with $r_{U(Y)}$ for coinduction $U$. Both functors thus respect the localizations. The adjunction descends, and the functors, unit and counit extend by filtered colimits \cite[Propositions~2.18 and~5.13--5.14]{BGT13}. This gives the adjunctions of Section~\ref{sec:transfer} with right adjoints preserving compacts.

    \Needspace{6\baselineskip}
    \begin{definition}[Relative bar cohomology]\label{def:bar}
        For the relative bar resolution $B_\bullet\to\one$ over $Q$, write
        \[
        \underline H^b(Q,\one)\coloneq H^b\bigl(\underline{\Hom}_Q(B_\bullet,\one)\bigr)\in\C .
        \]
        Here the internal Hom is the complex of $Q$-linear maps in $\C$, totalized in cohomological degrees.
    \end{definition}

    Inflate $M\in\C$ along the counit, giving it trivial $Q$-action. The bar resolution and a projective resolution of $\one$ in $\C$ give a first-quadrant spectral sequence
    \[
    E_2^{a,b}=\Ext^a_{\C}\bigl(\one,\underline H^b(Q,\one)\otimes M\bigr)
    \quad\Longrightarrow\quad \Ext^{a+b}_{Q}(\one,M).
    \]
    The filtration of the resolution by bar length plus projective resolution degree has graded-split inclusions with quotients free on bounded complexes of projectives. Applying Hom to this resolution computes the indicated Ext groups since a null-homotopy of a map to an acyclic module extends successively across these quotients. Filtering the cochains by projective resolution degree gives the displayed sequence, with cup pairings from the bar diagonal.

    \Needspace{6\baselineskip}
    \begin{definition}[The edge homomorphism]\label{def:edge}
        For an inflated object $U\in\C$, apply the preceding spectral sequence with $M=U^*$. By rigidity its edge in column zero gives
        \[
        e_U^d\colon\Ext_Q^d(U,\one)\simeq\Ext_Q^d(\one,U^*)
        \longrightarrow\Hom_\C\bigl(U,\underline H^d(Q,\one)\bigr).
        \]
        For $U=\one$ this is the edge homomorphism from ordinary to internal cohomology \cite[Section~6.2]{CFG26}.
    \end{definition}
    The map to $E_2^{0,d}$ is the quotient onto $E_\infty^{0,d}$ followed by inclusion, since no differential enters column zero. The edge is natural in $U$. By the bar diagonal, the edge of a tensor product of classes is the cup product of their edges, with the sources tensored in the same order.

    \step{Projective sources}
    For $U,V\in\C$ with $U$ projective, rigidity and the spectral sequence give
    \begin{equation}\label{eq:bar-projective}
        \Hom_{\dfd(Q)}(U,\Sigma^d V)
        \simeq \Ext_Q^d(\one,V\otimes U^*)
        \simeq \Hom_\C\bigl(U,\underline H^d(Q,\one)\otimes V\bigr).
    \end{equation}
    Indeed, tensoring with $U^*$ gives projective-injectives, so only column zero survives. This also proves graded braided commutativity of internal cohomology. Test two classes by projective epimorphisms onto their cohomology objects. By the bar diagonal their product on the tensor product of the sources is the tensor product of the corresponding maps. Interchanging them gives the symmetry and the shift sign, and the tensor product of the epimorphisms is epic.

    \Needspace{7\baselineskip}
    \begin{definition}[The diagonal shift]\label{def:shift}
        Cohomological suspension reindexes the terms by $(\Sigma^n X)^i=X^{i+n}$. For the parity shift, fix an invertible $\theta\in\C$ with $\theta^{\otimes2}\simeq\one$ and self-braiding $-\id$. View $\theta$ as a trivial $Q$-module in degree zero. For $X\in\dfd(Q)$ define the \emph{diagonal shift} by
        \[
        X\dshift{n}\coloneq\Sigma^n(\theta^{\otimes n}\otimes X)\qquad(n\in\mathbb Z).
        \]
    \end{definition}

    Write $k^{0|1}$ for the odd line, the one-dimensional super vector space concentrated in odd degree. In $\mathrm{sVec}$ outside characteristic two take $\theta\coloneq k^{0|1}$. In $\Ver_{p^m}\simeq\Ver_{p^m}^+\boxtimes\mathrm{sVec}$ for $p>2$ take $\theta\coloneq\one\boxtimes k^{0|1}$ \cite[Corollary~4.11]{BEO23}. In both cases $X\mapsto\theta\otimes X$ interchanges the even and odd parts of each $X^i$ without changing $i$. In characteristic two take $\theta\coloneq\one$.
    Thus $X\dshift{2}\simeq\Sigma^2X$, and $X\dshift{n}\simeq\Sigma^nX$ when $\theta=\one$. The self-braiding of $\one\dshift{1}\simeq\Sigma\theta$ is trivial since the parity sign cancels the Koszul sign.

    In the super case the bidegree is $(n,n\bmod 2)$, as in the diagonal grading of supergroup cohomology \cite[Definition~6.1 in the preprint]{BIKP21b}. Our notation parallels the Tate twist $\dshift{n}=\{-n\}[n]$ of Achar--Riche \cite[Section~2.2]{AR16}. Here the internal shift has order dividing two.

    \Needspace{7\baselineskip}
    \begin{definition}[Polynomial internal cohomology]\label{def:polynomial}
        We call the internal cohomology of $Q$ \emph{polynomial} if, for a graded polynomial ring $S\coloneq k[x_1,\ldots,x_b]$ with $d_i\coloneq\deg x_i>0$ and degree-$d$ part $S_d$, there are multiplicative identifications
        \[
        \underline H^d(Q,\one)\simeq S_d\otimes_k\theta^{\otimes d}\qquad(d\ge0).
        \]
        Write $e\colon R_Q\to S^{\rm ev}$ for the map induced by the edge homomorphism of Definition~\ref{def:edge} in even degrees.
    \end{definition}

    \step{Hypotheses for relative generation}
    Assume that internal cohomology is polynomial and that the inflated objects of $\C$ thickly generate $\dfd(Q)$. The generation hypothesis holds if the augmentation ideal of $H_0(Q)$ is nilpotent, by filtering objects of the heart. In particular it holds when $H_0(Q)=\one$.

    \Needspace{6\baselineskip}
    \begin{theorem}[Relative generation]\label{relative}
        Suppose in addition that $R_Q$ is finitely generated and graded Hom in $\dfd(Q)$ is finite over it. For every $\p\in\Proj R_Q$ over the origin of $\C$, the localizing tensor ideal $\point{\p}{\Dsg(Q)}$ is minimal and exactly one homogeneous prime of $S$ lies over $\p$.
    \end{theorem}
    Our approach follows the reduction to a polynomial dg algebra in \cite[Sections~5--8]{BIK11a}. Here the polynomial generators act on projectives of $\C$ with a parity twist. We construct a strict action and give the relative version of the residue argument of \cite[proof of Theorem~8.1]{BIK11b}. For the analogous compact calculation under weak regularity see \cite[Remark~3.5 and Propositions~3.6--3.7]{DS16}.

    \subsection{Polynomial actions on projectives}
    \begin{notation}[Polynomial action]\label{def:polynomial-action}
        Put $D(d)\coloneq\one\dshift{-d}$, with $D(d)\otimes D(e)\simeq D(d+e)$ given by tensor powers of $D(1)$. For $s\in S_d$ and $U\in\C$ projective, let $a_s^U\colon D(d)\otimes U\to U$ correspond under \eqref{eq:bar-projective} to the map
        \[
        \theta^{\otimes d}\otimes U\xrightarrow{s\otimes\id}
        S_d\otimes_k\theta^{\otimes d}\otimes U
        \simeq\underline H^d(Q,\one)\otimes U .
        \]
        Write $s_U\colon U\to U\dshift d$ for the same map with the shift on the target.
    \end{notation}
    For $V\in\C$, \eqref{eq:bar-projective} and compatibility with tensoring by a trivial module give
    \begin{equation}\label{eq:projective-action}
        \Hom_{\dfd(Q)}(U,V\dshift{d})\simeq S_d\otimes_k\Hom_\C(U,V),
        \qquad s_{U\otimes V}=s_U\otimes V .
    \end{equation}
    For $t\in S_e$ we have
    \[
    a_{st}^U=a_s^U\circ(\id_{D(d)}\otimes a_t^U)
    \colon D(d+e)\otimes U\longrightarrow U .
    \]
    Indeed, the bar diagonal computes composition by cup product on the cohomology factors and composition on the coefficient maps. The latter are both $\id_U$. Interchanging $D(d)$ and $D(e)$ contributes $(-1)^{de}$ from suspension and $(-1)^{de}$ from parity, so the product is $st$. In particular $r\otimes U=e(r)_U$ for ordinary even scalars $r$. If $V$ is projective too, symmetry gives $s_{U\otimes V}=U\otimes s_V$ after moving the twist to the front.

    \subsection{Transfer from a polynomial dg algebra}
    Assume the hypotheses of Theorem~\ref{relative}. Fix $\p\in\Proj R_Q$ over the origin of $\C$ and let $S'$ be the homogeneous localization of $S$ at $e(R_Q\setminus\p)$. Let $\T$ be the stable Ind-completion of $\K\coloneq\dfd(Q)$, so $R_\K=R_Q$. By \eqref{dg:loc} the localized compact categories $\K_\p$ and $\Dsg(Q)_\p$ coincide, hence so do their point categories.

    \Needspace{8\baselineskip}
    \begin{proposition}[Uniqueness of the prime above \texorpdfstring{$\p$}{p}]\label{rel:prime}
        The map $e\colon R_Q\to S$ is finite and $S'$ has a unique homogeneous maximal ideal $\aaa=\sqrt{\p S'}$.
    \end{proposition}
    \begin{proof}
        By \eqref{eq:projective-action}, $S\otimes_k\End_\C(P)\simeq\bigoplus_d\Hom_\K(P,P\dshift d)$ is finite over $R_Q$ via $e$, using graded Hom finiteness for $P$ and $\theta\otimes P$. Thus $S$ is finite. Put $B=(S')^{\rm ev}$ and $Z=\Gamma_\p P$. By \eqref{P} and Lemma~\ref{indecomp}, $Z$ generates the nonzero point category, and \eqref{eq:completed-hom} gives
        \[
        \End^{\rm ev}(Z)\simeq B^\wedge\otimes_k\End_\C(P).
        \]
        In particular $S'\ne0$. The two actions of $B^\wedge$ on $Z\otimes Z$ agree by \eqref{eq:projective-action} and continuity.

        Distinct homogeneous maximal ideals of $S'$ remain distinct in $B$ since every homogeneous element has square in $B$. If there were more than one, the corresponding graded Chinese remainder projections in $B/\p^n B$ would give a nontrivial degree-zero idempotent of $B^\wedge$. Since $B^\wedge$ acts faithfully, this splits $Z=Z_1\oplus Z_2$ with both summands nonzero. Equality of the two actions gives $Z_1\otimes Z_2=0$. The summands are dualizable in the point category \cite[Corollary~3.7]{BIKP24}. Thus $Z_1^*$ also annihilates $\gen{Z_2}$ by the triangle identity, so the two generated ideals are orthogonal by adjunction and symmetry. This contradicts Lemma~\ref{indecomp}. Finiteness now gives $\aaa=\sqrt{\p S'}$.
    \end{proof}

    \Needspace{8\baselineskip}
    \begin{definition}[Cones of differences]\label{def:difference}
        Let $A$ have zero differential and $A^d\coloneq S_d\otimes_k\theta^{\otimes d}$ in $\Ind(\C)$. This commutative dg algebra is the tensor product of polynomial algebras $A_i$ on $D_i\coloneq D(d_i)$. For dg $A$-modules $N,M$ form $L_N(M)$ by taking successive dg cones of
        \[
        x_i\otimes1-1\otimes x_i\colon D_i\otimes N\otimes M\longrightarrow N\otimes M .
        \]
        The operators commute strictly, so the remaining ones act on each cone. Write $j_{N,M}\colon N\otimes M\to L_N(M)$ for the composite of the cone inclusions.
    \end{definition}

    In each variable $L_N(M)$ is exact and preserves coproducts. It preserves quasi-isomorphisms since tensoring over the base does, by exactness and filtered unions of bounded subcomplexes. The action gives $L_N(A)\simeq N$ with inverse $j_{N,A}$ on constants. Indeed, each difference is monic by the highest power of $x_i$, and its cokernel substitutes the action on $N$ for $x_i$. Likewise $L_A(M)\simeq M$.

    \Needspace{9\baselineskip}
    \begin{lemma}[Transfer to the polynomial dg algebra]\label{rel:transfer}
        There exist a dg $Q$-module $H\simeq P^{\otimes(b+1)}$ with a commuting dg $A$-action and exact $\C$-linear functors
        \[
        F\colon\K\longrightarrow\D(A)^c,\qquad L_H\colon\D(A)^c\longrightarrow\K
        \qquad\text{with}\qquad L_HF(X)\simeq H^{\otimes2}\otimes X
        \]
        naturally in $X$. For each homogeneous $r\in R_Q$, the map $F(r_X)$ induces multiplication by $e(r)$ on $H^*F(X)$.
    \end{lemma}
    \begin{proof}
        Since $P$ is a projective generator, $A\otimes P$ is compact and detects cohomology. Thus $\D(A)^c=\thick_{\D(A)}(A\otimes P)$.

        For the relative bar resolution $B\to\one$ take copies $P_i$ of $B\otimes P$. These are homotopically projective by the bar filtration. Represent $a_{x_i}^P$ by a dg $Q$-map $D_i\otimes P_i\to P_i$. Iteration defines an $A_i$-action. On $H\coloneq P_1\otimes\cdots\otimes P_b\otimes P$ these actions commute strictly since they use separate factors. By \eqref{eq:projective-action} each generator acts on $H\simeq P^{\otimes(b+1)}$ by its prescribed class. Multiplicativity then identifies the action of every monomial.

        Define $F(X)\coloneq\underline{\Hom}_Q(B,H\otimes X)$. Let $A$ act on $F(X)$ through $H$ and $Q$ on $L_H(M)$ through $H$. Both functors commute with tensoring by $\C$ by rigidity. Since $L_H(A\otimes P)\simeq H\otimes P$, $L_H$ takes $\D(A)^c$ into $\K$. Testing $F$ by $\Hom_\C(P,-)$ uses $B\otimes P$, so $F$ preserves quasi-isomorphisms. After forgetting $A$, the action of $r$ on $H\otimes X$ can be moved from $X$ to $H$. On $H$ it agrees with $e(r)$ by \eqref{eq:projective-action}, proving the assertion on cohomology.

        For $V\in\C$ put $U\coloneq P^{\otimes(b+1)}\otimes V$. Under adjunction, the inverse of $H\otimes V\xrightarrow{\sim}U$ is represented by a cycle $U\to F(V)$ since $B\otimes U$ is homotopically projective. Extend this cycle $A$-linearly to $A\otimes U\to F(V)$. After applying $\Hom_\C(P,-)$ and taking degree-$d$ cohomology we obtain
        \[
        S_d\otimes_k\Hom_\C(P,\theta^{\otimes d}\otimes U)
        \longrightarrow\Hom_{\dfd(Q)}(P,\Sigma^d U).
        \]
        By multiplicativity of the action in \eqref{eq:projective-action} this is the inverse of \eqref{eq:bar-projective} under the polynomial identification. Thus $A\otimes U\xrightarrow{\sim}F(V)$, since $P$ detects cohomology. The inflated objects generate $\K$, so $F$ lands in $\D(A)^c$.

        To split $j_{H,H}$ in $\D(Q)$, group equal indices. Apart from the two spare factors it is the tensor product of the inclusions
        \[
        P_i\otimes P_i\longrightarrow
        \cone\bigl(D_i\otimes P_i\otimes P_i
        \xrightarrow{x_i\otimes1-1\otimes x_i}P_i\otimes P_i\bigr).
        \]
        Each difference vanishes in $\D(Q)$ by \eqref{eq:projective-action}, so each inclusion splits. Tensor these splittings and fix the resulting retraction $\sigma$ of $j_{H,H}$.

        Give $F(X)$ trivial $Q$-action and consider the natural roof
        \[
        F(X)\xleftarrow{\ \sim\ } B\otimes F(X)
        \xrightarrow{\ \ev\ } H\otimes X .
        \]
        In the middle term $Q$ acts on $B$ and $A$ on $F(X)$. Evaluation is $Q$-linear by definition of the internal Hom and $A$-linear since $A$ acts by postcomposition through $H$. Applying $L_H$ with the diagonal $Q$-action gives the first arrow in
        \[
        L_HF(X)\longrightarrow L_H(H)\otimes X
        \xrightarrow{\sigma\otimes\id_X}H\otimes H\otimes X .
        \]
        Both arrows are natural in $X$ by construction. For $X=V\in\C$ the free model above and inclusion of constants identify $L_HF(V)$ with $H\otimes U$. On constants, evaluation represents the chosen inverse $U\xrightarrow{\sim}H\otimes V$ by adjunction. Under this identification the first arrow is $j_{H,H}\otimes\id_V$. The composite is invertible on inflated objects, hence on $\K$ by thick generation.
    \end{proof}

    \Needspace{11\baselineskip}
    Let $A'$ be the localization of $A$ corresponding to $S'$. With $\aaa$ as in Proposition~\ref{rel:prime}, write $\kappa\coloneq S'/\aaa$ for the graded residue field and $A_\kappa$ for the corresponding quotient of $A'$. Write $\Loc_\C(M)$ for the smallest localizing subcategory of $\D(A')$ containing $M$ and closed under tensoring by objects of $\C$.

    \begin{lemma}[Generation over the graded residue field]\label{rel:residue}
        Let $0\ne M\in\D(A')$. If the graded $S'$-module
        \[
        \bigoplus_{d\in\mathbb Z}\Hom_{\Ind(\C)}\bigl(P,\theta^{\otimes(-d)}\otimes H^d(M)\bigr)
        \]
        is elementwise $\aaa$-power torsion, then $\Loc_\C(M)=\Loc_\C(A_\kappa\otimes P)$.
    \end{lemma}
    \begin{proof}
        Homogeneous lifts of a basis of $\aaa/\aaa^2$ form regular parameters by graded Nakayama and regularity after ordinary localization at $\aaa$, which detects graded kernels. Their cones resolve $A_\kappa$. In $L_{(-)}(M)$ retain the action on the first factor. Substitution gives an $A'$-linear isomorphism $L_{A'}(M)\simeq M$ by localizing $L_A(M)\simeq M$, since the denominators act invertibly on $M$. Thus each parameter acts by multiplication on $M$. Applying $L_{(-)}(M)$ to the resolution shows that $N\coloneq L_{A_\kappa}(M)$ is the iterated parameter cone on $M$ with a strict $A_\kappa$-action from the first factor.

        For a parameter $z$ of degree $d$ the telescope of $M\to M\dshift d\to M\dshift{2d}\to\cdots$ is zero by elementwise torsion. The cone of the map from $M$ to this telescope is the homotopy colimit of the cones of the powers of $z$. By the octahedral axiom these are built from twists of the first cone. Thus coning $z$ preserves $\Loc_\C(M)$, and elementwise torsion persists. Iteration gives $\Loc_\C(M)=\Loc_\C(N)$, so $N\ne0$.

        The free module $A_\kappa\otimes P$ generates $\D(A_\kappa)$ since $P$ is projective and detects cohomology. Restriction of scalars preserves triangles and coproducts, so $N\in\Loc_\C(A_\kappa\otimes P)$.

        Conversely, graded $A_\kappa$-modules reduce, after untwisting, to one module over $\kappa_0\otimes_k\End_\C(P)^{\rm op}$ per coset of the subgroup of degrees of homogeneous units. This finite-dimensional $\kappa_0$-algebra has split semisimple quotient since $k$ is algebraically closed. The radical filtration of $H^*N$ thus has finite length, with layers arbitrary coproducts of twists of $A_\kappa\otimes V$ for simple $V\in\C$. Tensoring by $P$ makes the layers projective and splits the filtration. Lift this projective graded cohomology through cycles to obtain a quasi-isomorphism to $N\otimes P$, using the zero differential on $A_\kappa$. A summand of the form $A_\kappa\otimes V\otimes P$, up to twist, generates $A_\kappa\otimes P$ since $V\otimes P$ is a projective generator by the proof of Proposition~\ref{nc:origin}. Hence $A_\kappa\otimes P\in\Loc_\C(N)$, as required.
    \end{proof}

    \Needspace{7\baselineskip}
    \begin{proposition}[Minimality]\label{rel:min}
        Every nonzero $X\in\point{\p}{\Dsg(Q)}$ generates this localizing tensor ideal.
    \end{proposition}
    \begin{proof}
        First localize $\D(A)^c$ at $e(R_Q\setminus\p)$ and split idempotents. This gives $\D(A')^c=\thick_{\D(A')}(A'\otimes P)$, as one checks first on graded Hom of the generator by projectivity, then by thick closure. By Lemma~\ref{rel:transfer}, $F$ sends each denominator to an isomorphism after localization. Under $L_H(A\otimes P)\simeq H\otimes P$, multiplication by $e(r)$ corresponds to $r$ by \eqref{eq:projective-action}. Hence $L_H$ also descends, by thickness. The natural equivalence and scalar identity persist on retracts.

        By \eqref{dg:loc} we may work on compacts in $\K_\p$. The dg constructions in Lemma~\ref{rel:transfer} let us extend the functors and their natural equivalence together by filtered colimits. Since $A'\otimes P$ compactly generates $\D(A')$ by projectivity and detection of cohomology, we obtain coproduct-preserving $\C$-linear functors
        \[
        F\colon\T_\p\longrightarrow\D(A'),\qquad
        L_H\colon\D(A')\longrightarrow\T_\p,\qquad
        L_H F(X)\simeq H^{\otimes2}\otimes X .
        \]

        Let $0\ne X\in\Gamma_\p\T$. By \eqref{P} and rigidity, $g_\p\in\gen P=\gen{H^{\otimes2}}$. Tensoring with $X$ gives $\gen{L_HF(X)}=\gen X$. In particular $F(X)\ne0$.

        The point category is generated under triangles and coproducts by $t\otimes\cone(\p)$ for compact $t$ in the localization. A power of $\p$ kills each such generator. By Lemma~\ref{rel:transfer} and $\aaa=\sqrt{\p S'}$, a power of $\aaa$ therefore kills its cohomology after applying $F$ and untwisting as in Lemma~\ref{rel:residue}. Elementwise $\aaa$-power torsion persists under triangles and coproducts, so $F(X)$ satisfies the hypothesis of that lemma.

        It follows that $\Loc_\C(F(X))=\Loc_\C(A_\kappa\otimes P)$. Since $L_H$ is $\C$-linear and preserves triangles and coproducts, the two inclusions give
        \[
        \gen X=\gen{L_HF(X)}=\gen{L_H(A_\kappa\otimes P)}.
        \]
        The right-hand side is independent of $X$, proving minimality.
    \end{proof}

    \Needspace{5\baselineskip}
    \begin{proof}[Proof of Theorem~\ref{relative}]
        By finiteness, the homogeneous primes of $S$ above $\p$ correspond to the homogeneous maximal ideals of $S'$. Proposition~\ref{rel:prime} gives uniqueness. Lemma~\ref{indecomp} gives nonvanishing of $\point{\p}{\Dsg(Q)}$ and Proposition~\ref{rel:min} gives minimality.
    \end{proof}

    \Needspace{9\baselineskip}
    \subsection{Exterior algebras in characteristic zero}\label{sec:charzero}
    \begin{theorem}[Stable stratification in characteristic zero]\label{comp:zero}
        Let $k$ be algebraically closed of characteristic zero and $\A$ a symmetric finite tensor category over $k$. Then $R_\A$ stratifies $\stA$.
    \end{theorem}
    \begin{proof}
        By Deligne's theorem \cite[Corollary~0.7]{Del02} in the form of \cite[Section~7.1]{NP22}, $\A\simeq\Rep(H\ltimes\Pi V,\epsilon)$ for a finite group $H$, an $H$-module $V$ and a central $\epsilon\in H$ with $\epsilon^2=1$ acting by $-1$ on $V$. If $V=0$, $\A$ is semisimple, so $R_\A=k$ and $\stA=0$.

        Assume $V\ne0$. Put $Q\coloneq\Lambda(V)$ in $\mathrm{sVec}$ with $V$ odd and primitive. Objects of $\A$ are $H$-equivariant $Q$-supermodules on which $\epsilon$ acts by parity. Restricting to $E\coloneq\langle\epsilon\rangle$ retains only the parity action, giving a symmetric tensor functor to the category $\B$ of finite $Q$-supermodules.

        Put $S\coloneq\operatorname{Sym}(V^*)$ with generators in degree one. The Koszul resolution of $\one$ has term $Q\otimes S_d^*$ in degree $d$, with $S_d^*$ in parity $d$. Its differential uses the dual $S_d^*\to V\otimes S_{d-1}^*$ of multiplication followed by multiplication in $Q$. A basis identifies it with the tensor product of the one-generator resolutions, each with differential given by its odd generator. The diagonal combines the coproduct of $Q$ with the dual of multiplication in $S$. The parity and homological signs cancel, giving multiplicatively
        \[
        \underline H^d(Q,\one)\simeq S_d\otimes_k\theta^{\otimes d},\qquad
        R_\B=S^{\rm ev},\qquad R_\A=S^H\subseteq S^{\rm ev}.
        \]
        Indeed, the terms are induced from $kH$ or $kE$, hence projective by Maschke's theorem. Restriction is the inclusion $S^H\hookrightarrow S^E=S^{\rm ev}$, which is finite since $S$ is finite over $S^H$ and the even part is an $S^H$-module summand. For related work on support in Lie superalgebras see \cite{BKN17,DK19}, and for group actions on tensor triangular spectra see \cite{HV25}.

        The augmentation filtration shows that trivial $Q$-modules thickly generate $\dfd(Q)\simeq\Db(\B)$. Since $R_{\mathrm{sVec}}=k$, every $\q\in\Proj R_\B$ lies over the origin. Theorem~\ref{relative} and the equivalence $\Dsg(Q)\simeq\underline\B$ therefore give minimality of $\point{\q}{\underline\B}$ for every such $\q$.

        Restriction and coinduction descend to the stable categories since $Q\rtimes kH$ is free on both sides over $Q\rtimes kE$. Averaging splits the inclusion of $\one$ into the coinduced unit $k^{H/E}$. Thus Theorem~\ref{transfer} gives minimality of $\point{\p}{\underline\A}$ for all $\p\in\Proj R_\A$, which proves stratification.
    \end{proof}

    \Needspace{12\baselineskip}
    \section{The dg enlargement and finite generation}\label{enlarge}

    Assume $\operatorname{char} k=p>0$ and put $\C\coloneq\Ver_{p^m}$ with $m\ge2$. To apply Theorem~\ref{relative} we enlarge the distribution algebra of a finite subgroup of $\operatorname{GL}(X)$ to a dg Hopf algebra $Q$. We verify finiteness for $Q$ and then use a filtration to transfer minimality back along restriction. All restrictions below commute with inflation of $\C$.
    \Needspace{6\baselineskip}
    \subsection{The structural input}
    \begin{definition}[The linear subgroup and its dg enlargement]\label{def:enlargement}
        For any $X\in\C$, write $\mathsf{end}(X)\coloneq\underline{\Hom}_{\C}(X,X)\simeq X\otimes X^*$ for its internal endomorphism algebra.

        For projective $X$, let $K_X\subset\operatorname{GL}(X)$ be the finite infinitesimal subgroup of \cite[Proposition~2.2]{CFG26} for $p>2$ or Proposition~\ref{two:construction} for $p=2$. In centered coordinates its algebra of functions is the image of the symmetric group norm in each tensor degree on $\mathsf{end}(X)^*$. Write $B\coloneq\operatorname{Dist}(K_X)$ for the dual of this coordinate algebra.

        The construction of \cite[Lemma 3.1]{CFG26}, with Proposition~\ref{two:construction} for $p=2$, gives an inclusion of cocommutative dg Hopf algebras
        \[
        B\longrightarrow Q \coloneq N_-(s\,\mathsf{end}(X))\rtimes B,\qquad d(sv) \coloneq v .
        \]
        Here $N_-$ uses the alternating norm, $s$ places a generator in homological degree one, and the action in the smash product is adjoint.
    \end{definition}

    Assume $X$ is projective. Then $\mathsf{end}(X)$ and its dual are projective by rigidity. For $a<p^m$ the modules $\Hom_\C(P_i,(\mathsf{end}(X)^*)^{\otimes a})$ are projective over $k\mathfrak S_a$ for each indecomposable projective $P_i$. This follows from \cite[Lemma~2.1]{CFG26} for $p>2$ and Lemma~\ref{two:projective} for $p=2$. Thus the norm identifies coinvariants with invariants in these degrees, so the defining equations of $K_X$ have degree at least $p^m$. This is the bound used in Proposition~\ref{elemcase}. It can fail for arbitrary $X$. For $X=\one$ the degree-$p$ norm is already $p!\,\id_{\one}=0$.

    In each degree $Q$ is internally free as a left $B$-module, and $H_0(Q)=\one$.

    In odd characteristic the polynomial calculation for Theorem~\ref{relative} and the power lifts for finite generation come from \cite[Theorem 4.1, proof of Proposition 5.1 and Lemma 6.1]{CFG26}. To make the use of that calculation precise, the associated graded internal cohomology is polynomial on the lines $\theta^{\otimes d}$ in degree $d$. In each degree the coefficient filtration splits because the copy of $\Ver_p$ is semisimple and extension closed \cite[Proposition~4.59(ii)]{BEO23}. Choose lifts of the lines. The symmetry of the odd line cancels the sign of the cohomological shift, so the lifted generators commute in the twisted grading. The associated graded basis then proves polynomiality itself. Apply the power lifting lemma to the square of a homogeneous element. In characteristic two we give the corresponding argument separately in Theorem~\ref{thm:two-internal}.

    \Needspace{4\baselineskip}
    \begin{definition}[Elementary factors]\label{def:elementary}
        Choose a generator $g$ of $C_p$ and set $x\coloneq g-1$, so $kC_p\simeq k[x]/(x^p)$ as augmented algebras. In the dg enlargement $L\coloneq kC_p\otimes\Lambda(sx)$ take $x$ and $sx$ primitive, with $sx$ in homological degree one and $d(sx)\coloneq x$. We use $Q'$ for a tensor product of dg enlargements $Q$ and elementary factors $L$.
    \end{definition}

    The algebra $L$ is a dg Hopf algebra also at $p=2$. The exterior algebra on the cycle $x^{p-1}sx$ maps quasi-isomorphically to $L$ as an augmented dg algebra. Its bar calculation gives one polynomial variable of degree two, with a lift over $k$. This example explains why we retain dg modules. Over $\mathrm{Vec}$ the stable category of $H_0(L)=k$ is zero, whereas the unit of $\Dsg(L)$ survives after inverting the degree-two class by \eqref{dg:loc}. Internal cohomology of tensor products is the tensor product by the relative bar resolutions. Power lifts of the generators persist by inflation along the counit projections.

    \Needspace{6\baselineskip}
    \subsection{Finiteness for tensor products of enlargements}\label{enlarge:finite}
    \begin{lemma}\label{enlarge:fg}
        For any such product $Q'$, the ring $R_{Q'}$ is finitely generated and graded Hom in $\dfd(Q')$ is finite over it.
    \end{lemma}
    \begin{proof}
        Since $H_0(Q')=\one$, the inflated objects generate by truncation. By rigidity it suffices to test maps from $\one$ to these objects. Choose ordinary classes whose images under $e$ are positive even powers of the variables. These classes generate a polynomial algebra since their images are algebraically independent. Apply the spectral sequence of Section~\ref{sec:relative} to $Q'$ and a trivial-action object $M\in\C$. Its second page is finite over the tensor product of the even ambient cohomology and the polynomial algebra generated by the chosen powers. This follows by reducing the powers in each monomial to bounded remainders and applying \cite[Theorem~1.4]{BE22} to the finitely many coefficient objects, since the ambient cohomology is finite over its even part. The ambient classes survive by the section, and the edge classes are permanent by construction. Taking the lift algebra and the even ambient ring as $A$ and $B$ in \cite[Lemma~1.6]{FS97} gives finiteness in the abutment, as in \cite[Section~6.3]{CFG26}. Explicitly the ascending chain of boundaries stabilizes in the finite second page, so there is a last nonzero differential. Lifting homogeneous associated graded generators then suffices by finiteness of the filtration in each total degree. Taking $M=\one$ gives finite generation of the even ring as well.
    \end{proof}

    \Needspace{6\baselineskip}
    \subsection{Restriction through the enlargement}\label{enlarge:restriction}
    \begin{lemma}\label{enlarge:coind}
        Let $F$ be restriction from $Q$ to $B$ or from $Q^{\otimes E}\rtimes kE$ to $B^{\otimes E}\rtimes kE$, where a finite group $E$ permutes the factors by left translation. Internal coinduction $U$ is right adjoint to $F$ and satisfies $FU(Y)\in\ii Y$ for every object $Y$ of the target of $F$. The same holds for restriction from $L$ to $kC_p$ with $x$ primitive, also with an unchanged tensor factor.
    \end{lemma}
    \begin{proof}
        In the second case put $B' \coloneq B^{\otimes E}\rtimes kE$. The degree $j$ term of the larger algebra is $B'\otimes V_j$ as a left module, where $V_j$ is the total degree $j$ part of the suspended norm factors, carrying the adjoint action and permutation action. Normal ordering gives this description, with the right module structure given by moving the right multiplier past the suspended factors by the antipode. Equivalently the coefficient space of left-module maps into $Y$ has the diagonal action on $V_j^*\otimes Y$. This follows from the smash product identity
        \[
        v b=\sum b_{(1)}\big(S(b_{(2)})\cdot v\big)
        \]
        in left-free order, with symmetry understood. Internal Hom out of a free term is exact, so ordinary dg coinduction computes the right adjoint. After restriction, filtering by suspended degree gives a finite filtration with graded pieces shifts of $V_j^*\otimes Y$. For complexes $Y$ retain the differential of $Y$ in each piece. The layers preserve the localization kernel, hence so do the filtration stages by induction. The resulting triangles extend by filtered colimits, giving $FU(Y)\in\gen Y$ as required in Proposition~\ref{filter}. Taking $E=1$ gives the first case. For $L$ over $kC_p$ filter by the degree in $sx$. Both filtrations persist with an unchanged tensor factor.
    \end{proof}

    \Needspace{7\baselineskip}
    \begin{proposition}[The target of diagonal restriction]\label{elementarytarget}
        For an elementary abelian $p$-group $E$ and $Q$ as above, $\point{\p}{\Dsg(Q\otimes kE)}$ is minimal for every $\p\in\Proj R_{Q\otimes kE}$ over the origin of $\C$.
    \end{proposition}
    \begin{proof}
        Choose a basis of $E$ of size $d$ and identify $kE\simeq(kC_p)^{\otimes d}$. First give each factor the primitive coproduct of Definition~\ref{def:elementary} and restrict from $Q\otimes L^{\otimes d}$ to $Q\otimes kE$. By Lemma~\ref{enlarge:fg}, Theorem~\ref{relative} applies to $Q\otimes L^{\otimes d}$. Lemma~\ref{enlarge:coind} and Proposition~\ref{filter} then give minimality, since the inverse image of a prime over the origin of $\C$ again lies over the origin.

        Now restore the group coproduct $\Delta(g)=g\otimes g$ on each factor. The perfect subcategory, the unit, its graded endomorphisms and their cones are unchanged. For either coproduct the inflated objects of $\C$ generate by truncation and nilpotence of the augmentation ideal of $kE$. Tensoring with them is unchanged, so the two collections of thick tensor ideals agree. In particular the ideals generated by the denominator cones agree, giving the same triangulated localization. The inflated objects still generate the Ind-completed localization under triangles and coproducts. Their actions agree there by extension from compacts, so the localizing tensor ideals also agree. By \eqref{eq:pointcompact} the point categories coincide, so minimality passes to the group coproduct.
    \end{proof}
    \Needspace{9\baselineskip}
    \section{Diagonal restriction and permutation actions}
    \label{sec:wreath}

    \begin{definition}[Permutation action and diagonal restriction]\label{def:diagonal}
        Keep $Q$ and $\C$ as in Section~\ref{enlarge} and let $P$ be a projective generator of $\C$. Let a finite group $E$ of order $q$ permute the factors of $Q^{\otimes E}$ by left translation. Put
        \[
        N_0\coloneq Q^{\otimes E},\qquad W\coloneq N_0\rtimes kE,\qquad T\coloneq Q\otimes kE .
        \]
        By cocommutativity the iterated coproduct is $E$-invariant and defines a Hopf map $T\to W$ fixing $kE$. Write $F\colon\dfd(W)\to\dfd(T)$ for restriction along this diagonal and $U$ for its right adjoint.
    \end{definition}

    We prove finite generation for any finite group $E$, as needed for the component group in Appendix~\ref{sectwo}. For the application of Theorem~\ref{transfer} to diagonal restriction we then specialize to elementary abelian $p$-groups.

    \subsection{Finiteness for the permutation action}
    \begin{lemma}\label{wreath:fg}
        The ring $R_W$ is finitely generated and graded Hom in $\dfd(W)$ is finite over it. For each pair $A,B$ of finite $kE$-modules in $\C$, inflated to $W$, the spectral sequence \eqref{groupSS} collapses at a finite page.
    \end{lemma}
    \begin{proof}
        Lemma~\ref{enlarge:fg} gives finiteness for $\dfd(N_0)$. For each homogeneous $v\in\Ext^{\rm ev}_{N_0}(\one,\one)$, the orbit product $\prod_{g\in E}g v$ lifts to an ordinary class over $W$. Tensor a roof for $v$ over its translates and permute the factors, using cocommutativity and the even shift. A bounded-above roof suffices, since tensor product over the base is exact and the tensor power is finite. This is the norm argument of \cite[Section~7.1]{CFG26}. Choose finitely many such products generating a subalgebra $S$ over which $R_{N_0}$ is finite. In each step choose a positive homogeneous $v$ outside all translates of the positive-dimensional minimal primes of the preceding ideal, by taking a common degree and avoiding finitely many proper linear subspaces. The dimension drops until the quotient is finite dimensional. Induction on degree proves the assertion.

        For $A,B$ as in the statement, the group cohomology spectral sequence is
        \begin{equation}\label{groupSS}
            H^a(E,\Ext^b_{N_0}(A,B))\ \Longrightarrow\ \Ext^{a+b}_{W}(A,B).
        \end{equation}
        Take a projective resolution $L_\bullet\to\one$ in $\C$ with trivial $E$-action. Resolve $A$ by $L_\bullet\otimes A$, whose terms are projective in $\C$ by rigidity. Tensor with the equivariant relative bar resolution over $N_0$ and the group bar resolution over $kE$. The free group factor untwists the diagonal action. As in Section~\ref{sec:relative}, filtering by the sum of the three resolution degrees shows that the total resolution computes Ext. Apply $\Hom_W(-,B)$ and filter by group degree to obtain \eqref{groupSS}. A lift $L_\bullet\to L_\bullet\otimes L_\bullet$ of the unit diagonal is automatically $E$-equivariant. Together with the two bar diagonals it makes \eqref{groupSS} a module over the first-quadrant ring sequence for $A=B=\one$.

        Put $Y=\Ext^\bullet_{N_0}(A,B)$. It is finite over $S$ by Lemma~\ref{enlarge:fg}, and $E$ fixes $S$. Filter $Y$ by powers of $\operatorname{rad}(kE)$. Each layer is a finite sum of $U\otimes_k L_U$, where $U$ runs over the simple $kE$-modules and the graded multiplicity spaces $L_U$ are finite over $S$. Indeed $k$ is algebraically closed and $S$ is noetherian. Since the group bar resolution is finite in each degree, the cohomology of such a summand is $H^\bullet(E,U)\otimes_k L_U$, finite over $H^{\rm ev}(E,k)\otimes_k S$ by \cite[Theorem~1.1]{FS97} applied to the constant group. Long exact sequences give the same finiteness for the second page of \eqref{groupSS}.

        The bottom edge is inflation from $E$, split by restriction to $kE$ followed by augmentation on the $H_\C$ factor in K\"unneth. The other edge is restriction to $N_0$, so the chosen generators of $S$ are permanent by the orbit construction. Use the algebra generated by their lifts and the inflated $H^{\rm ev}(E,k)$. The argument of \cite[Lemma~1.6]{FS97} gives a finite collapse page and finiteness of the abutment over this finitely generated algebra of even classes. Taking $A=B=\one$ gives finite generation of $R_W$. Since $H_0(W)=kE$, the inflated objects generate $\dfd(W)$ by truncation, proving finiteness for all pairs.
    \end{proof}

    \Needspace{10\baselineskip}
    \subsection{Restriction to the diagonal}
    For the rest of this section let $E$ be an elementary abelian $p$-group.
    \begin{definition}[The Bockstein product]\label{def:bockstein}
        Write $D_E$ for the product of the Bocksteins of all nonzero $\mathbb F_p$-linear forms on $E$, using their squares for $p=2$. Set $D_1\coloneq1$ and use $D_E$ also for its inflations.
    \end{definition}

    The class $D_E$ restricts to zero on every proper subgroup.

    \begin{proposition}\label{prop:wreath}
        After inverting $D_E$, the adjunction unit $P\to UF(P)$ is split monic. Consequently $\point{\p}{\Dsg(W)}$ is minimal for every $\p\in\Proj R_W$ over the origin with $D_E\notin\p$.
    \end{proposition}
    \begin{proof}
        Coinduction preserves bounded finite cohomology. Indeed multiplication identifies $W$ as a left dg $T$-module with $T\otimes Q^{\otimes(E\setminus\{1\})}$. On the component $g\in E$, the permutation sends the omitted coordinate to $g$. Placing it first, the resulting map is $x\otimes y\mapsto\sum x_{(1)}\otimes\Delta^{(q-1)}(x_{(2)})y$, with inverse obtained by inserting the antipode on $x_{(2)}$. Here $\Delta^{(q-1)}$ has $q-1$ outputs and $\Delta^{(0)}$ is the counit. Thus coinduction tensors underlying complexes by the dual of a bounded finite complex and computes $U$.

        For a monomial $x^\alpha$ in the polynomial ring of Section~\ref{sec:relative}, put $w(\alpha)\coloneq |x^\alpha|$. The internal class $x^\alpha$ gives a map $P\dshift{-w(\alpha)}\to P$ over $Q$ by the projective-source formula \eqref{eq:projective-action}. Inflate it to $T$ and take its adjoint. We claim that the resulting map
        \begin{equation}\label{eq:wreath-free}
            \bigoplus_{0\leq\alpha_i<q}P\dshift{-w(\alpha)}
            \longrightarrow UF(P)
        \end{equation}
        is an isomorphism after inverting $D_E$. The zero multi-index gives the unit.

        Apply $\Hom^\bullet_{\dfd(W)}(P,-)$ and adjunction. On each summand the map is diagonal restriction followed by composition with the inflated class. For trivial-action $B\in\C$, the spectral sequence \eqref{groupSS} for maps from $P$ to $B$ has second page
        \begin{equation}\label{eq:wreath-lhs}
            H^a\!\left(E,\Hom_{\C}(P,\underline H^b(Q^{\otimes E},\one)\otimes B)\right)
        \end{equation}
        by projectivity of $P$. Indeed $L_\bullet\otimes P\to P$ is a homotopy equivalence in $\C$ with trivial $E$-action. For $T$ replace $Q^{\otimes E}$ by $Q$ with trivial $E$-action. This sequence degenerates by K\"unneth. We describe the filtered map explicitly.

        For $D=N_0$ or $Q$ let $B_D$ denote its relative bar resolution and put $C_D^\bullet(U,V)\coloneq\Hom_D^\bullet(B_D\otimes U,V)$ at the cochain level for inflated $U,V$. Fix $\alpha$, put $w=w(\alpha)$ and $V_\alpha=\theta^{\otimes(-w)}\otimes P$, so the corresponding summand of \eqref{eq:wreath-free} is $\Sigma^{-w}V_\alpha$. Choose a cocycle $z_\alpha\in C_Q^w(V_\alpha,P)$ representing $x^\alpha$. Since $E$ acts trivially on $Q$ and the coefficients, this is a total cocycle in group degree zero. The diagonal $Q\to N_0$ induces an $E$-equivariant restriction on bar cochains. With total differential $\delta_E+(-1)^a d_{\rm bar}$ in group degree $a$, the map is
        \[
        \begin{aligned}
            \Sigma^{-w}\operatorname{Tot}C^\bullet(E,C_{N_0}^\bullet(P,V_\alpha))
            &\longrightarrow\operatorname{Tot}C^\bullet(E,C_Q^\bullet(P,P)),\\
            f&\longmapsto (-1)^{aw}z_\alpha\smile\Res(f).
        \end{aligned}
        \]
        Here the cup pairing composes the coefficient maps. The sign accounts for the shift of the source differential. The map preserves group degree and takes bidegree $(a,b)$ before shifting to $(a,b+w)$. On cohomology it is precisely restriction followed by composition as above.

        By internal K\"unneth, the monomials indexing the coefficients in \eqref{eq:wreath-lhs} are tuples $(x^{\beta_g})_{g\in E}$. Indeed tensoring the relative bar resolutions gives the external product via the counit projections $Q^{\otimes E}\to Q$. Each projection composed with the diagonal is the identity, so restriction multiplies the entries. The signs from permuting the coefficient lines cancel the Koszul signs. Every nonconstant tuple has proper stabilizer, so its orbit contribution vanishes after inverting $D_E$ by Shapiro's lemma. Up to the displayed sign, a constant tuple $\beta_g=\beta$ in summand $\alpha$ maps to $x^{q\beta+\alpha}$, identifying the coefficient space
        \[
        H^\bullet(E,k)[D_E^{-1}]\otimes_k
        \Hom_\C(P,\theta^{\otimes(qw(\beta)+w(\alpha))}\otimes P)
        \]
        with the corresponding target summand. Coordinatewise division by $q$ proves that the localized second pages are isomorphic.

        By Lemma~\ref{wreath:fg} the finitely many source sequences have a common finite collapse page. In total degree $n$ put $F_j=F^{n-j}$ for the decreasing group filtration. In the summand indexed by $\alpha$ the internal index is $j=b+w$, so $F_j=0$ for $j<w$. Multiplication by $D_E$ increases total and group degree equally and hence preserves $j$. Exactness of filtered colimits identifies the associated graded after localization with the localized last page. The filtrations remain exhaustive and vanish for $j<0$, so induction on $j$ gives the isomorphism on localized Hom.

        Both sides of \eqref{eq:wreath-free} lie in $\thick(P)$. Indeed, $UF(P)\simeq P\otimes U\one$. Since $E$ is a $p$-group, powers of the augmentation ideal of $kE$ filter each heart object by objects with trivial $E$-action. These generate $\dfd(W)$ and tensoring them with $P$ gives objects of $\add(P)$. Hence the localized cone lies in $\thick(P)$ and is right orthogonal to $P$, so vanishes.

        After localization at $\p$ the splitting exhibits $P$ as a summand of $P\otimes U\one$. Thus $g_\p\in\gen P\subseteq\gen{U\one}$ by \eqref{P} and \eqref{dg:loc}. Every $\q$ of $R_T$ over $\p$ belongs to $\Proj R_T$ and lies over the origin of $\C$. Proposition~\ref{elementarytarget} gives minimality there, so Theorem~\ref{transfer} applies.
    \end{proof}

    \Needspace{9\baselineskip}
    \section{Internal group schemes and reconstruction}\label{groups}

    \begin{notation}[Stable internal representations]\label{def:internal}
        For a finite group scheme $G$ in $\C=\Ver_{p^m}$, write $\K(G)\coloneq\underline{\Rep_{\C}G}$ for the stable category of finite internal representations and $\T(G)$ for the stable category of all ind-objects. Thus $\K(G)=\T(G)^c$. We use ordinary even cohomology as scalars.
    \end{notation}

    We use Balmer's theorem to reduce to elementary abelian component groups. At each prime the Bocksteins determine a subgroup to which Proposition~\ref{elemcase} applies. After reconstruction, Proposition~\ref{productdescent} transfers minimality to every point of $\Proj R_\A$.

    \Needspace{7\baselineskip}
    \begin{lemma}[Restriction to a closed subgroup]\label{subgroup}
        Suppose $J\subset G$ is a closed subgroup and the kernel $I$ of $\mathcal O(G)\to\mathcal O(J)$ is nilpotent. Restriction and its right adjoint induce an adjunction $F\colon\K(G)\rightleftarrows\K(J):U$ with $FUY\in\ii Y$ for every $Y$.
    \end{lemma}
    \begin{proof}
        First work with finite comodules. Every $J$-comodule embeds in a cofree one, which is a quotient of a restricted cofree $G$-comodule. Thus restriction is dominant, so $U$ is exact and $F$ preserves projectives \cite[Lemma~3.2(ii,iii)]{NP22}. Its right adjoint preserves injectives, hence projectives, so the adjunction descends. Every projective $J$-comodule is injective, so its embedding splits. Thus every finite $Y$ is a quotient of some $FZ$.

        Put $A\coloneq FU\one$. Its augmentation ideal $L$ is nilpotent, since $U\one$ consists of right $J$-invariant functions on $G$ and those vanishing at the identity lie in $I$. By lax monoidality $FUY$ is an $A$-module. The counit identifies $FUY/LFUY$ with $Y$, first for $Y=FZ$ by the projection formula, then by right exactness using presentations by such objects. Multiplication gives natural epimorphisms
        \[
        (L^j/L^{j+1})\otimes Y\longrightarrow L^jFUY/L^{j+1}FUY .
        \]
        The difference of the lengths of $A\otimes Y$ and $FUY$ is therefore nonnegative. It is additive in short exact sequences and zero on every $FZ$, hence zero on every quotient of $FZ$. Thus all these epimorphisms are isomorphisms. The filtration therefore puts $FUY$ in $\ii Y$ stably. Moreover its layers are exact functors preserving projectives. By induction so are the filtration stages, since extensions of projectives split. Extending this filtration to ind-objects by filtered colimits and passing to the stable category gives triangles with factors $(L^j/L^{j+1})\otimes Y$ for arbitrary $Y$. Localizing these triangles gives the hypothesis of Proposition~\ref{filter}.
    \end{proof}

    \Needspace{7\baselineskip}
    \step{An equivariant embedding}
    Let $H$ be infinitesimal in $\C$ with coordinate augmentation ideal $I_H$ satisfying $I_H^{p^m}=0$. For a projective generator $P$ of $\C$, take $X \coloneq \operatorname{Dist}(H)\otimes P$ with the regular action on the first factor. Then $X$ is projective by rigidity. Evaluation at the unit proves faithfulness of the regular algebra representation. Tensoring with $P$ preserves this injection by the coevaluation monomorphism. Dually the matrix coefficients surject onto $\mathcal O(H)$. The bound on the augmentation ideal and the degree bound for the equations of $K_X$ show that the representation factors through $K_X$, as in the odd-characteristic proof of \cite[Corollary~2.3]{CFG26}, using Appendix~\ref{sectwo} when $p=2$. Write $i$ for the embedding.

    For any finite group $\Pi$ acting on $H$, the translates of $i$ give a closed embedding
    \begin{equation}\label{eq:permutation-embedding}
        H\rtimes\Pi\ \longrightarrow\ K_X^{\,\Pi}\rtimes\Pi,\qquad
        (h,g)\longmapsto ((i(a^{-1}\cdot h))_{a\in\Pi},g).
    \end{equation}
    Here $\Pi$ permutes the factors by left translation and the identity coordinate recovers $i$. On each component the kernel on coordinate algebras lies in the nilpotent augmentation ideal of $\mathcal O(K_X^{\,\Pi})$, so it is nilpotent.

    \Needspace{7\baselineskip}
    \begin{proposition}[Elementary abelian component groups]\label{elemcase}
        Let $H$ be infinitesimal in $\C$ with $I_H^{p^m}=0$ for its coordinate augmentation ideal, and let an elementary abelian $p$-group $E$ act on $H$. The ideal $\Gamma_\p\T(H\rtimes E)$ is minimal for every $\p$ over the origin with $D_E\notin\p$. Here $D_E$ is inflated from $E$ as in Definition~\ref{def:bockstein}.
    \end{proposition}
    \begin{proof}
        Use \eqref{eq:permutation-embedding} with $\Pi=E$. Let $\q$ be the inverse image of $\p$ under restriction on cohomology along this embedding. Put $B\coloneq\operatorname{Dist}(K_X)$ and let $Q$ be its enlargement from Section~\ref{enlarge}. Consider the inverse image of $\q$ under restriction from $Q^{\otimes E}\rtimes kE$ to $B^{\otimes E}\rtimes kE$. Both inverse images lie in the respective projective spectra by finiteness and satisfy the hypotheses on $\p$ since restriction preserves inflation from $\C$ and $E$.

        Proposition~\ref{prop:wreath} gives minimality at the inverse image of $\q$. Localize this restriction there. By \eqref{dg:loc} and the identification for ordinary algebras, Proposition~\ref{filter} and Lemma~\ref{enlarge:coind} give minimality of $\Gamma_\q\T(K_X^{\,E}\rtimes E)$. Applying Proposition~\ref{filter} at $\q$ to \eqref{eq:permutation-embedding} with Lemma~\ref{subgroup} gives minimality at $\p$.
    \end{proof}

    \Needspace{6\baselineskip}
    \begin{lemma}[Minimality over the origin]\label{components}
        Let $G=H\rtimes\Pi$ in $\C=\Ver_{p^m}$ with $m\ge2$, where $\Pi$ is a finite constant group and $H$ is infinitesimal with $I_H^{p^m}=0$. For every $\p\in\Proj R_{\Rep_\C(G)}$ over the origin of $\C$, the ideal $\Gamma_\p\T(G)$ is minimal.
    \end{lemma}
    \begin{proof}
        For $E\leq\Pi$, restriction to $H\rtimes E$ has exact right adjoint $U_E$ given by coinduction, with $U_E\one=k[\Pi/E]$ inflated from $\Pi$. Both functors preserve projectives. Restriction commutes with inflation from $\C$, so primes above $\p$ still lie over the origin.

        By \cite[Theorem~4.3 and Proposition~3.15]{Bal16}, the $k[\Pi/E]$ for elementary abelian $p$-subgroups $E$ generate $\Db(k\Pi\text{-}\mathrm{mod})$ as a thick tensor ideal. If $p\nmid|\Pi|$, this follows by averaging with $E=1$. Inflation followed by stabilization therefore gives $\one\in\langle\bigoplus_E U_E\one\rangle$ in $\K(G)$. By Theorem~\ref{transfer} it suffices to treat elementary abelian component groups.

        Now take $\Pi=E$ elementary abelian and fix any $\p$ over the origin for $H\rtimes E$. Write $E^\vee\coloneq\Hom(E,\mathbb F_p)$ and $\beta\chi$ for the inflated Bockstein of $\chi\in E^\vee$. Put
        \[
        W_\p\coloneq\{\chi\in E^\vee\mid\beta\chi\in\p\},\qquad L\coloneq W_\p^\perp\leq E .
        \]
        By additivity of the Bockstein, $W_\p$ is an $\mathbb F_p$-subspace. Choose a basis $\chi_1,\ldots,\chi_s$. By \cite[(4.4)]{Bal16}, $\cone(\beta\chi_i)\in\ii{k[E/\ker\chi_i]}$. Including the $\beta\chi_i$ among the generators of $\p$ gives
        \[
        g_\p\in\gen{\cone(\p)}\subseteq
        \gen{\bigotimes_{i=1}^s k[E/\ker\chi_i]}=\gen{k[E/L]},
        \]
        since the quotient maps identify $E/L$ with $\prod_i E/\ker\chi_i$ as $E$-sets.

        Every nonzero form on $L$ extends to a form on $E$ outside $W_\p$. By naturality of Bocksteins, $D_L\notin\q$ for every $\q$ above $\p$ under restriction to $H\rtimes L$. Proposition~\ref{elemcase} gives minimality at each such $\q$, and Theorem~\ref{transfer} gives it at $\p$.
    \end{proof}
    \Needspace{16\baselineskip}
    \subsection{Reconstruction in positive characteristic}\label{sec:charpos}
    Write $\C_j\coloneq\Ver_{p^j}$.

    \begin{proposition}[Reconstruction of the Deligne product]\label{prop:reconstruction}
        Let $\A$ be a symmetric finite tensor category over an algebraically closed field $k$ of characteristic $p>0$ and let $\omega\colon\A\to\C_n$ be a symmetric tensor functor. Then there is a finite group scheme $K_\omega$ in $\C_n$ with
        \[
        \A\boxtimes\C_m\simeq\Rep_{\C_m}(K_\omega)\quad(m\ge n),\qquad
        \mathcal O(K_\omega)\simeq\int^{X\in\A}\omega(X)^*\otimes\omega(X).
        \]
        For each $m\ge n$ the equivalence is symmetric monoidal and identifies $X\boxtimes Y\mapsto\omega(X)\otimes Y$ with the forgetful functor and its section $Y\mapsto\one\boxtimes Y$ with inflation.

        Moreover, $K_\omega\simeq H\rtimes\Pi$ with $H$ infinitesimal and $\Pi$ finite constant. The augmentation ideal $I_H$ satisfies $I_H^{p^m}=0$ for all sufficiently large $m$.
    \end{proposition}
    \begin{proof}
        Apply relative reconstruction \cite[Theorems~6.7 and~6.11 and Corollary~6.19]{LM25} to the functor and section above, as in \cite[Section~7.2]{CFG26}. The section gives the trivial $K_\omega$-action. The coend formula follows since module natural transformations are determined on $X\boxtimes\one$ and extend by tensoring with $\id_Y$. Symmetry makes the coordinate algebra commutative. Projective presentations compute the coend by coequalizing the two actions of the endomorphism algebra of a projective generator of $\A$. The exact tensor inclusion $\C_n\hookrightarrow\C_m$ preserves this coequalizer and its Hopf operations, so the same $K_\omega$ works at every level.

        The category $\C_n$ is maximally nilpotent by \cite[Proposition~4.1]{CFNO26} and geometrically reductive by \cite[Theorem~A]{Cou26}, since geometric reductivity passes from the union to its full tensor subcategories. In characteristic two see also \cite[Theorems~9.2.1 and~9.3.7]{CEO24}. The decomposition follows from \cite[Example~3.17]{CS25} and nilpotence of $I_H$ from \cite[Lemma~2.22, (1)$\Rightarrow$(6)]{CS25}.
    \end{proof}

    \Needspace{7\baselineskip}
    \begin{theorem}[Stable stratification via a Verlinde fibre functor]\label{comp:internal}
        Let $k$ be algebraically closed of characteristic $p>0$. If a symmetric finite tensor category $\A$ admits a symmetric tensor functor $\omega\colon\A\to\C_n$, then $R_\A$ stratifies $\stA$. In particular this applies to $\Rep_{\C_n}(G)$ by the forgetful functor.
    \end{theorem}
    \begin{proof}
        By Proposition~\ref{prop:reconstruction}, write $K_\omega\simeq H\rtimes\Pi$ and choose $m\ge\max(n,2)$ with $I_H^{p^m}=0$. For $\p\in\Proj R_\A$, its inverse image $\q$ under augmentation $R_{\A\boxtimes\C_m}\to R_\A$ lies over the origin of $\C_m$. Under the resulting equivalence, Lemma~\ref{components} gives minimality at $\q$ and Proposition~\ref{productdescent} gives it at $\p$. This covers every nonzero point of $\stA$.
    \end{proof}

    \Needspace{9\baselineskip}
    \begin{corollary}[Stable stratification in positive characteristic]\label{comp:positive}
        Let $\A$ be a symmetric finite tensor category over an algebraically closed field $k$ of characteristic $p>0$. Then $R_\A$ stratifies $\stA$.
    \end{corollary}
    \begin{proof}
        Apply Theorem~\ref{comp:internal} to the symmetric tensor functor supplied by \cite[Theorem~B]{CF26a}.
    \end{proof}

    \Needspace{11\baselineskip}
    \subsection{Descent and the derived origin}\label{sec:finish}
    We now allow any field $k$.

    \begin{proposition}[Descent of stable stratification]\label{strat:descent}
        Let $\A$ be a symmetric finite tensor category over $k$. If $R_{\A_{\bar k}}$ stratifies $\bigcat{\underline{\A_{\bar k}}}$, then $R_\A$ stratifies $\stA$.
    \end{proposition}
    \begin{proof}
        Put $R=R_\A$. Since $\A$ is symmetric, base change in Section~\ref{nc:scalars} gives $\bar R\coloneq R_{\A_{\bar k}}=\bar k\otimes_k R$. For a nonbraided example where this equality fails, see the \hyperlink{center-base-change}{end of Section~\ref*{app:imperfect}}.

        Present $\A$ by a finite-dimensional algebra $\Lambda$. By \cite[Section~5.1.1]{CEOP23}, $\Ind(\A_{\bar k})$ consists of $\bar k$-modules in $\Ind(\A)$, hence of modules over $\bar k\otimes_k\Lambda$. Thus scalar extension $E$ and restriction $U$ on ind-objects are extension and restriction along $\Lambda\to\bar k\otimes_k\Lambda$. Both are exact and preserve projectives by freeness, so they descend to the big stable categories. For a $k$-basis $I$ of $\bar k$ we have
        \[
        U\one\simeq\bigoplus_I\one,\qquad UEX\simeq\bigoplus_I X.
        \]
        Thus $E$ is conservative, and $EY\in\gen{EX}$ implies $Y\in\gen X$ by the projection formula.

        Fix $\p\in\Proj R$ and $0\ne X\in\Gamma_\p\stA$. We claim that
        \[
        \supp_{\bar R}(EX)=\{\q\in\Proj\bar R\mid \q\cap R=\p\}.
        \]
        For homogeneous $r\notin\p$, multiplication by $r$ is invertible on $X$. For homogeneous $r\in\p$, the telescope $X[1/r]$ is zero by torsion. Both properties pass to $EX$ and its point pieces. An element in the symmetric difference of $\p$ and $\q\cap R$ therefore forces $\Gamma_\q EX=0$. The support is nonempty by local-to-global and invariant under $\operatorname{Aut}(\bar k/k)$ by scalar extension.

        This group acts transitively on the fibre. Indeed put $K=\operatorname{Frac}(R/\p)$. Each prime over $\p$ determines a prime of $\bar k\otimes_k K$, with residue field algebraic over $K$. Embedding this field over $K$ into an algebraic closure of $K$ gives an embedding of $\bar k$ whose image is the relative algebraic closure of $k$ there. Any two such embeddings differ by a $k$-automorphism of $\bar k$. This proves transitivity, including for imperfect $k$, and establishes the claim.

        For every $Y\in\Gamma_\p\stA$, stratification over $\bar k$ now gives $EY\in\gen{EX}$. Reflection of this inclusion proves minimality at $\p$.
    \end{proof}

    \begin{proposition}[Adjoining the origin]\label{strat:origin}
        If $R_\A$ stratifies $\stA$ for a symmetric finite tensor category $\A$, then it stratifies $\dbA$ with support $\Sp R_\A$.
    \end{proposition}
    \begin{proof}
        At each $\p\in\Proj R_\A$, localization kills the perfect complexes since a positive denominator kills a projective generator $P$. Proposition~\ref{nc:origin} therefore identifies the localized compact categories and hence their big point categories. At $\m=R_\A^{>0}$ we have
        \[
        \Gamma_\m\dbA=\gen{\cone(\m)}=\Loc(P)\simeq\D(\Ind\A).
        \]
        Indeed $\cone(\m)$ vanishes stably by \eqref{nc:cones} and $P$ is $\m$-torsion. The realization functor extending $\Db(\A)\to\D(\Ind\A)$ induces the equivalence since it identifies the compact generator $P$ on both sides and all its graded endomorphisms. It commutes with tensoring by $P$.

        For $0\ne X\in\Loc(P)$ work in this realization. Each ind-object has a finite radical filtration with layers arbitrary sums of simples, by a finite-dimensional algebra presentation. Tensoring by $P$ makes each layer projective and splits the filtration. Thus
        \[
        P\otimes X\simeq\bigoplus_{i\in\mathbb Z}\Sigma^{-i}(P\otimes H^iX)
        \]
        by lifting the projective cohomology through cycles. Some summand contains $P\otimes S$ for a simple $S$, a projective generator as in Proposition~\ref{nc:origin}. Hence $P\in\gen X$, proving minimality at the origin.
    \end{proof}

    \begin{proof}[Proof of Theorem~\ref{main}]
        Theorem~\ref{thm:symmetric-eo} gives \textup{(EO)}. Over $\bar k$, stable stratification follows from Theorem~\ref{comp:zero} in characteristic zero and Corollary~\ref{comp:positive} in positive characteristic. Proposition~\ref{strat:descent} now gives stable stratification over $k$, and Proposition~\ref{strat:origin} gives derived stratification. The support bijections follow from Section~\ref{local:finite}.
    \end{proof}

    \Needspace{10\baselineskip}
    \subsection{The homological and cohomological spectra}\label{sec:homological}
    \begin{corollary}[Cohomological comparison]\label{cor:comparison}
        Let $\A$ be a symmetric finite tensor category over any field $k$. The comparison maps
        \[
        \Spc(\underline\A)\xrightarrow{\ \rho\ }\Proj R_\A,\qquad
        \Spc(\Db(\A))\xrightarrow{\ \rho\ }\Sp R_\A
        \]
        are homeomorphisms.
    \end{corollary}
    \begin{proof}
        For $\p\in\Proj R_\A$ the compact objects of $\Gamma_\p\stA$ form $\J_\p$ by \eqref{eq:pointcompact}. By Theorem~\ref{main} any nonzero one generates the point category as a localizing tensor ideal. Taking compacts in the localization shows that it generates $\J_\p$ as a thick ideal. Lemmas~\ref{nc:point} and~\ref{nc:support} give stable comparison, and Proposition~\ref{nc:origin} gives derived comparison.
    \end{proof}

    \Needspace{10\baselineskip}
    \begin{corollary}[Nerves of Steel]\label{cor:nerves}
        For every symmetric finite tensor category $\A$ over any field $k$, the homological comparison map $\varphi_\K\colon\Spch(\K)\to\Spc(\K)$ is a homeomorphism for both $\K=\underline\A$ and $\K=\Db(\A)$.
    \end{corollary}
    \begin{proof}
        Take $(\T,\K)=(\stA,\underline\A)$ or $(\dbA,\Db(\A))$. In either case $\T$ is rigidly-compactly generated with $\T^c=\K$. By Corollary~\ref{cor:comparison} we identify $\Spc(\K)$ with $S=\Proj R_\A$ or $S=\Sp R_\A$, respectively. Both spaces are noetherian by Theorem~\ref{thm:symmetric-eo}.

        For $\p\in S$, we show that the Balmer--Favi point functor is $\Gamma_\p$ of Definition~\ref{def:tttorsion}. Write $V_S(\mathfrak a)=\{\q\in S\mid\mathfrak a\subseteq\q\}$ and put
        \[
        Z(\p)=\{\q\in S\mid\q\nsubseteq\p\}
        =\bigcup_{r\notin\p}V_S(r),
        \]
        where $r$ ranges over homogeneous elements. Since $\{\p\}=V_S(\p)\setminus Z(\p)$, the Balmer--Favi construction first localizes away from $Z(\p)$ and then takes local cohomology with support in $V_S(\p)$ \cite[Definition~2.7 and Remark~2.8]{BHS23b}.

        By Definition~\ref{def:comparison}, $\supp\cone(r)=V_S(r)$. Balmer's classification \cite[Theorem~4.10]{Bal05} therefore identifies the thick ideal of compacts supported in $Z(\p)$ with the one generated by the cones of the $r\notin\p$. Killing these cones inverts the corresponding scalars, so the first step gives $\T_\p$. Likewise $\supp\cone(\p)=V_S(\p)$, so the second step is right adjoint to the inclusion of $\gen{\cone(\p)}$ in $\T_\p$. By \eqref{eq:pointcompact} this ideal is $\Gamma_\p\T$, as claimed.

        Theorem~\ref{main} now gives stratification by Balmer--Favi support. Thus $\varphi_\K$ is a homeomorphism by Barthel--Heard--Sanders \cite[Theorem~4.7]{BHS23a}. In fact $\T$ is also homologically stratified by Barthel--Heard--Sanders--Zou \cite[Theorem~9.6]{BHSZ26}.
    \end{proof}

    \Needspace{7\baselineskip}
    \begin{proof}[Proof of Theorem~\ref{main:homological}]
        Corollaries~\ref{cor:comparison} and~\ref{cor:nerves} give the two rows of homeomorphisms. Since the symmetry makes every object central, the homological primes of Nakano, Vashaw and Yakimov are exactly Balmer's maximal Serre tensor ideals, with the same topology \cite[Theorem~4.6 and Definition~4.7]{NVY25}.

        Symmetry makes every cohomology class central. Passing to even degrees and to stable self-Ext leaves projective support unchanged by Sections~\ref{intro} and~\ref{nc:quotient}. Thus the central cohomological support of \cite[Conjecture~9.1]{NVY25} is $V$. By \eqref{nc:image}, $V(X)=\rho(\supp X)$, so $V$ is a support datum. For each $\PP\in\Spc(\underline\A)$ we obtain
        \[
        X\in\eta(\rho(\PP))\quad\Longleftrightarrow\quad
        \rho(\PP)\notin V(X)\quad\Longleftrightarrow\quad X\in\PP .
        \]
        Hence $\eta=\rho^{-1}$, proving \cite[Conjecture~9.1]{NVY25}.

        Since $\underline\A$ is rigid and its spectrum is noetherian, \cite[Theorem~4.10]{Bal05} gives the stated classification. The product of two ideals is generated by the tensor products of their objects, so $V(X\otimes Y)=V(X)\cap V(Y)$ identifies ideal products with intersections. This proves both parts of \cite[Conjecture~E]{NVY24}.
    \end{proof}

    \Needspace{11\baselineskip}
    \appendix
    \section{Cohomology and finite generation in characteristic two}\label{sectwo}

    We prove the characteristic-two calculation needed in Section~\ref{enlarge}, following \cite[Sections~2--6]{CFG26}. Polynomiality of internal cohomology allows us to apply Theorem~\ref{relative}. Lifting powers through the edge homomorphism gives finite generation for the dg enlargement. In Section~\ref{app:two-eo} we use coinduction to deduce \textup{(EO)} with coefficients for every symmetric finite tensor category in characteristic two.

    \Needspace{6\baselineskip}
    \begin{notation}[Tilting objects and parity]\label{def:tilting}
        Until Theorem~\ref{thm:two-eo}, $k$ is algebraically closed of characteristic two, $m\geq 2$, and
        \[
        \mathcal C \coloneq \operatorname{Ver}_{2^m},\qquad N \coloneq 2^m,\qquad h \coloneq N/2.
        \]
        Write $T(a)$ for the indecomposable $\mathrm{SL}_2$-tilting module of highest weight $a$ and also for its image in $\C$. Put $V\coloneq T(1)$ and let $W\coloneq T(h-1)$ be the Steinberg object. We use the
        $\mathbb Z/2$-grading coming from the central group scheme
        $\mu_2\subset\mathrm{SL}_2$. In particular $T(a)$ has parity $a\bmod 2$.
    \end{notation}

    This grading is independent of the shift by $\theta$ in Definition~\ref{def:shift}, which is trivial in characteristic two. We use the group scheme since the central element
    $-1$ acts trivially on every object.

    \Needspace{7\baselineskip}
    \begin{definition}[Norm algebras in characteristic two]\label{def:norm}
        For $Y\in\mathcal C$, let $N^a(Y)$ be the image of the norm
        $\sum_{\sigma\in\mathfrak S_a}\sigma$ on $Y^{\otimes a}$, and write
        $N(Y) \coloneq \bigoplus_a N^a(Y)$. The two norm algebras $N_+$ and $N_-$ of
        \cite{CFG26} coincide. We distinguish the two factors in
        \[
        Q(Y) \coloneq N(Y)\otimes N(sY),\qquad d(sy) \coloneq y
        \]
        by placing $sY$ in homological degree one. Both $Y$ and $sY$ have
        tensor weight one.
    \end{definition}

    We compute internal cohomology by the relative bar construction of Definition~\ref{def:bar}.

    \Needspace{7\baselineskip}
    \begin{theorem}[The enlargement in characteristic two]\label{thm:two-internal}
        For projective $X\in\C$ let $K_X\subset\operatorname{GL}(X)$ be the subgroup with coordinate algebra $N(\mathsf{end}(X)^*)$ in centered coordinates, and put $B\coloneq\operatorname{Dist}(K_X)$. The dg enlargement of Section~\ref{enlarge} is the bounded cocommutative dg Hopf algebra
        \[
        Q_B \coloneq N(s\,\mathsf{end}(X))\rtimes B,\qquad d(sx) \coloneq x,\qquad d(B) \coloneq 0 .
        \]
        It has $H_0(Q_B)=\mathbf 1$. Its internal cohomology
        $\underline H^\bullet(Q_B,\one)$
        is a polynomial algebra on finitely many copies of $\mathbf 1$.
        For each summand $T(h-1+t)$ of $\mathsf{end}(X)$, counted with multiplicity,
        the degrees $d$ of the corresponding variables are given by
        \[
        \sum_d z^d
        =z^{h+1}\prod_{\{i\,:\,t_i=1\}}
        (z^{2^i}+z^{-2^i}),\qquad
        t=\sum_i t_i2^i,\qquad 0\leq t<h.
        \]
        Let $\mathbb G_m$ act on $X$ by weight zero on its even part and
        weight one on its odd part, and on $\mathsf{end}(X)$ by conjugation. This induces
        an action on $Q_B$. Every torus weight $w$ in $\underline H^d(Q_B,\one)$ satisfies
        $w\equiv Nd\pmod{2N}$. Each class $x:\one\to\underline H^d(Q_B,\one)$ has $x^h$ in the image of the
        edge map from ordinary cohomology.
    \end{theorem}

    \Needspace{6\baselineskip}
    \subsection{Projectivity for the symmetric group}\label{app:symmetric-group}
    \begin{notation}[Symmetric group modules]\label{def:symmetric}
        Let $P_i$ be the projective cover of the simple $L_i$, with $L_0=\one$. Put $M_i^a(Y)\coloneq\Hom_\C(P_i,Y^{\otimes a})$, with $\mathfrak S_a$ acting by permuting tensor factors.
    \end{notation}
    \begin{lemma}\label{two:projective}
        For projective $Y$, the modules $M_i^a(Y)$ are projective over $k\mathfrak S_a$ if $a<N$.
        For $a=N$ their restrictions to proper Young subgroups are projective,
        and $M_i^N(Y)$ itself is projective for $i\ne0$.
    \end{lemma}
    \begin{proof}
        We adapt the proof of \cite[Lemma~2.1]{CFG26}. The decomposition
        \[
        \Hom_\C(P_i,Y\otimes Z)\simeq
        \bigoplus_{j,l}\big(\Hom_\C(P_j,Y)\otimes_k\Hom_\C(P_l,Z)\big)^{\oplus[L_j\otimes L_l:L_i]}
        \]
        is natural by decomposing the projective representing the exact functor
        on the Deligne product. Thus in the first degree $a\le N$ of failure of
        projectivity all restrictions to proper Young subgroups are projective.
        By Chouinard's theorem \cite{Ch76}, some elementary abelian $2$-subgroup detects the failure. It must act transitively, hence regularly, so $a=2^r$ and we identify this subgroup with $E_r=C_2^r$. The projective rank variety of $M_i^a(Y)|_{E_r}$ is nonempty and avoids every $\mathbb F_2$-rational hyperplane by projectivity on proper subgroups. By \cite[Lemmas~2.2 and~2.4, Proposition~4.5 and Lemma~4.6]{CF26a}, we may therefore choose a parameter $\lambda$ with
        \[
        \Theta^\lambda\big(M_i^a(Y)|_{E_r}\big)\ne0 .
        \]
        For the associated higher Frobenius functor $\Phi\colon\C\to\C\boxtimes\Ver_{2^r}$ this is the evaluation of $\Phi(Y)$ at $P_i$ in the first factor, up to the scalar twist of \cite[Remark~2.5]{CF26a}. Since $Y$ and $P_i$ are projective, \cite[Proposition~5.2.4, (2)$\Rightarrow$(1), in the preprint]{CF26b} with $P=Y$ and $Q=P_i$ gives exactness of $\Phi$. For $r=1$ this is the usual Frobenius functor with $\Ver_2=\mathrm{Vec}$.

        The exact tensor functor $\Phi$ preserves Frobenius--Perron dimension, so
        \[
        1<\operatorname{FPdim}(\Phi(V))=2\cos(\pi/N)<2.
        \]
        Since every simple has Frobenius--Perron dimension at least one, additivity on composition series forces $\Phi(V)$ to be simple. As $k$ is algebraically closed, $\Phi(V)$ is an external product of two simples.

        The simples of $\Ver_{2^s}$ have labels $0\le j<2^{s-1}$. By \cite[Theorem~4.42 and Corollary~\mbox{4.44(ii)}]{BEO23}, $\operatorname{FPdim}(L_j)$ is the product over the nonzero binary digits of $j$. A digit in position $t$ contributes
        \[
        2\cos(2^t\pi/2^s)\ \ge\ 2\cos(\pi/4)=\sqrt{2},
        \qquad 0\le t\le s-2.
        \]
        Across the two labels of $\Phi(V)$ there is exactly one nonzero digit. Two would give dimension at least $2$, and none would give $1$. The unique factor equals $2\cos(\pi/2^m)$, so strict monotonicity of cosine gives $s-t=m$. Since $s\in\{m,r\}$ and $r\le m$, this forces $s=m$ and $t=0$.

        The first label is even because the first factor comes from $V^{\otimes 2^r}$. Hence the digit occurs in the second label, so $r=m$ and $\Phi(V)\simeq\one\boxtimes V$. As projectives are summands of sums of powers of $V$, we obtain $\Phi(Y)\in\mathrm{Vec}\boxtimes\C$. The nonzero evaluation at $P_i$ forces $i=0$.
    \end{proof}

    \Needspace{6\baselineskip}
    \subsection{The linear subgroup and the differential}
    \begin{proposition}\label{two:construction}
        For projective $X$, the norm equations define a finite subgroup $K_X\subset\operatorname{GL}(X)$ and have degree at least $N$. For $B=\operatorname{Dist}(K_X)$, the formulas of Theorem~\ref{thm:two-internal} define a bounded cocommutative dg Hopf algebra $Q_B$ with $H_0(Q_B)=\one$. Its terms are internally free over $B$ and $\operatorname{gr} Q_B\simeq Q(\mathsf{end}(X))$ for the total tensor degree filtration.
    \end{proposition}
    \begin{proof}
        The coordinate algebra $N(\mathsf{end}(X)^*)$ in Theorem~\ref{thm:two-internal} is finite since on a tilting lift the norm equals the alternating
        norm and vanishes in degrees above the ordinary dimension. The proof of \cite[Proposition~2.2]{CFG26} now applies. Indeed norm equations are
        preserved by addition and by linear changes over any commutative
        algebra object, since scalar extension preserves images and the
        permutations commute with tensor powers of linear maps. Thus the
        centered points are closed under $u+v+uv$ and under inversion of
        $1+u$ by the finite geometric series. Dualizing the augmentation
        filtration gives $\operatorname{gr} B=N(\mathsf{end}(X))$ for the order filtration,
        so its primitives $\mathsf{end}(X)$ generate $B$. Apply Lemma~\ref{two:projective} to the projective object $Y\coloneq \mathsf{end}(X)^*$ and each $P_i$. The norm on $Y^{\otimes a}$ identifies coinvariants with invariants for $a<N$. Thus the defining equations of $K_X$ have degree at least $N$.

        For the adjoint smash product, the proof of \cite[Lemma~3.1]{CFG26}
        works because $N\ge4$. Indeed, $d(sx)\coloneq x$ on
        $\operatorname{Sym}(s\,\mathsf{end}(X))\rtimes B$ respects the cross relations by
        the adjoint action and the commutativity relations by the bracket
        identity. It is a coderivation on generators. To descend to $N(s\,\mathsf{end}(X))$,
        kill the kernel in successive degrees. Its first remaining degree
        $a$ consists of primitives, so $a$ is a power of two by the binomial
        coproduct formula. Since $\mathsf{end}(X)$ is projective, $a\ge N$, hence $a-1$
        is positive and is not a power of two. The differential must vanish
        on this kernel piece, as positive-degree primitives of the tensor product coalgebra lie in the suspended factor. This proves descent.
        The terms are internally free over $B$ by the antipode, $H_0(Q_B)=\one$,
        and the total tensor degree filtration gives $\operatorname{gr} Q_B=Q(\mathsf{end}(X))$
        since the bracket lowers degree.
    \end{proof}

    \Needspace{11\baselineskip}
    \subsection{The homology of the associated graded algebra}
    \begin{lemma}\label{lem:two-koszul}
        For projective $Y$, $H_*(Q(Y))$ is an exterior algebra on trivial
        lines of tensor weight $N$. For $Y=T(h-1+t)$ the generating polynomial
        for their homological degrees is
        \[
        z^h\prod_{\{i\,:\,t_i=1\}}(z^{2^i}+z^{-2^i}).
        \]
    \end{lemma}

    \begin{proof}
        The shuffle and cut maps identify the norm algebra of a direct sum
        with the tensor product of the norm algebras. The same holds for
        $Q(-)$ and its homology. As in \cite[Section~4.1, (5)]{CFG26}, applying
        $\Hom_\C(P_i,-)$ in weight $a<N$ gives the coinvariants of
        $M_i^a(Y)\otimes\bigwedge^\bullet k^a$ with differential given by
        contraction against the sum of the coordinates. Projectivity gives
        acyclicity for $0<a<N$. In weight $N$ put $G=\mathfrak S_N$, $M=M_i^N(Y)$ and $C_j=M\otimes_k\bigwedge^j k^N$. The sign representation is trivial. The exact contraction complex
        \[
        0\longrightarrow M\longrightarrow C_{N-1}\longrightarrow\cdots
        \longrightarrow C_1\longrightarrow M\longrightarrow0
        \]
        has projective interior terms by restriction to the two-block Young subgroups. Splicing copies gives a projective resolution of $M$ of period $N-1$ with $C_1$ in resolution degree zero.

        In the complex computing $\Hom_\C(P_i,Q(Y)_N)$ the interior terms are $(C_j)_G$, while both endpoints are the image of the norm $\nu\colon M_G\to M^G$. By right exactness of coinvariants, the cokernel of $(C_2)_G\to(C_1)_G$ is $M_G$. The induced bottom map is $\nu$ onto its image, so degree-one homology is $\ker\nu=\widehat H^{-1}(G,M)$. At the top, $M_G\to(C_{N-1})_G$ factors through $\operatorname{im}\nu$ by the injective cut map, using the Young subgroup norm to identify coinvariants with invariants. Its image agrees with that of the spliced differential since $(C_1)_G\to M_G$ is surjective. Thus both endpoints have zero homology and for $2\le j<N$ we obtain
        \[
        \Hom_\C(P_i,H_j(Q(Y))_N)
        \simeq\operatorname{Tor}^{kG}_{j-1}(k,M)
        \simeq\widehat H^{-j}(G,M).
        \]
        Only $i=0$ can contribute by Lemma~\ref{two:projective}.

        \step{The Steinberg object}
        For $W$ the ordinary Steinberg lift has dimension $h$ and trivial
        determinant. Hence $N^a(W)=0$ for $a>h$, and the norm in degree $h$
        factors through $\one$ since the ordinary alternating norm factors
        through the top exterior power already in the tilting category.
        To see that its image is nonzero, put
        $f(z)\coloneq\sum_{a=0}^h\operatorname{FPdim}(N^a(W))z^a$.
        Taking Euler characteristics in each tensor weight gives
        \[
        f(z)f(-z)=1+(-1)^h\operatorname{FPdim}(N^h(W))^2z^{2h}
        \]
        by acyclicity in positive weights below $N=2h$. Since the linear coefficient of $f$ is positive, the product is nonconstant. Thus $N^h(W)\simeq\one$.
        The sole positive-weight homology of $Q(W)$ is the single term
        $N^h(W)\otimes N^h(W)$ in homological degree $h$ and weight $N$.

        \step{Tensoring with $V$}
        We next tensor with $V$. Let $A_h$ be the
        permutation module on $h$-element subsets of an $N$-element set,
        and let $J \coloneq \ker(\epsilon)/\operatorname{im}(\eta)$, where $\epsilon$
        is augmentation and $\eta$ sends $1$ to the sum of the basis elements.
        These maps compose to zero since $\binom Nh$ is even. We claim that
        \[
        M_0^N(Y\otimes V)\simeq M_0^N(Y)\otimes_k J
        \quad\text{in the stable category of }k\mathfrak S_N
        \]
        for projective $Y$. In the weight space argument of
        \cite[Lemma 4.3]{CFG26} the ordinary $\mathrm{SL}_2$ weight to use is
        zero. In $(k^2)^{\otimes N}$ the maps given by the divided raising
        operator of order $h$ from weight $-N$ to weight zero and then to
        weight $N$ are $\eta$ and $\epsilon$. The top tilting summand
        $T(N)$ has Weyl character $\chi_N+\chi_{N-2}$ by Donkin's tensor
        product theorem \cite[Proposition~3.1(iii) and Lemma~3.10(ii)]{BEO23}, with dimensions $1,2,1$ at these weights.

        Both outside weight spaces are contained in this summand, so $\eta$ is injective and $\epsilon$ surjective there. Their composite vanishes. Hence the complex is exact on $T(N)$ and its middle homology on the complement is the zero weight space. By Newton's Serre quotient description \cite[Theorem 2]{New26}, the killed simples in highest weights at most $N-2$ are $L(a)\otimes L(1)^{(m-1)}$ for $0\le a\le h-2$. By Steinberg's tensor product theorem \cite[Proposition~3.1(ii)]{BEO23}, their weights have the form $\pm h+u$ with $|u|\le h-2$. Thus zero weight descends to an exact functor represented by a projective. This projective is exactly $P_0$. Indeed for a surviving simple with $0<j<h$ each weight has the form $\sum_{i:j_i=1}\pm2^i$, which is nonzero by dominance of the largest power. The unit has zero weight with multiplicity one.

        Consequently $J\simeq M_0^N(V)$ equivariantly. To check equivariance choose a tilting decomposition $T(N)\oplus Z'$. Both constructions kill $T(N)$, so each permutation acts through its $Z'\to Z'$ matrix entry, for which the identification is natural. In the decomposition of $\Hom(P_0,Y^{\otimes N}\otimes V^{\otimes N})$, all terms with $j\ne0$ from $Y^{\otimes N}$ are projective as symmetric group modules. For $j=0$ the multiplicity is $[L_l:L_0]$, so only $l=0$ remains. This proves the asserted stable isomorphism.

        Tensoring $0\to\ker\epsilon\to A_h\to k\to0$ with $U \coloneq M_0^N(Y)$
        makes the middle term projective by the Young subgroup assertion.
        Thus $U\otimes\ker\epsilon$ is stably $\Omega U$. The sequence for
        $J$ gives the exact segment
        \[
        \widehat H^i(U)\longrightarrow\widehat H^{i-1}(U)
        \longrightarrow\widehat H^i(U\otimes J)
        \longrightarrow\widehat H^{i+1}(U)\longrightarrow\widehat H^i(U),
        \]
        with the group $\mathfrak S_N$ suppressed. For $W$ the only
        nonzero degree in a period $N-1$ is $-h$, with dimension one.
        After $r\le h-2$ steps the possible shifts of $-h$ have the same
        parity within the interval $[-h-r,-h+r]$, and the distance across
        the period is at least $N-1-2r\ge3$. Hence the outer arrows vanish
        at every step needed to obtain
        \[
        \sum_{j=1}^{N-1}
        [H_j(Q(W\otimes V^{\otimes r}))_N:\mathbf 1]z^j
        = z^h(z+z^{-1})^r,\qquad 0\le r\le h-1.
        \]
        \step{Indecomposable summands}
        In characteristic two, a multiplicity calculation alone does not
        split extensions of the unit. We separate the indecomposable
        summands first. Donkin's tensor product theorem \cite[Proposition~3.1(iii)]{BEO23}, using $T(2)$
        of character $(z+z^{-1})^2$, gives the ordinary tilting characters
        \[
        \operatorname{ch}T(h-1+t)
        =\operatorname{ch}W
        \prod_{\{i\,:\,t_i=1\}}(z^{2^i}+z^{-2^i}).
        \]
        All tilting summands of $W\otimes V^{\otimes r}$ have highest
        weight between $h-1$ and $h-1+r$, with the largest occurring once.
        Indeed tensoring $W$ by a tilting module preserves the tilting
        ideal generated by $W$. Comparing the two formulas by triangular
        subtraction gives exactly the polynomial in the lemma, since weight
        $N$ positive homology is additive on direct sums of projectives.
        That additivity follows from vanishing in smaller positive weights.
        All coefficients of the product are zero or one by uniqueness of
        binary expansion. Thus each nonzero homogeneous piece in weight $N$
        of an indecomposable projective is a single copy of $\mathbf 1$.

        \step{The exterior algebra}
        Fix such a projective $Y=T(h-1+t)$ and let $b$ be the number of
        nonzero digits of $t$. Put $c \coloneq 2^b$. There are $c$ lines in weight $N$, and
        the ordinary tilting lift has dimension $ch$. Its norm in degrees
        above $ch$ vanishes, since in characteristic two the norm is also the
        alternating norm. Thus $Q(Y)$ vanishes in tensor weights above $cN$.
        The $c$ lines are primitive in the homology Hopf algebra $H$ by
        the lower weight vanishing. Choose generators $u_1,\ldots,u_c$.
        Their product $\omega$ is nonzero, since the component of its
        iterated coproduct of weights $(N,\ldots,N)$ is the sum of the
        distinct ordered tensors of these generators. Each $u_i^2$ is
        primitive by commutativity in characteristic two. If it were nonzero,
        the component of the iterated coproduct of $\omega u_i^2$ in
        weights $(N,\ldots,N,2N)$ would be the preceding nonzero sum tensored
        with $u_i^2$, contradicting the upper weight bound. This proves that
        all squares vanish. The same ordered tensor argument shows linear
        independence of all square-free products.

        Finally, let $\pi\colon H\to H/(H_N)$ be the Hopf quotient by
        the ideal generated in weight $N$. The coaction $(1\otimes\pi)\Delta$
        sends $\omega$ to $\omega\otimes 1$. Applying it to $\omega y=0$
        for positive weight $y$ gives $\omega\otimes\pi(y)=0$, since
        $\omega$ kills all positive weights. Tensoring the inclusion of
        the $\omega$-line with $\pi$ is therefore zero on every positive
        weight, so the quotient is concentrated in weight zero. This proves
        generation and finishes the proof by the direct sum formula.
    \end{proof}

    \Needspace{6\baselineskip}
    \subsection{Lifting powers to ordinary cohomology}
    \Needspace{7\baselineskip}
    \begin{lemma}\label{lem:two-powers}
        Let $D$ be a bounded connective cocommutative differential graded
        Hopf algebra in $\mathcal C$ and let
        $x\colon\mathbf 1\to\underline H^d(D,\one)$.
        For $d\ge0$, the element $x^h$ is in the image of
        \[
        \operatorname{Ext}_D^{hd}(\mathbf 1,\mathbf 1)\longrightarrow
        \operatorname{Hom}_{\mathcal C}\bigl(\mathbf 1,
        \underline H^{hd}(D,\one)\bigr).
        \]
    \end{lemma}

    \begin{proof}
        We first supply the splitting needed in the proof of
        \cite[Lemma~6.1]{CFG26}. Let $W^*$ be the right dual of $W$,
        $P\coloneq W\otimes W^*$ and $\epsilon\colon P\to\one$ evaluation.
        Put $Z\coloneq W^{\otimes h}$ and factor the norm as
        $Z\xrightarrow{p} U\xrightarrow{i} Z$ through its image
        $U\coloneq N^h(W)\simeq\one$ by the proof of Lemma~\ref{lem:two-koszul}.

        Identify $P^{\otimes h}=Z\otimes Z^*$ by the symmetry. Since $h<N$
        and $P$ is projective, the norm induces an isomorphism
        \[
        \nu\colon \operatorname{Sym}^h P
        \xrightarrow{\ \sim\ } (Z\otimes Z^*)^{\mathfrak S_h}.
        \]
        The map $i\otimes p^*\colon U\otimes U^*\to Z\otimes Z^*$ lands
        in the invariants. We claim that
        \[
        (\operatorname{Sym}^h\epsilon)\nu^{-1}(i\otimes p^*)
        =\operatorname{ev}_U .
        \]
        Precompose with the epimorphism $p\otimes i^*$. If $n_Z \coloneq ip$ is
        the norm, the diagonal norm on $Z\otimes Z^*$ composed with
        $1\otimes n_Z^*$ is $n_Z\otimes n_Z^*$. The left hand side after
        precomposition therefore becomes
        $\operatorname{ev}_Z(1\otimes n_Z^*)=\operatorname{ev}_U(p\otimes i^*)$.
        This proves the claim. Since $U$ is invertible, evaluation is an
        isomorphism and we have a section $\sigma$ of
        $\operatorname{Sym}^h\epsilon$.

        Give $P$ the trivial $D$-action. By \eqref{eq:bar-projective}, $x\epsilon$ corresponds to $f\colon P\to\Sigma^d\one$. Represent it by $P\xleftarrow{a}B\otimes P\xrightarrow{b}\Sigma^d\one$ using the relative bar resolution $B\to\one$. We claim that $\operatorname{Sym}^h a$ is a quasi-isomorphism.

        Indeed, $B\otimes P$ is bounded above with projective terms. Each degree of $(B\otimes P)^{\otimes h}$ is an $\mathfrak S_h$-equivariant summand of the $h$-fold tensor power of a finite sum of those terms, since the signs vanish. By Section~\ref{app:symmetric-group}, applying $\Hom_\C(P_i,-)$ to the cone of $a^{\otimes h}$ gives a bounded above acyclic complex of projective $k\mathfrak S_h$-modules. It is contractible, so its ordinary coinvariants are acyclic. The projective tests commute with coinvariants and detect acyclicity, proving the claim.

        By cocommutativity the following maps are $D$-linear, and the target has trivial permutation action in characteristic two.
        \[
        \one\xrightarrow{\sigma}\operatorname{Sym}^h P
        \xleftarrow[\sim]{\operatorname{Sym}^h a}\operatorname{Sym}^h(B\otimes P)
        \xrightarrow{\operatorname{Sym}^h b}\Sigma^{hd}\one .
        \]
        \Needspace{7\baselineskip}
        Write $g\colon\operatorname{Sym}^h P\to\Sigma^{hd}\one$ for the roof before precomposing with $\sigma$, and $q\colon P^{\otimes h}\twoheadrightarrow\operatorname{Sym}^h P$ for the quotient. Naturality of the quotient maps gives $gq=f^{\otimes h}$. Applying the edge of Definition~\ref{def:edge} with these two sources gives
        \[
        e_{\operatorname{Sym}^h P}^{hd}(g)\,q
        =e_{P^{\otimes h}}^{hd}(f^{\otimes h})
        =x^h\epsilon^{\otimes h}
        =x^h(\operatorname{Sym}^h\epsilon)\,q .
        \]
        Cancelling the epimorphism $q$ in $\C$ and precomposing with $\sigma$ gives $e_{\one}^{hd}(g\sigma)=x^h$.
    \end{proof}

    \Needspace{6\baselineskip}
    \subsection{Weights and the cohomology of the enlargement}
    \begin{proposition}\label{two:weights}
        For $Q_B$ and the torus action of Theorem~\ref{thm:two-internal}, the internal cohomology is polynomial on copies of $\one$ in the degrees specified there. Every weight in degree $d$ is congruent to $Nd$ modulo $2N$.
    \end{proposition}
    \begin{proof}
        By Lemma~\ref{lem:two-koszul}, taking chain homology first in the relative bar complex of $Q(\mathsf{end}(X))$ gives the bar calculation of an exterior algebra on trivial
        lines. Its cohomology is polynomial on the dual lines, with
        homological degree $j$ giving cohomological degree $j+1$. This
        follows from the one-generator bar calculation and the Künneth
        formula. In weight $aN$ everything is in bar length $a$, so higher
        differentials and multiplicative extensions in this calculation
        are excluded.

        Consider the multiplicative spectral sequence for the total tensor
        degree filtration of $Q_B$. Its first page is the internal cohomology
        just computed. The filtration is finite in each cohomological degree
        because each bar letter increases that degree by at least one and
        $Q_B$ is bounded with a finite filtration. The conjugation action in
        the statement preserves this filtration. A summand of $\mathsf{end}(X)$ of torus
        weight $e\in\{0,1,-1\}$ has parity $e\bmod 2$. If it is $T(h-1+t)$,
        then $e\equiv t+1\pmod 2$. Its contribution to the Koszul homology
        in tensor weight $N$ has torus weight $Ne$ and homological degrees
        $j\equiv t\pmod2$. Consequently its dual bar variables have
        torus weight $-Ne$ and degree $j+1\equiv e\pmod2$. Every monomial
        of total degree $d$ therefore has torus weight congruent to $Nd$
        modulo $2N$. Every differential preserves torus weight and increases
        $d$ by one. All differentials vanish. This argument also covers
        $X$ with both even and odd summands.

        Each $\underline H^d(Q_B,\one)$ has a finite filtration by copies of the unit.
        The full subcategory of objects with these composition factors is
        a tensor subcategory. By \cite[Corollary 4.61]{BEO23}, it is
        $\operatorname{Ver}_4^+$. Indeed this subcategory contains
        $\operatorname{Ver}_4^+$ and every larger category on their list
        has a nontrivial simple. In the model of \cite[Definition 3.2]{CKP26}, its objects are
        modules over $k[\partial]/(\partial^2)$ and the symmetry is
        \[
        v\otimes w\longmapsto w\otimes v+\partial w\otimes\partial v .
        \]
        The underlying filtered algebra of $\underline H^\bullet(Q_B,\one)$ has polynomial associated
        graded algebra and hence has no nonzero homogeneous square-zero
        element. Braided commutativity from Section~\ref{sec:relative}, applied to
        $v\otimes v$, gives $(\partial v)^2=0$. Thus $\partial$ acts by
        zero on $\underline H^\bullet(Q_B,\one)$. In particular the filtration splits as objects and we
        can choose torus-homogeneous lifts of the polynomial generators.
        These lifts commute and yield the claimed polynomial algebra,
        as their symbols freely generate the associated graded algebra.
    \end{proof}

    \begin{proof}[Proof of Theorem~\ref{thm:two-internal}]
        Proposition~\ref{two:construction} constructs $K_X$ and $Q_B$. Proposition~\ref{two:weights} gives the polynomial algebra, degrees and weights. Lemma~\ref{lem:two-powers} applies to $Q_B$ and gives the assertion about the edge homomorphism.
    \end{proof}

    \Needspace{10\baselineskip}
    \subsection{Etingof--Ostrik finite generation}\label{app:two-eo}

    \begin{theorem}[Finite generation in characteristic two]\label{thm:two-eo}
        Let $\A$ be a symmetric finite tensor category over any field $k$ of characteristic two. Then $H_\A$ is a finitely generated $k$-algebra and $\Ext^\bullet_\A(\one,M)$ is finite over $H_\A$ for every $M\in\A$.
    \end{theorem}
    \begin{proof}
        By descent of \textup{(EO)} in Section~\ref{nc:scalars}, we may assume that $k$ is algebraically closed. Choose a symmetric tensor functor $\omega\colon\A\to\Ver_{2^n}$ by \cite[Theorem~B]{CF26a}. Proposition~\ref{prop:reconstruction} gives, for $m\ge\max(n,2)$ sufficiently large,
        \[
        \B\coloneq\A\boxtimes\C_m\simeq\Rep_{\C_m}(H\rtimes\Pi),
        \qquad I_H^{2^m}=0,
        \]
        where $\C_m=\Ver_{2^m}$, $H$ is infinitesimal and $\Pi$ is a finite constant group.

        We treat all components at once by the permutation action of Section~\ref{sec:wreath}. For a projective generator $P$ of $\C_m$, let $X=\operatorname{Dist}(H)\otimes P$ and $B=\operatorname{Dist}(K_X)$. The embedding \eqref{eq:permutation-embedding} and Theorem~\ref{thm:two-internal} give inclusions
        \[
        \operatorname{Dist}(H\rtimes\Pi)
        \ \longrightarrow\ B^{\otimes\Pi}\rtimes k\Pi
        \ \longrightarrow\ W_\Pi\coloneq Q_B^{\otimes\Pi}\rtimes k\Pi .
        \]
        For each polynomial generator $x$ of internal cohomology, Theorem~\ref{thm:two-internal} lifts $x^{2^{m-1}}$ to an ordinary class of even degree. Thus Lemma~\ref{enlarge:fg} applies to $Q_B^{\otimes\Pi}$, and Lemma~\ref{wreath:fg} gives finite generation of $R_{W_\Pi}$ and finiteness of graded Hom over it in $\dfd(W_\Pi)$.

        Restriction along the composite has a right adjoint
        $U\colon\Db(\B)\to\dfd(W_\Pi)$ given by successive coinduction. Indeed the first coinduction is exact on finite objects by the proof of Lemma~\ref{subgroup}. The second preserves bounded finite cohomology by Lemma~\ref{enlarge:coind}, since the dg algebra is bounded and internally free in each degree over the middle algebra. For $Y\in\B$ adjunction gives
        \[
        \Ext^\bullet_\B(\one,Y)
        \simeq \Hom^\bullet_{\dfd(W_\Pi)}(\one,UY).
        \]
        Naturality in the source makes this isomorphism $R_{W_\Pi}$-linear via restriction. Thus each $\Ext^\bullet_\B(\one,Y)$ is finite over the image of $R_{W_\Pi}$ in $H_\B$, hence over $H_\B$. Taking $Y=\one$ also gives finite generation of $H_\B$ as a $k$-algebra.

        Finally, \cite[Lemma~5.3]{NP22} passes \textup{(EO)} to each factor of the Deligne product. Indeed, K\"unneth identifies $H_\B$ with $H_\A\otimes_k H_{\C_m}$ and
        \[
        \Ext^\bullet_\B(\one,M\boxtimes\one)
        \simeq \Ext^\bullet_\A(\one,M)\otimes_k H_{\C_m}
        \]
        as modules over this ring. Base change along $H_{\C_m}\to k$ gives both assertions for $\A$.
    \end{proof}

    \Needspace{24\baselineskip}
    \section{Central generation over arbitrary fields}\label{app:stablecenter}

    Theorem~\ref{main:braided}\textup{(i)} gives strongly central generators over perfect fields. We compare strong central generation (Definition~\ref{def:central}) with central generation in the sense of De Deyn--Miller.

    \begin{definition}[Central generation]\label{def:central-generation}
        An object $X$ of $\A$ or $\underline\A$ is \emph{central} if $X\otimes M\simeq M\otimes X$ for every object $M$ of the same category \cite[Definition~6.1]{DDM26}. The isomorphisms may be chosen separately for each $M$. An ideal of $\underline\A$ is \emph{centrally generated} if it is generated by central objects.
    \end{definition}

    \Needspace{10\baselineskip}
    \begin{mainthm}[Central generation over arbitrary fields]\label{main:central}
        Let $\A$ be a finite tensor category over any field $k$. Every thick two-sided ideal of $\underline\A$ is centrally generated. More precisely, one can choose generators admitting half-braidings in $\underline\A$.

        A field $k$ is perfect if and only if every thick two-sided ideal of $\underline\A$ is strongly centrally generated for every finite tensor category $\A$ over $k$. For each imperfect field of characteristic $p$ there is a finite group scheme $G$ of order $p^3$ over that field for which $\underline{\operatorname{Coh}(G)}$ with convolution has a principal ideal that is not strongly centrally generated.
    \end{mainthm}

    \Needspace{16\baselineskip}
    \subsection{The obstruction over imperfect fields}\label{app:imperfect}
    \begin{theorem}[A counterexample over every imperfect field]\label{thm:imperfect}
        Let $k$ be imperfect of characteristic $p$ and choose $a\in k\setminus k^p$. The algebra
        \[
        H \coloneq k[t,x,y]/(t^p-t,\ x^p-at,\ y^p)
        \]
        with $t,y$ primitive and $\Delta x\coloneq x\otimes 1+1\otimes x+t\otimes y$ is the coordinate Hopf algebra of a finite group scheme $G$ of order $p^3$. In $\underline{\operatorname{Coh}(G)}$ with convolution, the principal ideal $\ii{H/(t,x)}$ is not strongly centrally generated.
    \end{theorem}
    \begin{proof}
        Set $\epsilon(x)\coloneq 0$ and $S(x)\coloneq -x+ty$. The coproduct respects the relations since $\Delta(x)^p=a\Delta(t)$ and $t,y$ are primitive. Primitivity also gives coassociativity on $x$, and the counit and antipode identities hold on generators. The monomials $t^i x^j y^\ell$ with $0\le i,j,\ell<p$ form a basis, so $G\coloneq\operatorname{Spec} H$ has order $p^3$. We identify $\A\coloneq\operatorname{Coh}(G)$ with the tensor category of finite $H$-modules.

        Write $M_i$ for the $i$-eigenspace of $t$ on $M$, so $M=\bigoplus_{i\in\mathbb F_p}M_i$. Tensor products add degrees and the block algebras are
        \[
        H_0 \coloneq k[x,y]/(x^p,y^p),\qquad
        H_i \coloneq K_i[y]/(y^p),\quad K_i \coloneq k[x]/(x^p-ia)\quad(i\ne0).
        \]
        Each $K_i$ is a field since $ia\notin k^p$. For $\ell=x,y,x+y$, say that $M_0$ is \emph{free on $\ell$} if it is free over $k[\ell]\simeq k[z]/(z^p)$.

        Let $\mathcal I$ consist of modules whose $M_i$ are projective for $i\ne0$ and whose $M_0$ is free on $y$ and $x+y$. Let $\mathcal J\subseteq\mathcal I$ impose freeness on $x$ as well. These conditions define thick subcategories of $\underline\A$. Indeed they are intersections of kernels of stable projections and restrictions, since $H_0$ is free over each of the three subalgebras.

        Both are two-sided ideals. Since tensoring preserves projectives on either side, we may discard the projective summands. For products of degree-zero modules each test operator acts primitively, so freeness of either factor on that operator implies freeness of the product by the tensor ideal property of projectives over $k[z]/(z^p)$ with $z$ primitive. For a product $N$ in either order of $M_0$ with a module of degree $i\ne0$, the same argument gives freeness over $k[y]/(y^p)$. This implies projectivity over $H_i$ since the criterion
        \[
        p\dim\ker(y|_N)=\dim N
        \]
        for freeness on a nilpotent operator with $y^p=0$ is unchanged on passing between $k$ and $K_i$.

        \smallskip
        \Needspace{8\baselineskip}
        \emph{The obstruction to strong centrality.} Every strongly central object in $\mathcal I$ belongs to $\mathcal J$. Choose an actual representative $M$ with a half-braiding. Let $r\in K_1$ be the class of $x$. Use the degree-one module $V \coloneq K_1$ on which $y$ acts by zero and $x$ by $r$. The degree-one part of the half-braiding is an isomorphism
        \[
        M_0\otimes_k V\xrightarrow{\ \sim\ } V\otimes_k M_0 .
        \]
        It is $K_1$-linear by naturality for multiplication by each element of $K_1$ on $V$. On the two sides the coproduct of $x$ gives respectively
        \[
        x_{M_0}+r\,\id
        \qquad\text{and}\qquad
        x_{M_0}+y_{M_0}+r\,\id
        \]
        on $K_1\otimes_k M_0$. Cancelling the scalar shows that $x_{M_0}$ and $x_{M_0}+y_{M_0}$ are similar over $K_1$. Their kernel dimensions over $k$ agree. Freeness on $x+y$ therefore forces freeness on $x$. The use of an actual lift is legitimate because the defining conditions of both ideals are stable invariants.

        Finally, $X\coloneq H/(t,x)\simeq k[y]/(y^p)$ lies in degree zero. Both $y$ and $x+y$ act freely, whereas $x$ acts by zero. Thus $X\in\mathcal I\setminus\mathcal J$. Every strongly central object of $\ii X$ belongs to $\mathcal J$, so these objects cannot generate $\ii X$.
    \end{proof}

    Under our standing convention $\End(\one)=k$, Theorems~\ref{thm:central} and~\ref{thm:imperfect} answer \cite[Question~4.2]{NP23} affirmatively over perfect fields and negatively in general. Theorem~\ref{thm:central} also answers \cite[Question~10.13]{NP23} affirmatively under the perfect-field convention of their Section~10.5.

    The construction in Theorem~\ref{thm:imperfect} is related to \cite[Example~10.12]{NP23}. Over $K_1$ let $r$ be the class of $x$ and put $u \coloneq x-rt$. Then $u^p=0$ and $\Delta u=u\otimes1+1\otimes u+t\otimes y$. Thus $G_{K_1}$ is the semidirect product of $\alpha_p^2$ by the constant group $\mathbb Z/p$ acting by a shear. Over $k$ the nonzero blocks instead involve the purely inseparable fields $K_i$.

    \Needspace{9\baselineskip}
    \step{Centrality in the example}
    The obstruction above depends on naturality. Centrality in the sense of Definition~\ref{def:central-generation} requires only objectwise isomorphisms.

    \begin{proposition}\label{prop:objectwise}
        Every object of $\A=\operatorname{Coh}(G)$ in Theorem~\ref{thm:imperfect} is central. Moreover $H/(t,x)$ admits a half-braiding in $\underline\A$.
    \end{proposition}
    \begin{proof}
        Take $M,N$ of degrees $i,j\in\mathbb F_p$. If both degrees are zero use the flip. Otherwise interchange the factors if necessary so that $i\ne0$. By Jordan decomposition of $y$ over $K_i$ we may take
        \[
        M\coloneq K_i[u]/(u^r),\qquad x_M=z,\quad y_M=u,\qquad 1\le r\le p,
        \]
        where $z$ is the class of $x$ in $K_i$. Use the flip to write both actions on $M\otimes_k N$. The actions of $t,y$ agree, while $x$ acts respectively by
        \[
        z+x_N+i y_N\qquad\text{and}\qquad z+x_N+j u .
        \]
        With $c\coloneq j u-i y_N$ the substitution
        \[
        z^b u^d\otimes n\longmapsto (z+c)^b(u^d\otimes n)
        \]
        is well defined since $c^p=0$ and $(z+c)^p=ia$. Its inverse uses $-c$. It commutes with $u,x_N,y_N$ and intertwines the two actions of $x$. For $M=K_1$ and $N=H/(t,x)$ this substitution sends $z$ to $z-y_N$. It fails to commute with multiplication by $z$, precisely the naturality used in Theorem~\ref{thm:imperfect}.

        For $X\coloneq H/(t,x)$ use the flip on degree zero and the unique stable isomorphism on every other block. Both products with $X$ on those blocks are projective by freeness on $y$. Naturality follows blockwise. In the hexagon, if either input has nonzero degree both ends vanish stably by associativity, even when the degrees sum to zero. Otherwise the hexagon is that of the flip.
    \end{proof}

    Thus every one-sided ideal of this stable category is two-sided, and $\ii M\cap\ii N=\ii{M\otimes N}$ by \cite[Lemma~5.5 and Example~5.8(a)]{DDM26}. In particular, $\ii{H/(t,x)}$ is centrally generated. Theorem~\ref{thm:imperfect} shows that it is not strongly centrally generated.

    \Needspace{6\baselineskip}
    \step{\hypertarget{center-base-change}{The categorical center after scalar extension}}
    For $i\ne0$ restriction to $k[y]/(y^p)$ is injective on the self-Ext of the simple $K_i$. Indeed the periodic resolution over $k[y]/(y^p)$ extends to $K_i$, and restriction on cochains is the faithful multiplication representation $K_i\to\End_k(K_i)$ in every degree, with zero differentials. The two tensor actions agree after restriction since $y$ is primitive. They agree on the unit as well, so $R_\A=H_\A^{\rm ev}$. Over $\bar k$ the degree-one simple induces the shear by conjugation. The periodicity class from the $x$ coordinate restricts to zero on the $y$ axis, whereas its transform restricts to a periodicity class. Consequently $R_{\A_{\bar k}}\subsetneq\bar k\otimes_k R_\A$.

    \Needspace{9\baselineskip}
    \subsection{Generators with stable half-braidings}\label{app:generator}
    \begin{theorem}[Generators with stable half-braidings]\label{thm:stablecenter}
        Let $\A$ be a finite tensor category over any field. Every thick two-sided ideal of $\underline\A$ is centrally generated. More precisely, for each $X\in\underline\A$ there is an object $Z_X$ admitting a half-braiding in $\underline\A$ with $\ii{Z_X}=\ii X$.
    \end{theorem}

    Over an imperfect field a simple of $\A\boxtimes\A$ need not be a summand of an external product. Our proof of Theorem~\ref{thm:stablecenter} draws on proxy smallness of the diagonal \cite[Theorem~A]{BILP22}. For a purely inseparable extension $K\coloneq k(b^{1/p})$ of degree $p$, put $w\coloneq 1\otimes b^{1/p}-b^{1/p}\otimes1$. Over $K\otimes_k K\simeq K[w]/(w^p)$ the diagonal module $K$ has infinite projective dimension, yet it thickly generates the perfect complex
    \[
    \big[\,K\otimes_k K\xrightarrow{\ w\ }K\otimes_k K\,\big].
    \]
    Replacing $w^p=0$ by $w^p=t$ gives the regular ring $K[[t]][w]/(w^p-t)\simeq K[[w]]$. Reducing the free resolution of $K$ modulo $t$ gives exactly this complex.

    For stable generation we need only one sufficiently high syzygy. We take it before reducing the parameters so that the relevant short exact sequences split over the parameter ring.

    \Needspace{4\baselineskip}
    \begin{notation}[The Deligne product]\label{def:deligne}
        Let $\mathcal E$ denote the underlying abelian category of $\A^{\rm rev}\boxtimes\A$ from Notation~\ref{def:action}. Present $\A$ by a finite-dimensional algebra $\Lambda$. Then $\mathcal E=\A\boxtimes\A$ consists of finite left modules over $\Gamma\coloneq\Lambda\otimes_k\Lambda$.
    \end{notation}

    By Section~\ref{nc:scalars}, $\A^{\rm rev}\boxtimes\A$ is a finite tensor category. Thus $\mathcal E$ is Frobenius.

    \Needspace{9\baselineskip}
    \begin{lemma}\label{lem:external}
        There is an additive functor $\Phi\colon\mathcal E\to\underline{\mathcal E}$ taking short exact sequences to triangles, with natural maps $\epsilon_B\colon\Phi(B)\to B$ in $\underline{\mathcal E}$, such that
        \begin{enumerate}\setlength{\itemsep}{1pt}\setlength{\parsep}{0pt}\setlength{\topsep}{3pt}
            \item $\Phi(B)\in\thick\{U\boxtimes V\mid U,V\in\A\}$ for every $B\in\mathcal E$,
            \item $\epsilon_{U\boxtimes V}$ is split epic for every $U,V\in\A$, and
            \item $\Phi$ commutes with $T\boxtimes\id$ and $\id\boxtimes T$ for every exact $k$-linear endofunctor $T$ of $\A$ preserving projectives. These isomorphisms are natural in $T$ and respect composition, units and interchange of the two factors.
        \end{enumerate}
    \end{lemma}
    \begin{proof}
        For $S\coloneq\Lambda/\operatorname{rad}\Lambda$, every simple $\Gamma$-module factors through $S\otimes_k S$ by nilpotence of the kernel. If $k$ is perfect, this quotient is semisimple and we take the stable quotient. Assume now $\operatorname{char}k=p>0$.

        \step{Separating the scalar actions}
        Choose a finite extension containing the centers of all simple factors of $S$ and splitting those factors. We may enlarge it to a field $K$ finite separable over $k'\coloneq k(b_1^{1/q},\ldots,b_n^{1/q})$, where $q$ is a power of $p$ and the $b_i$ belong to a $p$-basis of $k$. Indeed, choose $q$ so the $q$-th powers of the field generators are separable over $k$. Taking $q$-th roots of the coefficients of their minimal polynomials requires only finitely many $p$-basis elements and gives separable polynomials for the generators over $k'$.

        Let $R\coloneq k[[t_1,\ldots,t_n]]$ with constant inclusion $\lambda\colon k\to R$. Cohen's coefficient field theorem \cite[Theorem~2.2]{KS18} gives a section $\rho\colon k\to R$ of the residue map sending $b_i$ to $b_i+t_i$ and fixing the remaining $p$-basis elements. The finite free $R$-algebras
        \[
        \widetilde\Gamma\coloneq\Lambda\otimes_{k,\lambda}R\otimes_{\rho,k}\Lambda,\qquad
        \widetilde S\coloneq S\otimes_{k,\lambda}R\otimes_{\rho,k} S
        \]
        reduce to $\Gamma$ and $S\otimes_k S$, respectively.

        \step{Resolutions over the deformed quotient}
        For each pair of simple factors of $S$, extending both centers to $K$ gives a matrix algebra over $K\otimes_{k,\lambda}R\otimes_{\rho,k}K$. This ring is finite \'etale over
        \[
        k'\otimes_{k,\lambda}R\otimes_{\rho,k}k'
        \simeq k'[[t_1,\ldots,t_n]][w_1,\ldots,w_n]/(w_i^q-t_i)_{i=1}^n
        \simeq k'[[w_1,\ldots,w_n]] .
        \]
        Indeed, for $w_i$ the right root of $b_i$ minus the left root, we have $w_i^q=t_i$ and $[k':k]=q^n$ accounts for all relations. The extended algebra has finite global dimension by regularity and Morita equivalence. Extension of the centers is finite free and splits as a bimodule map by choosing bases containing $1$. Thus each simple $\Gamma$-module has finite projective dimension over $\widetilde S$ by restriction and passage to summands.

        \step{Reduction after taking syzygies}
        For a finitely generated $\widetilde\Gamma$-module $M$ write $\bar M\coloneq M/(t_1,\ldots,t_n)M$. View $\Gamma$-modules as $\widetilde\Gamma$-modules via the quotient. On all finitely generated $\widetilde\Gamma$-modules put
        \[
        \Phi(M)\coloneq\Sigma^n\overline{\Omega^n_{\widetilde\Gamma} M}
        \quad\text{in }\underline{\mathcal E}.
        \]
        Here $\Omega$ denotes syzygy and $\Sigma$ stable suspension. Reduction preserves projectives, so comparison of projective presentations makes $\Phi$ well defined on maps modulo projectives. The $n$th syzygy is $R$-free since $\widetilde\Gamma$ is $R$-free and $R$ is regular local of dimension $n$. Thus the short exact sequence of $n$th syzygies from the horseshoe lemma splits over $R$ and stays exact on reduction. This gives the required triangles.

        Reducing a projective presentation $0\to\Omega_{\widetilde\Gamma} M\to F\to M\to0$ gives a natural stable map
        \[
        \overline{\Omega_{\widetilde\Gamma} M}\longrightarrow
        \ker(\bar F\to\bar M)\simeq\Omega_\Gamma\bar M .
        \]
        It is invertible if $M$ is $R$-free, since then the presentation splits over $R$. Iterating and suspending gives $\epsilon_M\colon\Phi(M)\to\bar M$, an isomorphism for $R$-free $M$.

        Since $\widetilde S$ is $R$-free, $\Phi(\widetilde S)\simeq S\boxtimes S$. Applying $\Phi$ to the finite $\widetilde S$-projective resolutions above gives (1) for simples and hence for all $B\in\mathcal E$. For (2) apply $\Phi$ to the quotient $U\otimes_{k,\lambda}R\otimes_{\rho,k}V\to U\boxtimes V$. Its source is $R$-free and its reduction is the identity, so naturality of $\epsilon$ gives a section.

        \step{Compatibility with the two actions}
        For $T,T'$ as in (3), write $F=T\boxtimes T'$. By Eilenberg--Watts it lifts to the functor $\widetilde F$ given by tensoring with the bimodule $T(\Lambda)\otimes_{k,\lambda}R\otimes_{\rho,k}T'(\Lambda)$. This bimodule is projective on the right by exactness and on the left by preservation of projectives. The lift commutes with reduction and restricts to $F$ on modules killed by the $t_i$.

        Choose projective resolutions $P_\bullet(M)$ over $\widetilde\Gamma$. Compare $\widetilde F P_\bullet(M)$ with $P_\bullet(\widetilde F M)$ by a chain map lifting the identity. Two comparisons are homotopic, so on the $n$th syzygy their difference factors through the projective term $P_n(\widetilde F M)$. Restrict to syzygies before reducing. After reduction the difference still factors through a projective, so the reverse comparison gives the inverse stable map. Thus we obtain a canonical isomorphism in $\underline{\mathcal E}$
        \[
        F\bigl(\overline{\Omega^n_{\widetilde\Gamma}M}\bigr)
        \ \simeq\ \overline{\Omega^n_{\widetilde\Gamma}(\widetilde F M)} .
        \]
        For a morphism of modules or a natural transformation in either factor, both paths in the naturality square lift the same map and hence agree stably. The same argument applies to units, composition and interchange, using the canonical identifications of the lifted bimodule tensor products. Since $\mathcal E$ is Frobenius, $F$ preserves injectives as well. Comparison of injective coresolutions in $\mathcal E$ gives $F\Sigma^n\simeq\Sigma^n F$ with the same compatibilities. Restricting to $\Gamma$-modules gives $F\Phi\simeq\Phi F$ as asserted.
    \end{proof}

    \Needspace{7\baselineskip}
    \subsection{Construction of the generator}
    \begin{notation}[The action functors]\label{def:action-functors}
        For $Y\in\A$, write $m_Y$ for the functor induced by the right action in Notation~\ref{def:action},
        \[
        m_Y\colon\mathcal E\longrightarrow\A,\qquad
        m_Y(U\boxtimes V)\coloneq U\otimes Y\otimes V.
        \]
        Put $m\coloneq m_{\one}$.
    \end{notation}

    \begin{proof}[Proof of Theorem~\ref{thm:stablecenter}]
        The functors $m_Y$ are exact by the argument of Theorem~\ref{thm:central}, which uses only rigidity. Each $m_Y$ preserves projectives since $\Lambda\boxtimes\Lambda$ is a projective generator and $\Lambda\otimes Y\otimes\Lambda$ is projective. Thus $m_Y$ induces a triangle functor on stable categories. For fixed $W\in\mathcal E$, $Y\mapsto m_Y(W)$ also preserves projectives since its right adjoint is an exact action by a dual object.

        Let $\A$ act on $\mathcal E$ on the left of the first factor and the right of the second. Each $m_Y$ is then an $\A$-bimodule functor. So is the right adjoint $m^!$ of $m$ by \cite[Corollaries~1.9 and~2.13]{DSPS19}. Put $B\coloneq m^!(\one)$. The map $s\colon\one\boxtimes\one\to B$ adjoint to $\id_\one$ and the counit $e\colon m(B)\to\one$ satisfy $e\,m(s)=\id_\one$.

        For $X\in\A$ put $Y\coloneq X\otimes X^*$ and $Z\coloneq m_Y(\Phi(B))$ in $\underline\A$. Lemma~\ref{lem:external}(1) gives $Z\in\ii X$ since each $U\otimes Y\otimes V$ belongs to that ideal. Tensoring on either side preserves projectives, so Lemma~\ref{lem:external}(3) makes $\Phi$ an $\A$-bimodule functor. Thus $m_Y\Phi m^!$ transports the half-braiding of $\one$ to isomorphisms $Z\otimes M\simeq M\otimes Z$ in $\underline\A$, natural in $M\in\A$ and compatible with the unit and tensor product by the bimodule construction of \cite[Lemma~4.2 in the preprint]{FLP26}. These give a half-braiding in $\underline\A$ since every stable morphism has a representative in $\A$.

        To recover $X$, lift the stable class of $s$. Compose a section of $\epsilon_{\one\boxtimes\one}$ from Lemma~\ref{lem:external}(2) with $\Phi(s)$ to obtain $\widetilde s$ with $\epsilon_B\widetilde s=s$. The composite
        \[
        Y\xrightarrow{m_Y(\widetilde s)} Z
        \xrightarrow{m_Y(\epsilon_B)}m_Y(B)
        \xrightarrow{m_{\ev_X}}m(B)\xrightarrow{e}\one
        \]
        equals $\ev_X$ since $m_{\ev_X}$ applies evaluation in the middle, $\epsilon_B\widetilde s=s$ and $e\,m(s)=\id_\one$. As in Theorem~\ref{thm:central}, the triangle identity exhibits $X$ as a retract of $Z\otimes X$. Thus $\ii Z=\ii X$ in $\underline\A$.
    \end{proof}

    \Needspace{6\baselineskip}
    \begin{proof}[Proof of Theorem~\ref{main:central}]
        Theorem~\ref{thm:stablecenter} gives generators with stable half-braidings and hence central generation over every field. Theorem~\ref{thm:central} gives strong central generation over perfect fields. Theorem~\ref{thm:imperfect} gives the stated counterexample over each imperfect field, proving the converse.
    \end{proof}

    \par\bigskip
    \small
    \Needspace{11\baselineskip}
    \phantomsection
    \addcontentsline{toc}{section}{References}
    \raggedright
    
\end{document}